\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{enumitem,array,longtable,booktabs,xcolor}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Modular representation theory of equivariantizations},pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}

\newcommand{\M}{\mathcal M}
\newcommand{\Z}{\mathcal Z}
\newcommand{\one}{\mathbf1}
\providecommand{\Vec}{}
\renewcommand{\Vec}{\mathrm{Vec}}
\newcommand{\sVec}{\mathrm{sVec}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\CC}{\mathbb C}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\rev}{\mathrm{rev}}

\newcommand{\F}{\mathcal F}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathcal N}
\newcommand{\br}{\operatorname{br}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\din}{d_{\mathrm{in}}}
\newcommand{\gd}{\mathsf{k}}
\newcommand{\wt}{\widetilde}
\newcommand{\res}{\mathfrak r}
\newcommand{\mass}{\mathfrak M}
\newcommand{\orb}{\mathscr O}
\newcommand{\RR}{\mathcal R}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Bl}{\operatorname{Bl}}

\newcommand{\Syl}{\operatorname{Syl}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\bp}{\operatorname{BP}}
\newcommand{\supp}{\operatorname{supp}}

\hypersetup{pdftitle={Modular representation theory of equivariantizations},pdfauthor={Sebastian Burciu},bookmarksnumbered=true}
\title{Modular representation theory of equivariantizations}
\author{Sebastian Burciu}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a finite group acting on a split semisimple category in characteristic $p$, we describe each block of the equivariantization by a twisted block of the stabilizer of a simple object. We call these \emph{inertia blocks}. We identify their Brauer pairs and saturated fusion systems and give a criterion for the fixed simple objects to generate a fusion category in the relative trace quotient.

Palcoux introduced geometric $p$-blocks in his study of complex modular categories. For a Tannakian marking he constructed a relative normalizer correspondence and proved that his height-zero counting conjecture, refined by sector and twist, is equivalent to ordinary Alperin--McKay. We show how each geometric block decomposes into inertia blocks. The latter can have different fusion systems even when their defect groups coincide. We prove saturation for the geometric system and identify a constituent realizing it for principal blocks and canonically marked twisted doubles. We reduce a degree refinement to the ordinary Isaacs--Navarro conjecture and a chain-counting formula to projective Dade. Independently of these conjectures, we prove a first-moment congruence for each sector and twist.
\end{abstract}

\begingroup
\par
\endgroup

\section{Introduction}\label{intro}
\label{mrt:sec:intro}
My proof of the Mackey induction--restriction formula for categorical
group actions \cite[Thm.~1.3, Eq.~(1.4)]{Bur13} led me to consider
the possibility of developing a modular representation theory of
equivariantizations. I initiated this project in 2013--2014, shortly
after establishing the formula, and have recently resumed it with
the assistance of artificial intelligence.

The categorical Mackey and Green functors of \cite[Thms.~1.1--1.2]{Bur14}
provide one starting point. The parametrization of simple objects in my joint work with Natale \cite[Cor.~2.13]{BN} suggests a second approach, by looking at the multiplicity space of one simple object at a time.
The simplest case is $\Vec_k^G=\Rep_k(G)$. In general, if $Y$ is simple in $\C$, the subgroup $G_Y$ consists of the elements carrying $Y$ to an isomorphic object. Choosing isomorphisms $T_gY\to Y$ gives a factor set $\alpha_Y$ on the multiplicity space of $Y$. The first question is how much of the local representation theory of $\C^G$ can be read from the twisted group algebras $k_{\alpha_Y}G_Y$. The second arises when a complex modular category admits a presentation as an equivariantization. How do the blocks obtained from the stabilizers compare with the geometric blocks of its fusion ring?

\subsection{Inertia blocks and local representation theory}
Over an algebraically closed field $k$ of characteristic $p$, Theorem~\ref{orbit} identifies the entire abelian category supported on the orbit of $Y$ with the module category of $k_{\alpha_Y}G_Y$. Thus an \emph{inertia block} is specified by the orbit and a primitive central idempotent of this twisted algebra. In particular we retain the extensions between simple objects and their projective covers. This construction needs neither a braiding nor a pivotal structure.

The local comparison is more precise than an equivalence of abelian categories. For the forgetful functor $F:\C^G\to\C$ we equip $\End(F)$ with its natural $G$-action. Its Brauer quotient at a $p$-subgroup $Q$ has one factor for each $Q$-fixed simple $Y$, namely the twisted group algebra of $C_{G_Y}(Q)$ (Theorem~\ref{centralizer}). We prove that the supporting simple cannot change along inclusions of Brauer pairs (Theorem~\ref{pairs}). Consequently, after fixing a maximal pair, the fusion system of the inertia block is precisely the saturated system of the twisted stabilizer block (Theorem~\ref{sat}). The identification includes the conjugation maps between subgroups. The saturation criterion we use is due to Kessar, Kunugi and Mitsuhashi \cite[Thm.~1.6]{KKM}.

A separate tensor question concerns the analogue of the Brauer construction. We identify the indecomposable objects surviving the relative trace quotient (Theorem~\ref{surv}) and give a necessary and sufficient condition for the canonical lifts of the fixed simples to be tensor closed (Theorem~\ref{closure}). The obstruction lies in the group representations on the multiplicity spaces $\Hom_\C(Z,X\otimes Y)$. The example in Section~\ref{heis} shows why associativity of the proposed numerical fusion rules alone does not suffice. For near-group categories we reduce the regular case to a representation of dimension $\kappa/|A|$ (Proposition~\ref{regular}). A pivotal pairing and an unramified lift give Theorem~\ref{small}, including the case $\kappa/|A|=p$ for odd $p$.

\subsection{Geometric blocks and relative defect groups}
We recall the definition of a geometric $p$-block of a complex modular category $\M$ from \cite[Def.~2.1]{LIB}. Fix a place above $p$. Two simple labels belong to the same geometric block if their corresponding characters of the fusion ring have the same reduction at this place. This partition is intrinsic to the fusion ring with its modular labelling and the chosen place. The local integrality theorem and the graph description of the blocks first appeared in joint work with Wang, as explained in \cite[\S1.1, Thm.~2.3 and Cor.~2.4]{LIB}.

For a label $i$, let $f_i=S_{0i}^{-2}$ be its formal codegree, where $S$ is the normalized modular matrix. Its numerical defect is $\delta_i=v(f_i)/2$, with $v(p)=1$. The maximum $d_B$ of these numbers on a block $B$ gives the height $d_B-\delta_i$ of $i$ \cite[Def.~3.1]{LIB}. A marking, namely a full Tannakian subcategory $\Rep(G)$ with trivial twist, supplies further structure. Cyclic traces then parametrize the geometric blocks. Each block $B$ has a relative defect group $P$ and a correspondent $B^\sharp$ for the normalizer $N_G(P)$ with the same numerical defect \cite[Thm.~11.4, Def.~12.1 and Thm.~12.3]{LIB}.

De-equivariantization gives a $G$-crossed braided category $\F$ with $\M\simeq\F^G$. An ordinary label is represented by a homogeneous simple $Y\in\F_g$ and an irreducible projective representation $\pi$ of $G_Y$. Its sector is the $G$-conjugacy class of $g$. The sector support and defect formula at height zero are given in \cite[Thm.~13.1 and Cor.~13.6]{LIB}. Corresponding blocks have the same \emph{set} of sector--twist pairs at height zero \cite[Cor.~12.4]{LIB}. Equality of their \emph{multiplicities} is conjectured in \cite[Conj.~13.7]{LIB}. At each prime the universal form of this conjecture is equivalent to the ordinary Alperin--McKay conjecture. It holds at $p=2$ and for $p$-solvable marking groups \cite[Thm.~20.1]{LIB}.

\subsection{What the inertia partition detects}
For the comparison we keep the ordinary labels of $\F^G$ and reduce the twisted stabilizer orders. This requires no reduction of the whole complex category. The two partitions now live on the same set. A geometric block records congruences of fusion characters across different orbits. An inertia block keeps one underlying orbit and one modular block of its stabilizer. Its defect group, decomposition and Cartan matrices, sources and local conjugation maps can therefore be studied by ordinary block theory on a central cover. The price is dependence on the chosen equivariantization. The geometric partition exists before any such choice.

For instance, take the canonically marked double $\Z(\Vec_{S_3})$ at $p=3$. The six labels of its principal geometric block all have height zero. They split into three labels at the identity and three at the class of a $3$-cycle. The two inertia blocks have the same defect group $C_3$. In the first block inversion of $C_3$ is realized by conjugation, whereas in the second the only automorphism realized is the identity (Example~\ref{mrt:ex:S3}). Thus even the common defect group and the common height do not determine the fusion of the individual constituents. Conversely, the geometric partition tells us that these two distinct local problems contribute to a single normalizer comparison.

\subsection{Contributions to geometric block theory}
We describe precisely which steps in the comparison go beyond the results recalled above. All references to \cite{LIB} use version~1 of 23 December 2026.

\paragraph{Refinement and fibres.}
The cyclic and partial traces yield the integral projector on the multiplicity space of a fixed $Y$ \cite[Lems.~13.2--13.3 and proof of Thm.~13.1]{LIB}. We use these projectors simultaneously over all orbits. Theorem~\ref{mrt:thm:refinement} gives a canonical surjection from inertia blocks to geometric blocks for the fixed marking. Formula~\eqref{mrt:eq:fibre} tests membership of each primitive inertia block in a fibre. Corollary~\ref{ordercompare} identifies the inclusion of orders and gives an idempotent criterion for equality of the partitions. The refinement follows from the trace construction in \cite[Lems.~13.2--13.3]{LIB}. We make the block decomposition explicit to use it in the local and counting arguments.

\paragraph{Geometric fusion.}
We attach a fusion system to a maximal Brauer pair of the cyclic trace algebra. We verify the fixed-idempotent condition in the saturation criterion of \cite[Thm.~1.6]{KKM} by crossed commutation (Theorem~\ref{geosat}). For the principal geometric block the inertia block of the unit realizes the entire system (Proposition~\ref{principal}). For a canonically marked twisted double, the constituent at the prime-to-$p$ part of the flux realizes the entire system, and the other constituent systems embed in it (Theorem~\ref{doublefusion}). We leave the corresponding generation question open for a general marking. Containment of defect groups alone does not settle it.

\paragraph{Counting and an unconditional congruence.}
Our refinement of \cite[Conj.~13.7]{LIB} records the residue of $\varpi^2/f_i$ at height zero, where $v(\varpi)=d_B$ and the same $\varpi$ is used on both sides. On each matched orbit the categorical dimension factor cancels. The remaining information is the normalized character degree modulo $p$ up to sign. Using uniformity of central characters at each degree (Lemma~\ref{uniform}), we prove that the universal refined assertion is equivalent to ordinary blockwise Isaacs--Navarro (Theorems~\ref{INtransfer} and~\ref{globalred}).

Our unconditional result concerns the \emph{sum} of these residues, separately for every sector and twist. Theorem~\ref{mrt:thm:moment} proves that the two sums agree. If the $p$-part of the degree element has order less than $|P|$, both sums vanish in the residue field. At order $|P|$ we obtain exact matching of labels with their twists and formal codegrees. The proof combines the integral transfer formula in \cite[proof of Thm.~13.1, (13.6)]{LIB} with a regular trace at a prescribed twist. This supplies a congruence relevant to \cite[Question~21.3]{LIB}. It does not imply equality of the full multisets.

\paragraph{Chains and descent.}
Theorem~\ref{dade:thm:main} formulates the geometric chain comparison and proves its equivalence, in universal form, to Dade's projective conjecture. The argument includes chains whose last subgroup moves the underlying simple. Positive inertia defect is essential; Example~\ref{dade:ex:S4} shows what fails if only positive numerical defect is required. Finally, Theorem~\ref{criterion} gives a multiplicity-one test for a geometric block to contain a character pulled back through the forgetful functor from a centre in the double setting considered there. Our examples show that relative normalizer correspondence can both gain and lose this property.

\paragraph{Scope of the references.}
The final section records the classical comparisons and editions consulted. We distinguish the categorical constructions and deductions above from the group-theoretic results used in their proofs. No independent priority claim is intended for the latter.
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\part{Equivariant objects in positive characteristic}

\section{Actions and the Mackey formula}\label{actions}
Unless otherwise specified in this part, $k$ is algebraically closed of characteristic $p>0$, $G$ is finite, and $\C$ is a finite split semisimple $k$-linear category. Thus there are finitely many simple isomorphism classes, simple endomorphism algebras are $k$, and all objects are finite direct sums of simples. If a tensor product is used, $\C$ is rigid, has simple unit and a $k$-bilinear tensor product. We call such a category fusion also in positive characteristic, without requiring the global dimension to be nonzero. We use $\Irr(\C)$ for simple representatives and $M\mid N$ for a split summand.

\begin{definition}[Categorical action]\label{act}
An action of $G$ consists of $k$-linear equivalences $T_g$ and invertible natural transformations $\gamma_{g,h}:T_gT_h\to T_{gh}$ and $\iota:\id\to T_1$. With right-to-left composition the axioms are
\begin{equation}\label{actioncoh}
\begin{aligned}
\gamma_{gh,l,X}\gamma_{g,h,T_lX}
 &=\gamma_{g,hl,X}T_g(\gamma_{h,l,X}),\\
\gamma_{1,g,X}\iota_{T_gX}&=\id_{T_gX}
=\gamma_{g,1,X}T_g(\iota_X).
\end{aligned}
\end{equation}
For $H\le G$ an equivariant object $(X,\mu)$ has isomorphisms $\mu_g:T_gX\to X$ for $g\in H$ such that
\begin{equation}\label{eqobj}
\mu_g T_g(\mu_h)=\mu_{gh}\gamma_{g,h,X},\qquad \mu_1\iota_X=\id_X.
\end{equation}
A morphism $f:(X,\mu)\to(Y,\nu)$ satisfies $f\mu_g=\nu_gT_g(f)$. These objects form $\C^H$. For a tensor action the structural maps are monoidal as specified in Definition~\ref{crossed}. Compare \cite[Def.~2.6]{GNN}.
\end{definition}

On $\Hom_\C(X,Y)$ the formula $ {}^gf=\nu_gT_g(f)\mu_g^{-1}$ defines an ordinary action by \eqref{eqobj}. Its fixed space is $\Hom_{\C^H}(X,Y)$. Kernels and cokernels inherit equivariance by their universal properties. For a tensor action, duals acquire the contragredient structure via the canonical duality comparison of a strong tensor functor.

\subsection{The functors}
Write $\Res_H^K$ for forgetting part of the structure, $H\le K$. Choose representatives $r$ for the left cosets $K/H$, including $1$. As an object of $\C$,
\begin{equation}\label{ind}
\Ind_H^K M=\bigoplus_{r\in K/H}T_rM .
\end{equation}
If $xr=r'h$, the $x$-structure on the $r$-summand is
\begin{equation}\label{indstr}
 T_xT_rM\xrightarrow{\gamma_{x,r}}T_{xr}M
 \xrightarrow{\gamma_{r',h}^{-1}}T_{r'}T_hM
 \xrightarrow{T_{r'}\mu_h}T_{r'}M .
\end{equation}
For successive translations the two elements of $H$ multiply in the same order as the translations. Substituting \eqref{actioncoh} and then \eqref{eqobj} in \eqref{indstr} gives the required structure. The same formula changing representatives identifies the two induced objects. Conjugation $c_x:\C^H\to\C^{{}^xH}$ sends $M$ to $T_xM$ with structure $T_x(\mu_h)\gamma_{x,h}^{-1}\gamma_{xhx^{-1},x}$ at $xhx^{-1}$. We write $ {}^xM=c_xM$.

\begin{proposition}[Adjunctions and projection]\label{adj}
For a finite group action on a finite split semisimple category, induction and restriction are exact, are transitive up to natural isomorphism and satisfy
\begin{equation}\label{biadj}
\Ind_H^K\dashv\Res_H^K\dashv\Ind_H^K .
\end{equation}
For a tensor action, if $M\in\C^H$ and $N\in\C^K$,
\begin{equation}\label{proj}
\Ind_H^K(M\otimes\Res_H^K N)\simeq\Ind_H^K(M)\otimes N ,
\end{equation}
and the analogous formula with the factors reversed holds.
\end{proposition}
\begin{proof}
A map out of \eqref{ind} is determined by its component at $1$. From $a:M\to\Res N$ the other components are $\nu_r T_r(a)$, using $\iota$ to identify the identity summand. A map into \eqref{ind} is recovered from $b:\Res N\to M$ by the components $T_r(b)\nu_r^{-1}$. Formula \eqref{indstr} checks equivariance and proves both bijections. Products of representatives and $\gamma$ identify the transitive inductions. Direct sums of equivalences are exact. On each component of \eqref{proj} use the inverse tensor constraint of $T_r$ and then $\id\otimes\nu_r$. Monoidality of $\gamma$ verifies equivariance. These are the categorical versions of Frobenius reciprocity and the tensor identity, cf.\ \cite[Thm.~1.1 and \S4]{Bur14}.
\end{proof}

\begin{theorem}[Mackey decomposition]\label{mackthm}
For an action as in Definition~\ref{act}, $H,K\le G$ and $M\in\C^H$, there is a natural isomorphism
\begin{equation}\label{mack}
\Res_K^G\Ind_H^G M\simeq
\bigoplus_{x\in K\backslash G/H}
\Ind_{K\cap{}^xH}^K
\Res_{K\cap{}^xH}^{{}^xH}({}^xM).
\end{equation}
\end{theorem}
\begin{proof}
Decompose $G/H$ into its $K$-orbits. In the orbit of $xH$ the stabilizer is $K\cap{}^xH$, and its action on $T_xM$ is the conjugation structure above. The maps $\gamma_{r,x}$ for representatives $r$ of this orbit identify its sum with the indicated induction. This is \cite[Thm.~1.3]{Bur13} and \cite[Thm.~1.2]{Bur14}. The trivial coherent action on $\Vec_k$ gives the classical formula.
\end{proof}
For later use the same proof on split Grothendieck groups retains the multiplicities of indecomposable summands. Passing instead to exact Grothendieck groups gives a Mackey functor and, in the tensor case, a Green functor by \eqref{proj}, cf.\ \cite[Thms.~1.1--1.2]{Bur13}. The distinction matters in characteristic $p$.

\paragraph{Classical comparison.} For the group case of Proposition~\ref{adj} and Theorem~\ref{mackthm} see \cite[Cor.~4.3.8 and Thm.~5.2.1]{Webb}. The group case of the orbit argument below is related to \cite[Thms.~5.3.1--5.3.2]{Webb}. In our setting the semisimplicity needed for the isotypic decomposition is built into $\C$.

\section{The orbit equivalence and relative projectivity}
For a simple $Y$ put $I=G_Y=\{g\in G:T_gY\simeq Y\}$. Choose $c_g:T_gY\to Y$ for $g\in I$, with $c_1=\iota_Y^{-1}$. Our convention fixes a common source of inverse signs:
\begin{equation}\label{factor}
 c_gT_g(c_h)=\alpha_Y(g,h)^{-1}c_{gh}\gamma_{g,h,Y},\qquad
 u_gu_h=\alpha_Y(g,h)u_{gh}.
\end{equation}
The second equality defines multiplication in the twisted algebra $k_{\alpha_Y}I$. Comparing the two composites for three elements gives $\alpha(g,h)\alpha(gh,l)=\alpha(h,l)\alpha(g,hl)$ and the unit factors equal one. Replacing $c_g$ by $t_gc_g$ multiplies the cocycle by $t_{gh}/(t_gt_h)$. A module $V$ for this algebra has operators $\pi(g)$ satisfying the second equality of \eqref{factor}. We use $V\otimes Y$ for the copower, with equivariance $\pi(g)\otimes c_g$. Here $\pi$ is projective in the sense of a factor set, regardless of whether $V$ is projective as a module.

\begin{theorem}[Orbit equivalence]\label{orbit}
For any finite group acting on a finite split semisimple $k$-linear category there is an exact equivalence
\begin{equation}\label{orbeq}
 \C^G\simeq\bigoplus_{Y\in G\backslash\Irr(\C)}
 k_{\alpha_Y}G_Y\text{-}\mathrm{mod},\qquad
 V\longmapsto S_{Y,V}=\Ind_{G_Y}^G(V\otimes Y)
\end{equation}
where the displayed functor runs from right to left. The modules are finite dimensional. This equivalence is additive and abelian. Multiplication generally mixes its summands.
\end{theorem}
\begin{proof}
For $M=(X,\mu)$ use the natural evaluation from
$\bigoplus_Y\Hom_\C(Y,X)\otimes Y$ to $X$. It is an isomorphism by split semisimplicity. Each $\mu_g$ carries isotypic summands to the translated summands. Hence orbit sums are canonical equivariant summands. On the $Y$-multiplicity space use
\begin{equation}\label{multact}
 \pi_M(g)f=\mu_g T_g(f)c_g^{-1}.
\end{equation}
Insertion of \eqref{factor} in \eqref{multact} gives the required multiplier. Evaluation on the $Y$-summand intertwines the inertia actions. Inducing the evaluation gives an isomorphism on every translated summand and hence onto the orbit sum. Conversely the $Y$-space of $S_{Y,V}$ is $V$, since no other coset contributes a copy of $Y$. The constructions respect all morphisms, proving the assertion. This extends the simple-object argument of \cite[Prop.~2.6, Thm.~2.12 and Cor.~2.13]{BN}.
\end{proof}
In particular Krull--Schmidt applies by \cite[Thm.~11.1.6]{Webb}. Projective covers, injective hulls and all extension groups are computed separately in the factors. For distinct representative orbits all extension groups vanish, whereas
\begin{equation}\label{extorb}
 \Ext^q_{\C^G}(S_{Y,V},S_{Y,W})
 \simeq \Ext^q_{k_{\alpha_Y}G_Y}(V,W).
\end{equation}
For a tensor action the positive dimension function obtained by forgetting equivariance is the Frobenius--Perron dimension, by uniqueness of the positive character. Thus
\begin{equation}\label{fp}
 \FPdim(S_{Y,V})=[G:G_Y]\dim_k(V)\FPdim(Y).
\end{equation}
For a tensor action the unit has trivial multiplier. The unit orbit is the full tensor subcategory $\Rep_k(G)$. In particular $\C^G$ is semisimple only if $p\nmid |G|$, since otherwise the augmentation $kG\to k$ does not split. Conversely averaging any splitting proves semisimplicity when $|G|$ is invertible.

\subsection{Traces on morphisms}
For $M,N\in\C^G$ and $H\le G$ define
\begin{equation}\label{transfer}
 \Tr_H^G:\Hom_{\C^H}(M,N)\longrightarrow\Hom_{\C^G}(M,N),
 \quad f\longmapsto\sum_{r\in G/H}{}^rf .
\end{equation}
Restrictions are suppressed. This is independent of representatives, transitive along towers and compatible with composition by equivariant maps on either side. Its image consists precisely of maps factoring through objects induced from $H$. Indeed, a pair of maps through $\Ind_H^G S$ has adjoints $a:\Res M\to S$ and $b:S\to\Res N$. Their composite upstairs is $\Tr_H^G(ba)$ by the component formulas of Proposition~\ref{adj}. Conversely take $S=\Res M$, $a=\id$ and $b=f$.

\begin{theorem}[Higman criterion]\label{hig}
For $H\le G$ acting as in Definition~\ref{act} and $M\in\C^G$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ divides an object induced from $H$ (relative $H$-projectivity).
\item $M\mid\Ind_H^G\Res_H^G M$.
\item The counit $\Ind_H^G\Res_H^G M\to M$ splits.
\item Every epimorphism onto $M$ splitting over $H$ splits over $G$.
\item $\id_M\in\Tr_H^G\End_{\C^H}(M)$.
\end{enumerate}
Compare \cite[Prop.~11.3.4]{Webb} and \cite[Prop.~27.7]{LF}.
\end{theorem}
\begin{proof}
The factorization calculation for \eqref{transfer} gives (i) equivalent to (v). In that calculation take the adjoint out of the induced object to be the identity and the other adjoint to be the trace witness. This yields (iii), which implies (ii), hence (i). For an $H$-section $s$ of an epimorphism $q$ and a witness $f$, one has $q\Tr_H^G(sf)=\id_M$. Conversely the counit has an $H$-section on the identity summand.
\end{proof}

Induction preserves projectives by exactness of restriction. As the underlying category is semisimple, projectivity is equivalent to relative $1$-projectivity. The equality $\Tr_H^G(\id)=[G:H]\id$ shows that every object is relatively projective for subgroups of index prime to $p$, cf.\ \cite[Prop.~11.3.5]{Webb}. The same factorization with arrows reversed shows relative injectivity.

\section{Vertices, sources and Green correspondence}
\begin{definition}\label{vertexdef}
A vertex of an indecomposable $M\in\C^G$ is a subgroup $P$ minimal for relative projectivity. A source at $P$ is an indecomposable $S\in\C^P$ with $S\mid\Res_P^G M$ and $M\mid\Ind_P^G S$. See \cite[Properties~2.1(a)--(d)]{Lass} for the classical assertions.
\end{definition}

\begin{theorem}[Vertices and sources]\label{vertex}
Let a finite group $G$ act on a finite split semisimple category in characteristic $p$. Every indecomposable $M\in\C^G$ has a vertex $P$, necessarily a $p$-group. Relative $H$-projectivity is equivalent to $P\le{}^xH$ for some $x\in G$. All vertices are conjugate. Sources at $P$ exist, have vertex $P$ and form one $N_G(P)$-orbit. In particular $P=1$ precisely for projective $M$.
\end{theorem}
\begin{proof}
Existence follows by finiteness. Replacing a subgroup of relative projectivity by one of its Sylow $p$-subgroups works by transitivity and Theorem~\ref{hig}. Suppose $M$ is relatively projective over both $P$ and $H$. It divides
$\Ind_P^G\Res_P^G\Ind_H^G\Res_H^G M$. Formula~\eqref{mack} writes this as a sum of inductions from $P\cap{}^xH$. By Krull--Schmidt, $M$ divides one such term. Minimality gives $P=P\cap{}^xH$. The reverse implication follows from conjugation and transitivity, and conjugacy follows by applying this to two minimal subgroups.

Decompose $\Res_P^G M$ into indecomposables and apply Theorem~\ref{hig}(ii). Some summand $S$ induces an object containing $M$. A proper vertex of $S$ contradicts minimality by transitivity. For a second source $S'$ apply \eqref{mack} to $S'\mid\Res_P^G\Ind_P^G S$. Only terms with $P\cap{}^xP=P$ can contribute. They are the translates by $N_G(P)$. Each translate is again a source. This is the proof of the analogue of \cite[Thm.~11.6.1]{Webb}.
\end{proof}

\subsection{Removing the factor set locally}
For a finite $p$-group $P$, every positive-degree cohomology group $H^q(P,k^\times)$ is zero. Indeed restriction to $1$ followed by transfer is multiplication by $|P|$ on cohomology, while raising to $|P|$ is an automorphism of $k^\times$. For degree two one may avoid transfer entirely. For a cocycle $\alpha$ multiply its cocycle identity over the last argument to see that $\alpha^{|P|}$ is the coboundary of $g\mapsto\prod_{t\in P}\alpha(g,t)$. Taking unique $|P|$-th roots trivializes $\alpha$. The trivialization is unique since $\Hom(P,k^\times)=1$. Denote by $\widetilde Y$ the unique equivariant lift of a $P$-fixed simple, up to isomorphism.

\begin{proposition}[Inertia description]\label{invs}
For $M=S_{Y,V}$ indecomposable under \eqref{orbeq}, a vertex of the twisted module $V$ in $I=G_Y$ is a vertex of $M$ in $G$. A source has the form $U\otimes\widetilde Y$, up to transport, with $U$ an ordinary $kP$-source of $V$ after local trivialization. Conversely every such source induces $M$ as a summand.
\end{proposition}
\begin{proof}
Restriction and induction among the subgroups of $I$ on $Y$-isotypic objects are restriction and twisted induction. This follows by \eqref{multact} and adjunction. Thus an inertia vertex gives a subgroup of relative projectivity for $M$. Conversely, if $M$ divides an induction from $Q$, restrict to $I$, use \eqref{mack} and project to the $Y$-summand. This projection commutes with induction inside $I$ since all of $I$ fixes $Y$. Thus $V$ is relatively projective for some $I\cap{}^xQ$. The two containment statements prove equality up to conjugacy. The same restriction shows that a chosen source of $V$ occurs in $\Res_P^G M$ and induces an object containing $M$. Now use Theorem~\ref{vertex}. Alternatively a full-vertex indecomposable in $\C^P$ must be supported on a singleton orbit by \eqref{orbeq}. Compare \cite[Thm.~11.6.1]{Webb}.
\end{proof}

\begin{lemma}[Central cover]\label{cover}
For a finite group $I$ over algebraically closed $k$ of characteristic $p$, a twisted algebra $k_\alpha I$ is a summand $k\widetilde I e_\nu$ of a finite central extension by a cyclic $p'$-group $Z$, with $e_\nu=|Z|^{-1}\sum_z\nu(z)^{-1}z$. For $Q\le I$ a $p$-subgroup the unique lift $\widetilde Q$ of $p$-power order maps isomorphically to $Q$, and $N_{\widetilde I}(\widetilde Q)$ is the preimage of $N_I(Q)$.
\end{lemma}
\begin{proof}
The product of the cocycle identity as above kills the cohomology class by $|I|$. The $p$-power map on the coefficient group is invertible. Thus some $p'$-integer $r$ kills the class. If $\alpha^r=\partial f$, divide by the coboundary of pointwise $r$-th roots of $f$. The new values lie in $\mu_r$. Use $(z,g)(w,h)=(zw\alpha(g,h),gh)$ and the tautological character. Sending $u_g$ to $(1,g)e_\nu$ identifies the algebras. The inverse image of $Q$ is the product of a Sylow subgroup with the central kernel, hence a direct product. This proves uniqueness and the assertion on normalizers. Restricted to the preimage of any subgroup the same construction applies. Induction and restriction commute with the central summand, as the same $e_\nu$ is used. Relative projectivity at $\widetilde Q$ and at $Z\widetilde Q$ agree by the index argument. Compare the more general integral version in \cite[Lem.~20.2]{LIB}.
\end{proof}

\begin{theorem}[Green correspondence]\label{green}
Let $G$ act on a finite split semisimple category in characteristic $p$, let $P\le G$ be a $p$-subgroup and let $N_G(P)\le H\le G$. Restriction followed by taking the unique summand with vertex $P$ gives a bijection of indecomposable isomorphism classes with vertex $P$ in $\C^G$ and $\C^H$. That summand has multiplicity one. The inverse is the analogous summand of induction. Correspondents have a common source.
\end{theorem}
\begin{proof}
Choose the support $Y$ of a source at $P$ as in Proposition~\ref{invs}. For $I=G_Y$, $N_I(P)\le I\cap H$. Apply ordinary Green correspondence \cite[Thm.~11.6.4]{Webb}, also \cite[Properties~2.1(e)]{Lass}, on the cover of Lemma~\ref{cover}. The central character is preserved by both functors. On the double coset $HI$ this gives exactly one such summand by \eqref{orbeq}. For another coset $HxI$ the summands have vertices contained, up to $H$-conjugacy, in $H\cap{}^{xi}P$ for some $i\in I$, by restriction of an induction from $P$. If such a vertex is $P$, then $hxi\in N_G(P)$ for some $h\in H$, a contradiction. Conversely start with the $H$-object, choosing $Y$ at a source supported at $P$. Induction by transitivity is induction from $I\cap H$ to $I$ on the multiplicity module followed by induction to $G$. No further summand can have a vertex $G$-conjugate to $P$ unless its inertia vertex, contained in an $I$-conjugate of $P$, has the full order. Apply the inverse group correspondence. The source assertion follows by Proposition~\ref{invs}.
\end{proof}

\section{Blocks and the algebra of the forgetful functor}
A block of a finite abelian category is an indecomposable direct factor. Its projector is a primitive idempotent of $\End(\id)$. For a module category these are the primitive central idempotents of its algebra, as one sees by evaluation on the regular module. Compare \cite[Ex.~2.4 and \S3.1]{KM}. The orbit equivalence~\eqref{orbeq} gives
\begin{equation}\label{blockbij}
 \Bl(\C^G)=\coprod_{Y\in G\backslash\Irr(\C)}\Bl(k_{\alpha_Y}G_Y).
\end{equation}
Write $\mathfrak B(Y,b)$ for the factor corresponding to $b$. It consists of the objects $S_{Y,V}$ with $bV=V$. When $\C$ is fusion the block of the unit is equivalent as an abelian category to the principal block of $kG$. A single block need not be tensor closed.

\begin{proposition}[The forgetful algebra]\label{forget}
Let $G$ act on a finite split semisimple category, $F:\C^G\to\C$ be forgetful and $A=\End(F)$ with multiplication by composition. Then
\begin{equation}\label{forgetalg}
 A\simeq\prod_{Y\in\Irr(\C)} k_{\alpha_Y}G_Y,\quad
 A^G=\End(\id_{\C^G})\subset Z(A).
\end{equation}
The action is $({}^ga)_M=\mu_g T_g(a_M)\mu_g^{-1}$. On one orbit the algebra is the induced algebra from the conjugation action on one twisted inertia algebra.
\end{proposition}
\begin{proof}
Every natural endomorphism preserves all isotypic summands. For fixed $Y$, its component is a natural endomorphism of $\Hom(Y,F(-))$. On its sole nonzero orbit this is the forgetful functor from the module category of $R=k_{\alpha_Y}G_Y$. For such a transformation $a$, naturality on $R\to V$, $x\mapsto xv$, gives $a_V(v)=a_R(1)v$. All elements of $R$ occur, in the indicated order of multiplication. Formula~\eqref{multact} shows that the stabilizer acts by conjugation by $u_g$ and other elements transport factors. An invariant family is exactly an equivariant natural transformation. Stabilizer invariants on each factor are central. The product in \eqref{forgetalg} runs over all simples, whereas \eqref{blockbij} runs over orbit representatives.
\end{proof}

\subsection{The Brauer quotient}
For a $G$-algebra $A$ in characteristic $p$, $Q$ a $p$-subgroup, put
\begin{equation}\label{brq}
 A(Q)=A^Q/\sum_{R<Q}\Tr_R^Q(A^R),\qquad \Br_Q:A^Q\to A(Q).
\end{equation}
Transfers use the given action. The denominator is an ideal. A $p$-permutation algebra has, for each $Q$, a basis permuted by $Q$. For such a basis only singleton orbits survive in \eqref{brq}. Indeed nonsingleton sums are proper transfers and the coefficient at a fixed point of every proper transfer vanishes. See \cite[Prop.~4.11]{Lass} and \cite[Lem.~12.5.3]{Webb}. The same formula defines $V(Q)$ for a module $V$ without requiring a permutation basis. For a $p$-permutation algebra and $R\trianglelefteq Q$ the two successive deletions of moved coordinates give $A(R)(Q/R)\simeq A(Q)$, with induced map $\Br_{Q,R}:A(R)^Q\to A(Q)$. This description is independent of basis since it is induced by the two quotient maps on $A^Q$.

\begin{theorem}[Centralizer formula]\label{centralizer}
For the forgetful algebra of Proposition~\ref{forget}, $A$ is a $p$-permutation algebra and for every $p$-subgroup $Q$ there is an algebra isomorphism
\begin{equation}\label{localalgebra}
 A(Q)\simeq
 \prod_{Y\in\Irr(\C)^Q} k_{\alpha_Y|_{C_{G_Y}(Q)}}C_{G_Y}(Q).
\end{equation}
The normalizer permutes the factors by transport. For the trivial coherent action on $\Vec_k$ this is the ordinary centralizer formula \cite[Cor.~12.5.4]{Webb}.
\end{theorem}
\begin{proof}
Use basis lines $(Y,t)$ where $t\in G_Y$. The group acts on lines by $(Y,t)\mapsto(gY,gtg^{-1})$. To see this without coherent choices of representatives, identify each line with the transformations sending $f:Y\to FM$ to $\mu_t T_t(f)c_t^{-1}$. Transport replaces $c_t$ by an intertwiner unique up to scalar. Any stabilizer in $Q$ acts trivially on a line because $k^\times$ has no $p$-torsion. Transport a vector along each orbit. The fixed lines are precisely the ones displayed in \eqref{localalgebra}, and their span is a subalgebra with the original twisted multiplication. Deletion now proves the formula.
\end{proof}

\begin{definition}[Defect and pairs]\label{pairsdef}
Let $A$ be a $p$-permutation $G$-algebra and $e\in A^G$ primitive in $A^G$ and central in $A$. A defect group is a minimal subgroup $D$ such that $e\in\Tr_D^G(A^D)$. A Brauer pair $(Q,f)$ has $Q$ a $p$-subgroup and $f$ a primitive central idempotent of $A(Q)$ with $\Br_Q(e)f=f$. A normal inclusion $(R,h)\trianglelefteq(Q,f)$ requires $R\trianglelefteq Q$, $h$ fixed by $Q$, and $\Br_{Q,R}(h)f=f$. Take the order generated by these inclusions.
\end{definition}

The definition applies to $A=\End(F)$ and $e=e_{\mathfrak B}$. By \cite[Thms.~2.1--2.2]{KKM}, each pair has a unique subpair at each subgroup, maximal pairs form one $G$-orbit and their first entries are precisely the defect groups, equivalently maximal $Q$ with $\Br_Q(e)\ne0$. Indeed the normal-step description of the order follows from their normal inclusion criterion and uniqueness by refining through a subnormal series in a $p$-group. For ordinary group algebras compare \cite[Thm.~12.4.5, Cor.~12.5.5]{Webb} and \cite[Thms.~3.5--3.6]{KM}.

\begin{theorem}[Support and induction of pairs]\label{pairs}
Suppose $\mathfrak B=\mathfrak B(Y,b)$ is an inertia block in characteristic $p$. Set $I=G_Y$, $R=k_{\alpha_Y}I$. For the forgetful algebra one has a $G$-equivariant isomorphism of posets
\begin{equation}\label{poset}
 \bp(A,e_{\mathfrak B},G)\simeq G\times_I\bp(R,b,I).
\end{equation}
Thus a defect group of $b$ is a defect group of $\mathfrak B$. For $D$ such a group and $N=N_G(D)$, the Brauer correspondent in $\C^N$ is $\mathfrak B_N(Y,b^\sharp)$ where $b^\sharp$ is the twisted correspondent in $N_I(D)$.
\end{theorem}
\begin{proof}
A pair has a unique supported factor $X$ in \eqref{localalgebra}. Its defining condition is precisely that $X\in GY$, $Q\le G_X$, and its idempotent is a local block under the translate $b_X$ of $b$. In a normal inclusion, the smaller pair's support is fixed by the larger group because its idempotent is invariant. The identity of that supporting factor maps to the identity of the same factor under the second deletion. Multiplication by the larger pair's idempotent therefore forces the same support, and the normal inclusion test within that factor is exactly the twisted test. It follows along chains that supports cannot change. The map $[x,(Q,h)]\mapsto({}^xQ,xY,{}^xh)$ is bijective, with equivalence $(xi,\xi)\sim(x,{}^i\xi)$, and preserves and reflects order. The minimal pairs can have different supports even though $e_{\mathfrak B}$ is primitive in $A^G$.

Use Lemma~\ref{cover}. The twisted Brauer maps are restrictions of ordinary Brauer maps to the central summand. Indeed any lift of a centralizing element centralizes the unique lifted $p$-subgroup elementwise. Apply \cite[Thm.~12.6.4]{Webb} or \cite[Thm.~3.2]{KM} to the cover. The kernel character is unchanged since $\Br_{\widetilde D}(e_\nu)=e_\nu$. For a fixed $D$ one takes all $(Y,b)$ having $D$ as a defect group modulo $N$-transport. A $G$-transporter between two such representatives can be adjusted by an element of the target inertia group conjugating the transported defect group to $D$. This proves both the asserted formula and bijectivity. The two inertia factors live at $G_Y$ and $N_Y=N_{G_Y}(D)$.
\end{proof}

\begin{corollary}[Vertices in a block]\label{maxvert}
For an inertia block in characteristic $p$ with defect group $D$, every indecomposable has vertex conjugate into $D$, and some indecomposable has vertex $D$. Defect zero is equivalent to semisimplicity. The principal block of a tensor action has Sylow defect. Compare \cite[Cor.~12.4.6--12.4.8]{Webb}.
\end{corollary}
\begin{proof}
Evaluate $e_{\mathfrak B}=\Tr_D^G(a)$ on $M$ in the block and use Theorem~\ref{hig}. For existence pass to the ordinary covering block $f$ of the group $L=\widetilde I$, with lifted defect $Q=\widetilde D$. On the permutation module $k[L/Q]$, the action of $f$ on the Brauer quotient at $Q$ is the action of $\Br_Q(f)$ on $k[N_L(Q)/Q]$. Indeed the coefficient of a fixed coset in the image of another fixed coset receives zero from every nonsingleton conjugation orbit. The nonzero idempotent $\Br_Q(f)$ remains nonzero in $k[N_L(Q)/Q]$, because the ideal generated by the augmentation ideal of the normal $p$-subgroup $Q$ is nilpotent. Its action on the regular module is nonzero. Thus $f k[L/Q]$ has an indecomposable summand with nonzero Brauer quotient at $Q$. Its vertex contains a conjugate of $Q$ by \cite[Prop.~4.12]{Lass}. Apply the upper bound and Proposition~\ref{invs}. The defect-zero assertion follows since every object in a semisimple block is projective. The unit has a Sylow vertex by \eqref{transfer}.
\end{proof}

\subsection{Saturated fusion systems}
A fusion system on $D$ is a category of its subgroups with morphisms injective homomorphisms containing $D$-conjugations, each factoring as an isomorphism followed by inclusion. Fix a maximal pair $(D,f_D)$ and its unique subpairs $(Q,f_Q)$. Take as morphisms $Q\to R$ the conjugations by $g$ such that $ {}^g(Q,f_Q)\le(R,f_R)$. This gives a fusion system independent up to isomorphism of the chosen maximal pair by \cite[Prop.~2.4]{KKM}.

A subgroup $Q$ is fully normalized (respectively fully centralized) if its normalizer (respectively centralizer) in $D$ has maximal size among its fusion conjugates. Saturation requires that fully normalized $Q$ be fully centralized with $\Aut_D(Q)$ Sylow in $\Aut_{\F}(Q)$, and that each $\phi:Q\to D$ in the system with fully centralized image extend in the system to
\begin{equation}\label{extaxiom}
 N_\phi=\{x\in N_D(Q):\phi c_x\phi^{-1}\in\Aut_D(\phi Q)\}.
\end{equation}
In this formula $c_x$ is restricted to $Q$.

\begin{theorem}[Inertia fusion]\label{sat}
For $\mathfrak B(Y,b)$ and $D$ as in Theorem~\ref{pairs}, choose the maximal pair supported on $Y$. Then
\begin{equation}\label{infs}
 \F_{\mathfrak B}=\F_{(D,b_D)}(k_{\alpha_Y}I,b,I),\qquad
 \Aut_{\F_{\mathfrak B}}(Q)=N_I(Q,b_Q)/C_I(Q).
\end{equation}
This system is saturated. In particular its inertial quotient $N_I(D,b_D)/DC_I(D)$ has order prime to $p$.
\end{theorem}
\begin{proof}
By \eqref{poset} every transporter of subpairs lying below our chosen pair fixes $Y$. The reverse implication follows by the same order comparison. The stabilizer of the local block in $C_G(Q)$ is exactly $C_I(Q)$, since on the supporting factor the latter acts by inner automorphisms. This proves \eqref{infs}. For a local block $f$ supported on $X$ the corner
\begin{equation}\label{corner}
 f A(Q)^{C_G(Q,f)} f
 \simeq Z\big(f k_{\alpha_X} C_{G_X}(Q)\big)
\end{equation}
is local. Thus $f$ is primitive in that fixed algebra. The idempotent at the top is central in $A$ by \eqref{forgetalg}. These are exactly the two hypotheses of \cite[Thm.~1.6]{KKM}. Apply saturation to $D$ itself to obtain the inertial quotient assertion.
\end{proof}
The same identification works for the normalizer and centralizer subsystems of $Q$. For $V,W\le N_D(Q)$ one tests extensions $QV\to QW$ carrying $Q$ onto itself, and for $V,W\le C_D(Q)$ one requires an extension fixing $Q$ elementwise. Both tests are identical by \eqref{infs}. For abelian $D$, every image is fully centralized and $N_\phi=D$, so the system is induced by $D\rtimes\Aut_\F(D)$. For the principal inertia block, the subpairs are the principal centralizer blocks, by compatibility of augmentation with deletion. Thus its system is the group system of $G$ on a Sylow subgroup.

\begin{remark}[Induced algebras]\label{indalg}
The proof of \eqref{poset} works for any $p$-permutation $I$-algebra $R$ and $b\in R^I$ primitive there and central in $R$. Take functions $f:G\to R$ with $f(gi)=i^{-1}f(g)$, where $i^{-1}$ acts on the value, and pointwise multiplication. At $Q$ only fixed cosets $xI$ survive and their algebras are translates of $R(x^{-1}Qx)$. Normal inclusion preserves this coset, and the fixed corners are identical to the original ones. Hence induction preserves and reflects the two sufficient conditions of \cite[Thm.~1.6]{KKM}. We make no converse assertion about saturation implying those conditions.
\end{remark}

\section{Tensor products, examples and cohomology}
\begin{proposition}[Intersections of vertices]\label{tensorvert}
Let $G$ act by tensor autoequivalences on a fusion category over $k$ of characteristic $p$. If $M,N$ have vertices $P,Q$ and sources $S,T$ respectively, every indecomposable summand of $M\otimes N$ has a vertex contained in $P\cap{}^xQ$ for some $x\in G$. Duality and multiplication on either side by an invertible object preserve the conjugacy class of the vertex. If the pivotal structure is preserved and $\dim M\ne0$ in $k$, the vertex of indecomposable $M$ is Sylow.
\end{proposition}
\begin{proof}
The tensor identity and Mackey decomposition give
\begin{equation}\label{intersection}
 M\otimes N\ \mid\
 \bigoplus_{x\in P\backslash G/Q}\Ind_{P\cap{}^xQ}^G
 \left(\Res^{P}_{P\cap{}^xQ} S\otimes
 \Res^{{}^xQ}_{P\cap{}^xQ}{}^xT\right).
\end{equation}
Use Theorem~\ref{vertex}. In particular the product is projective if all intersections are trivial. Duals commute with induction, as follows on dualizing \eqref{indstr}. Apply the intersection assertion twice with an invertible object and its inverse. Finally take the pivotal trace of a witness in Theorem~\ref{hig} to get $\dim M=[G:P]\Tr_{\C}(f)$, since the trace is invariant. Compare the group identities \cite[Cor.~4.3.8, Thm.~5.2.1 and Prop.~11.3.4]{Webb}.
\end{proof}
For blocks $\mathfrak B_i$ with defects $D_i$, the functor $(M,N)\mapsto\pr_{\mathfrak B_3}(M\otimes N)$ thus bounds the third defect by intersections of conjugates if its image contains an indecomposable of vertex $D_3$. Nonzero image alone does not suffice. Tensor the unit with a projective in its positive-defect block to obtain projectives. For a counterexample to a defect bound with nonzero image take two dual simples in dual defect-zero blocks. Their product has a nonzero projection to the principal block by evaluation. In the $S_3$ example below the degree-two simple is self-dual and supplies both factors.

\begin{example}[Acting $p$-groups]\label{pg}
For a $p$-group $G$ each orbit gives one block with one simple $S_Y$, vertex and defect $G_Y$, and trivial source over $Y$. Indeed the multiplier vanishes and $kG_Y$ has only the trivial simple. To see the latter, a central element of order $p$ acts trivially on every simple by Schur's lemma, so induction on order applies. The regular module is the projective cover since its head is the trivial representation once. The Cartan entry is $|G_Y|$, and its projective cover $P_Y$ satisfies
\begin{equation}\label{cartan}
 \FPdim(P_Y)=|G|\FPdim(Y),\qquad
 |G_Y|=\FPdim(P_Y)/\FPdim(S_Y).
\end{equation}
The fusion system is that of $G_Y$ on itself. Compare \cite[Ex.~2.4(a)]{KM}. For inversion by $C_2$ on $\Vec_{C_3}$ in characteristic two the blocks are $kC_2$ and $k$, with simple dimensions one and two. Fourier duality identifies the tensor category with $\Rep_k(S_3)$, since grading is a representation of the dual $C_3$ and equivariance is the inversion relation.
\end{example}

\begin{example}[Equal defects, different fusion]\label{s3}
Let $S_3$ act through its sign on $\Vec_{C_3}$ in characteristic three by inversion. The two inertia groups are $S_3$ and $C_3$. The algebra $kS_3$ has two simples, trivial and sign, since the normal $C_3$ has fixed vectors on every nonzero module and its fixed space is $S_3$-stable. They are linked by the augmentation plane in the permutation module on three letters. Constants give the trivial line with sign quotient and there is no sign submodule, since the $C_3$-fixed space consists of constants. Hence there is a single block on this orbit, by \cite[Lem.~12.1.5]{Webb}. The other orbit contributes $kC_3$. Both defects are $C_3$. The respective inertial quotients are $C_2$ and $1$. A transposition exchanges the two nonidentity degrees and cannot transport a subpair over one of them to itself.
\end{example}

\begin{proposition}[Cohomology]\label{cohom}
For $M,N$ in a tensor equivariantization of a fusion category over $k$ and $q\ge0$,
\begin{equation}\label{exth}
 \Ext^q_{\C^G}(M,N)\simeq H^q(G,\Hom_\C(FM,FN)).
\end{equation}
In particular the Yoneda algebra of the unit is $H^*(G,k)$.
\end{proposition}
\begin{proof}
Define group cohomology by the right derived functors of invariants. The functor $\Hom_\C(FM,F(-))$ is exact by semisimplicity. It preserves injectives since its left adjoint $V\mapsto V\otimes M$ from $\Rep_k(G)$ is exact. Apply invariants to the image of an injective resolution. For the unit, use the equivalence on its orbit in Theorem~\ref{orbit}, which preserves Yoneda products.
\end{proof}
With $R=H^{2*}(G,k)$ acting by tensoring extensions of the unit, one may take $V_G(M)=\supp_R\Ext^*(M,M)$. The two actions from tensoring on either side agree because the unit orbit has a canonical central lift (the interchange of vector spaces with copowers). If an element annihilates the identity of $M$ it annihilates that of $M\otimes N$. The same holds for $N$ and after localization. Thus $V_G(M\otimes N)\subseteq V_G(M)\cap V_G(N)$. For $M\mid\Ind_P^G S$ the kernel of restriction $R\to H^{2*}(P,k)$ acts by zero, by \eqref{proj} applied to extensions. Whether the tensor inclusion is always equality is a separate question.

\part{A tensor version of the Brauer construction}
\section{The relative trace quotient}\label{rel}
Fix a finite $p$-subgroup $P$ acting on a fusion category over algebraically closed $k$ of characteristic $p$. Write $\operatorname{Kar}$ for adjoining images of all idempotents. For $M,N\in\C^P$ put
\begin{equation}\label{ideal}
 \mathcal I_P(M,N)=\sum_{Q<P}\Tr_Q^P\Hom_{\C^Q}(M,N),\qquad
 \B_P(\C)=\operatorname{Kar}(\C^P/\mathcal I_P).
\end{equation}
Write $\beta_P$ for the quotient functor, $\mathcal S_P=\B_P(\Vec_k)$. In the latter expression the action is trivial. On permutation modules compare \cite[Prop.~4.11]{Lass}. Our quotient uses all objects and retains every full-vertex source.

\begin{theorem}[Survival]\label{surv}
The category $\B_P(\C)$ of \eqref{ideal} is a Hom-finite rigid additive tensor category with $\End(\one)=k$. The indecomposables are parametrized by $(X,U)$, with $X\in\Irr(\C)^P$ and $U$ an indecomposable $kP$-module of vertex $P$. Write $[X,U]=\beta_P(U\otimes\widetilde X)$. Additively,
\begin{equation}\label{splitbr}
 \B_P(\C)\simeq\bigoplus_{X\in\Irr(\C)^P}\mathcal S_P.
\end{equation}
Braiding and pivotal structure descend whenever present equivariantly.
\end{theorem}
\begin{proof}
Composition with equivariant maps, dualization and tensoring by an identity commute with transfers. For example
$\Tr_Q^P(f)\otimes\id_N=\Tr_Q^P(f\otimes\id_N)$, and the same holds on the other side. Thus the quotient is monoidal and rigid, with all structural identities inherited. The unit survives because proper indices vanish in $k$.

An indecomposable dies precisely when its identity is a sum of proper transfers. Its endomorphism algebra is local, so one transfer is a unit. By Theorem~\ref{hig} this is equivalent to having proper vertex. A surviving indecomposable has local quotient endomorphism algebra. If two such objects become isomorphic, lift inverse maps. Their composites differ from identities by elements of proper ideals in local rings and hence are invertible. Thus the objects were already isomorphic. Finite sums of such objects are closed under summands after idempotent completion by Krull--Schmidt in the completion. For the group case compare \cite[Properties~2.1(f)]{Lass} applied to the endomorphism module.

By Proposition~\ref{invs} surviving supports are singletons. On a fixed support the space of underlying maps between two copowers identifies equivariantly with $\Hom_k(U,V)$. Taking the quotient by traces proves \eqref{splitbr}.
\end{proof}

\subsection{Multiplicities}
For fixed simples $X,Y,Z$ let $V_{XY}^Z=\Hom_\C(Z,X\otimes Y)$ with the action
\begin{equation}\label{actionv}
 g(f)=\mu_{X\otimes Y,g}\,T_g(f)\,\mu_{Z,g}^{-1}.
\end{equation}
All lifts here are the unique lifts to $P$. Compare the projective multiplicity action in \cite[Prop.~3.6 and Thm.~3.9]{BN}. The tensor product in the quotient is
\begin{equation}\label{tensorbr}
 [X,U]\otimes[Y,V]\simeq
 \bigoplus_{Z\in\Irr(\C)^P}[Z,U\otimes V\otimes V_{XY}^Z].
\end{equation}
Indeed, by evaluation the $Z$-isotypic term of the tensor product of lifts is the copower with multiplicity \eqref{actionv}. Every nonsingleton orbit term is induced from a proper subgroup and disappears by Theorem~\ref{surv}.

\begin{theorem}[Fixed-simple criterion]\label{closure}
Let $P$ be a finite $p$-group acting on a fusion category in characteristic $p$. The full additive subcategory $\C(P)$ on sums of $\bar X=[X,k]$ for $X\in\Irr(\C)^P$ is semisimple. It is tensor closed if and only if for every triple of fixed simples,
\begin{equation}\label{crit}
 V_{XY}^Z=k^{\oplus m_{XY}^Z}\oplus V',\qquad
 \text{every indecomposable summand of $V'$ has proper vertex}.
\end{equation}
In that case $\C(P)$ is fusion and
\begin{equation}\label{newrule}
 N_{\bar X\bar Y}^{\bar Z}=m_{XY}^Z
 =\dim_k(V_{XY}^Z(P))\equiv N_{XY}^Z\pmod p.
\end{equation}
\end{theorem}
\begin{proof}
Between distinct supports there are no maps, and on $\bar X$ the endomorphism ring is $k$ since transfers are proper indices on scalars. The dual lift agrees with the lift of the dual. Apply \eqref{tensorbr} with $U=V=k$ and Theorem~\ref{surv} to obtain \eqref{crit}. Apply $\Hom(\bar Z,-)$ to compute the quotient of invariants by transfers. Finally the trace of the Higman identity shows that a proper-vertex summand has dimension zero in $k$. This proves \eqref{newrule}.
\end{proof}
If all multiplicity modules are permutation modules, \eqref{crit} follows by decomposing their bases into orbits. The multiplicity is the number of fixed basis elements by \cite[Prop.~4.11]{Lass}. This includes every multiplicity-free category, where one simply retains the fixed constituents. For $P=C_2$ in characteristic two the full quotient is already $\C(P)$ since $kC_2=k[t]/(t^2)$ has just the trivial and the regular indecomposables. For a Tambara--Yamagami category with fixed distinguished simple and action on $A$ this gives the same fusion rules on $A^P$ and the distinguished object. If a nondegenerate bicharacter on $A$ is preserved and $p\nmid |A|$, its restriction to $A^P$ is nondegenerate by the orthogonal decomposition $A=A^P\times[A,P]$ obtained from the averaging idempotent. Identification of associators requires more than the multiplicity formula.

\begin{proposition}[Normalizer action and recovery of the algebra]\label{recover}
For a tensor action of $G$ on a fusion category in characteristic $p$, $N_G(P)/P$ acts on $\B_P(\C)$ preserving $\C(P)$. Let $H=C_G(P)$ act through this quotient and let $F_P:\C(P)^H\to\C(P)$ forget equivariance, using the additive category if necessary. Then
\begin{equation}\label{recalg}
 \End(F_P)\simeq\End(F)(P).
\end{equation}
\end{proposition}
\begin{proof}
Conjugation transports $\Tr_Q^P$ to $\Tr_{{}^gQ}^P$. For $x\in P$ the natural monoidal isomorphism $c_x\to\id$ on equivariant objects is $\mu_x$. Its multiplication and conjugation compatibilities are \eqref{eqobj} and the definition of $c_g$. More explicitly, choose a section $r$ of the quotient. In the product of two representatives write $r(a)r(b)=r(ab)x$ and compose the conjugation constraint with $c_{r(ab)}(\mu_x)$. Expanding three representatives gives the same map by \eqref{actioncoh} and \eqref{eqobj}. Changing section is intertwined by the same maps.

The stabilizer of $\bar X$ in $H$ is $C_{G_X}(P)$. The original intertwiners $c_g$ there are maps of $P$-objects since transporting the structure and identifying the simple could change it only by a character of $P$. Their scalar products in \eqref{factor} are unchanged after quotient. Restricting the descended action back to $H$ is equivalent to this original action. Apply \eqref{forgetalg} and \eqref{localalgebra}. Using $H/Z(P)$ in place of $H$ in the equivariantization would change the algebra.
\end{proof}

\subsection{Changing sources}
The category $\mathcal S_P$ is symmetric. For invertible objects $U_X$ of this category, take $U_\one=\one$. By \eqref{tensorbr}, the objects $[X,U_X]$ generate a fusion subcategory with exactly these simples if and only if
\begin{equation}\label{change}
 U_X\otimes U_Y\otimes\beta_P(V_{XY}^Z)
 \simeq U_Z^{\oplus m_{XY}^Z}
\end{equation}
for nonnegative integers $m_{XY}^Z$. The unit channel for $X,X^*$ forces $U_{X^*}\simeq U_X^*$. Distinct supports have no maps and an invertible source has scalar endomorphisms. Here $\beta_P$ on vector spaces means the functor to $\mathcal S_P$. Endotrivial modules, those with $U^*\otimes U$ trivial plus projectives, supply examples for $P\ne1$, cf.\ \cite[Prop.-Def.~5.9]{Lass}. For $C_3$ write $J_i$ for a unipotent block of size $i$. Modulo projectives $J_2^2=J_1$, as follows also from \eqref{aug}. Writing $V_{XY}^Z=aJ_1+bJ_2+cJ_3$, choose $\epsilon_X\in\mathbb F_2$ for the exponent of $J_2$. The equations are
\begin{equation}\label{binary}
 \epsilon_X+\epsilon_Y+\epsilon_Z=
 \begin{cases}0&a>0,\\1&b>0.\end{cases}
\end{equation}
Both equations are imposed when both coefficients are positive, making a solution impossible. There is no condition when $a=b=0$.

\section{A symmetric counterexample in characteristic three}\label{heis}
Let $H=\mathbb F_5^2\times\mathbb F_5$ have product
\begin{equation}\label{hexp}
 (v,t)(w,s)=(v+w,t+s+\tfrac12\det(v,w)).
\end{equation}
The matrix $\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$ has order three, determinant one and no fixed vector except zero. It generates $P=C_3$ acting on $H$ through the first coordinate. Take $\C=\Rep_k(H)$ in characteristic three. The $25$ linear characters and four simples $X_a$ of dimension five, indexed by nonzero central characters $a\in\mathbb F_5$, exhaust the simples. Indeed, induce any extension of a given nontrivial central character from the inverse image of a line. Its stabilizer there is exactly that abelian subgroup by the commutator pairing. Mackey's formula gives endomorphism dimension one and the sum of squares is $125$. Only the trivial linear character is fixed, and each $X_a$ is fixed. Central character and dimension give $X_aX_b=5X_{a+b}$ for $a+b\ne0$. At zero the tensor product contains every linear character once by reciprocity.

For $a+b\ne0$ let $V=\Hom_H(X_{a+b},X_a\otimes X_b)$. Then
\begin{equation}\label{hev}
 \End_k(V)\simeq\End_H(X_a\otimes X_b)
 \simeq(\End_k(X_a)\otimes\End_k(X_b))^H
 \simeq J_1\oplus8J_3
\end{equation}
as $P$-modules. In fact inverse pairs of linear characters give $25$ lines with one fixed and eight free orbits. Thus $\dim\End_{kP}(V)=9$. For a Jordan partition $(d_i)$ this dimension is $\sum_{i,j}\min(d_i,d_j)$ by solving the intertwining equations over $k[t]$. Among partitions of five with parts at most three, only $(3,2)$ gives nine. Hence $V=J_2\oplus J_3$.

Write $L=[\one,J_2]$ and $A_a=[X_a,k]$. The zero-sum product has just the fixed unit after quotient. Thus
\begin{equation}\label{hprod}
 L^2=\one,\qquad A_aA_b=
 \begin{cases}LA_{a+b}&a+b\ne0,\\ \one&a+b=0.\end{cases}
\end{equation}
The original five lifts do not close. Yet $B_0=\one$, $B_a=LA_a$ for $a\ne0$ satisfy $B_aB_b=B_{a+b}$, giving a pointed fusion subcategory on $C_5$. Here $\dim J_2(P)=1$ since the norm is $(\sigma-1)^2$. Thus the numerical Brauer coefficients happen to give an associative ring. They do not prove closure of the proposed lifts.

\section{Trivial sources, the Brauer functor and weights}
We record the functor on objects as well as the algebra quotient. Call an equivariant object a $p$-permutation object if every indecomposable summand has a source equal to the canonical lift of a fixed simple at its vertex. Equivalently, on each inertia component its module on the $p'$-cover is $p$-permutation. Indeed Proposition~\ref{invs} compares sources and the central prime-to-$p$ summand does not affect a $p$-source. For fixed $P$ let $N=N_G(P)$ and write $\bar N=N/P$. With $X$ fixed by $P$, put
\begin{equation}
 U_X(M)=\Hom_\C(X,FM),\qquad
 M(P)=\bigoplus_{X\in\Irr(\C)^P} U_X(M)(P)\otimes\bar X.
\end{equation}
Here the $P$-action is \eqref{multact} with the canonical lift. The summands carry a joint $\bar N$-equivariance: conjugation transports the spaces of maps and their traces. The $P$-action on invariant classes is trivial, with the identification by the equivariant structure of $X$. This is precisely the comparison of section products in Proposition~\ref{recover}. Equivalently restrict to $P$, apply $\beta_P$ and retain the descended $\bar N$-action. These two descriptions agree for $p$-permutation objects because each permutation basis leaves only its fixed vectors indexed by singleton orbits. This construction needs only the additive category $\C(P)$.

\begin{theorem}[Trivial-source correspondence]\label{broue}
On indecomposable $p$-permutation objects of $\C^G$, $M(P)\ne0$ if and only if $P$ lies in a vertex. For a fixed $P$, $M\mapsto M(P)$ induces a bijection from isomorphism classes with vertex $P$ to the indecomposable projectives in $\C(P)^{N/P}$. It realizes Green correspondence after inflation and the identification of the fixed simple lifts. The group statements are \cite[Thms.~4.6, 4.14 and Prop.~4.12]{Lass}.
\end{theorem}
\begin{proof}
At a constituent $X$ the ordinary Brauer quotient is computed on the uniquely lifted $P$ in the cover of $G_X$. Nonvanishing follows exactly from the classical criterion, and transport of $X$ allows every conjugate of a vertex. If $P$ itself is a vertex then all surviving supports are a single $N$-orbit. In detail, if $X=xY$ and the inertia vertex originally chosen at $Y$ is $P$, then $P\le{}^{xi}P$ for some $i\in G_Y$, so $xi\in N$. On $Y$ the stabilizer in $\bar N$ is $N_{G_Y}(P)/P$. The lifted normalizer acts on the quotient with the lifted $P$ trivial. The scalar factor is unchanged on passing to the central character summand. To see the precise factor on the quotient, choose representatives $r$ in $N_{G_Y}(P)$ and intertwiners at $r$, extending by the canonical $P$-intertwiners at $r x$ for $x\in P$. Transport preserves these intertwiners on $P$ by uniqueness. The discrepancy on multiplying $r(a)r(b)=r(ab)x$ is exactly the scalar of the descended action. Now \cite[Thm.~4.14]{Lass} identifies the image with the Green correspondent, projective over the quotient. Conversely projectives of the quotient lift on inflation to trivial-source summands of the permutation representation on cosets of the lifted $P$. They have vertex exactly that subgroup by nonvanishing there. Green correspondence gives the inverse on the cover, and the central idempotent and induction along the orbit give the stated inverse in $\C^G$.
\end{proof}

\begin{corollary}[Alperin weights in an inertia block]\label{weights}
For the $p'$-cover $\widehat I$ of $I=G_Y$ in Lemma~\ref{cover} write $\hat b$ for the covering block in the specified summand. A weight is an $\widehat I$-class of pairs $(\widehat Q,\psi)$ where $\psi$ is a defect-zero ordinary irreducible of $N_{\widehat I}(\widehat Q)/\widehat Q$ attached to $\hat b$. Attachment means that the block of the inflated character induces $\hat b$. Equivalently its local idempotent occurs under $\Br_{\widehat Q}(\hat b)$ in the normalizer. The assertion that their number equals the number of simple objects in $\mathfrak B(Y,b)$, universally at $p$, is equivalent to \cite[Conj.~2.7]{KM}.
\end{corollary}
\begin{proof}
The orbit equivalence identifies the simple objects with the simple modules of $\hat b$. In the local group the kernel character is forced by $\Br_{\widehat Q}(e_\nu)=e_\nu$. Its defect-zero labels are exactly the simple projectives in the corresponding quotient summand. The identification in Theorem~\ref{broue} makes the description independent of a rescaling of the original multiplier, since the isomorphism of twisted algebras commutes with the centralizer maps and the canonical lift on $Q$. Apply the classical assertion block by block. Conversely take the trivial category $\Vec_k$ with the given group.
\end{proof}

\begin{proposition}[Transitivity under a permutation hypothesis]\label{transitive}
Let $R\trianglelefteq P$. Suppose that for each of $R$ and $P$ every multiplicity space of a triple fixed by that group is permutation for it. Then the direct and the successive fixed-simple localizations are tensor equivalent:
\begin{equation}
 (\C(R))(P/R)\simeq\C(P).
\end{equation}
\end{proposition}
\begin{proof}
Restriction followed by $\beta_R$ carries its natural $P/R$-equivariance. Apply this to the tensor subcategory generated additively under sums, products and duals by the canonical $P$-lifts of the fixed simples. Its images lie in $\C(R)$ since the images of the generators do and $\C(R)$ is tensor closed. On fixed triples the new multiplicity space is $V(R)$, by \eqref{newrule} and the map on morphisms, with the descended action. An $R$-fixed class fixed by $P/R$ is exactly a $P$-fixed class. The $P$-permutation basis of $V$ gives a $P/R$-permutation basis on $V(R)$, hence the second localization is defined.

For the tensor comparison, take the category of words just described. On a Hom space $V$ of underlying words the first quotient map on $P$-morphisms is $V^P\to V(R)^{P/R}$, followed by the quotient at $P/R$. If $S<P$ and $R\not\le S$, rewrite $\Tr_S^P$ through $RS$. The inner sum $\Tr_S^{RS}$ is $\Tr_{S\cap R}^R$ and disappears. If $R\le S$, it becomes the proper transfer from $S/R$ and disappears at the second step. Thus the composite tensor functor factors through the direct quotient. Its source after sums and summands is $\C(P)$ by closure. It carries each generating simple to the corresponding simple, bijectively, and acts identically on scalar endomorphisms. Hence it is fully faithful and essentially surjective. This last argument requires only existence of the three tensor-closed categories.
\end{proof}

\clearpage
\part{Near-group categories and the multiplicity space}
\section{The two actions of the invertibles}
Suppose $\Irr(\C)=A\sqcup\{X\}$, where $A$ is a finite abelian group of order $n$ consisting of invertibles. Assume
\begin{equation}\label{ng}
 aX=Xa=X,\qquad X^2=\sum_{a\in A}a+\kappa X .
\end{equation}
We use juxtaposition both in the based ring and for tensor products, inserting associators by coherence. In particular $X^*=X$. Let a $p$-group $P$ act by tensor autoequivalences. It fixes $X$. Give $X$ its equivariant structure and put $V=\Hom(X,X^2)$. The issue in \eqref{crit} reduces to this one representation, since all other nonzero multiplicities are one and a one-dimensional representation of $P$ is trivial. If $\kappa=0$ there is no obstruction. The localized rules are then the Tambara--Yamagami rules on $A^P$, allowing a pointed answer when $|A^P|=1$.

Choose isomorphisms $l_a:aX\to X$ and $r_b:Xb\to X$ with the usual unit maps at $1$. Write
\begin{equation}\label{bich}
 l_a(1\otimes r_b)=\chi(a,b)r_b(l_a\otimes1).
\end{equation}
Composing two left maps and comparing with $l_{aa'}$ gives a scalar. This scalar occurs on both sides when computing \eqref{bich} for $aa'$, so it cancels. The same computation on the right makes $\chi$ a bicharacter. The following operators do not require a strict action of $A$ on $X$:
\begin{equation}
\begin{aligned}
 L_a f&=(l_a\otimes1)(1\otimes f)l_a^{-1},&
 R_b f&=(1\otimes r_b)(f\otimes1)r_b^{-1},\\
 M_b f&=(r_b\otimes1)(1\otimes l_b^{-1})f .
\end{aligned}
\end{equation}
The same cancellation makes $L$ a representation and $R$ a right representation. Transport by $t\in P$ sends $L_a$ to $L_{ta}$ and $R_b$ to $R_{tb}$, and sends $M_b$ to a scalar multiple of $M_{tb}$. In particular $\chi$ is invariant. Substitution gives $L_aM_b=\chi(a,b)M_bL_a$. In commuting $L_a$ past $R_b$ the scalar comes from the source of $f$ and is $\chi(a,b)^{-1}$. In either case the induced permutation of the left weights is transitive if $\chi$ is perfect.

\begin{lemma}[Associativity as an identity of modules]\label{paths}
For the left action on $V$ there is an isomorphism of actual $kA$-modules
\begin{equation}\label{path}
 k[A]\oplus(V\otimes V)\simeq
 \bigoplus_{b\in A} k_{\chi(-,b)}\oplus V^{\oplus\kappa}.
\end{equation}
\end{lemma}
\begin{proof}
Act on $\Hom(X,XXX)$ by inserting $a$ at the source and absorbing it at the leftmost target, as for $L_a$. Resolve the first two factors. The paths through an invertible form a free transitive set of lines indexed by $b\mapsto ab$. Translating a vector on the identity line gives a regular basis. A path through $X$ is $(f\otimes1)h$. Inserting $l_a^{-1}l_a$ on the intermediate edge gives $(L_af\otimes1)L_ah$. Now resolve the last two factors. On the path through $b$, \eqref{bich} gives $(l_a\otimes1)(1\otimes r_b^{-1})l_a^{-1}=\chi(a,b)^{-1}r_b^{-1}$. Reindexing by $b\mapsto b^{-1}$ gives the characters in \eqref{path}. A path $(1\otimes f)h$ becomes $(1\otimes f)L_ah$. Both resolutions are direct sums since $\C$ is semisimple.
\end{proof}

\begin{theorem}[Dichotomy in positive characteristic]\label{dicho}
One has $p\nmid n$. If $\kappa>0$, exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\chi=1$, $\kappa=n-1$ and $V$ consists of all nontrivial left characters, once each.
\item $\chi$ is perfect, $\kappa=mn$ for a positive integer $m$ and $V$ consists of $m$ copies of the regular module.
\end{enumerate}
\end{theorem}
\begin{proof}
If $p\mid n$ restrict \eqref{path} to a subgroup of order $p$. Let $s$ be the dimension left in $V$ after removing all free summands there. Tensoring a free module with any module gives a free module by the diagonal change of basis $x\otimes v\mapsto x\otimes x^{-1}v$. Comparing nonfree dimensions gives $s^2\ge n+\kappa s$, impossible for $s\le\kappa$.

Lift the prime-to-$p$ roots of unity multiplicatively to complex roots. Thus ordinary complex character calculations below simply count the actual weight spaces over $k$. Let $t$ be the resulting trace of $L$, let $K$ be the left radical of $\chi$ and put $r=|K|$. The operators $M_b$ permute weights by multiplication by $\chi(-,b)$, hence $t=0$ off $K$. For $1\ne a\in K$, \eqref{path} yields $t(a)^2=n+\kappa t(a)$. The positive root exceeds $\kappa$, whereas $|t(a)|\le\kappa$. Thus $t(a)=-d$ with $d>0$, $n=d(\kappa+d)$. If $r=1$, character inversion gives (ii). Otherwise a nontrivial character of $K$ has multiplicity $(\kappa+d)/r$ in the restriction. Consequently $d$ is integral. The trivial $A$-weight has multiplicity
\begin{equation}
 \frac{\kappa-d(r-1)}n=\frac1d-\frac{dr}{n}\in[0,1).
\end{equation}
It must be zero. Every $A$-character nontrivial on $K$ has multiplicity $(\kappa+d)/n=1/d$. Hence $d=1$, $r=n$ and (i) follows.
\end{proof}

\section{Reduction to a representation of dimension \texorpdfstring{$m$}{m}}
In case (i) the weight lines give a permutation basis for $P$. Indeed a stabilizer acts on its line trivially, so a vector may be transported around each orbit. Averaging over $P$ on the finite abelian $p'$-group $A$ gives an idempotent with image $A^P$ and kernel $[P,A]$ (write the group additively and invert $|P|$ modulo its exponent). Thus the number of fixed characters equals $|A^P|$. The criterion \eqref{crit} holds with local coefficient $|A^P|-1$.

For example take $q=q_0^p$ with $q_0$ a prime power and $p\nmid q(q-1)$. In the affine group $\mathbb F_q\rtimes\mathbb F_q^\times$, the nontrivial additive characters form one free orbit under the complement. Their induction gives $X$ of dimension $q-1$, also the complement of the constants in the permutation module on the affine line. The linear characters of the complement give $A$ and dimension gives $\kappa=q-2$. Field automorphisms generated by $z\mapsto z^{q_0}$ give the preceding situation. The surviving point basis in the Brauer quotient is the smaller affine line. The constant projector reduces to the constant projector there since $q=q_0$ in $k$. The resulting rules agree with those of the affine group over $\mathbb F_{q_0}$.

\begin{proposition}[Regular case]\label{regular}
In (ii) let $W=V^{L(A)}$. There is an isomorphism of $P$-modules
\begin{equation}\label{VW}
 V\simeq k[A]\otimes W,\qquad \dim W=m ,
\end{equation}
where $P$ acts on the basis $A$ by automorphisms. The canonical fixed simples close precisely when $W$ is a sum of $s$ trivial modules and indecomposables of proper vertex. In this event
\begin{equation}\label{localng}
 X_P^2=\sum_{a\in A^P}a+s|A^P|X_P,\qquad s\equiv m\pmod p
\end{equation}
for nontrivial $P$.
\end{proposition}
\begin{proof}
The $M_b$ carry $W$ bijectively to the different weights. The stabilizer of $b$ acts trivially on the operator line $kM_b$, so representatives can be transported coherently within each orbit. This proves \eqref{VW}. For a nonfixed orbit the tensor product of its permutation module with $W$ is induced from a proper subgroup. In the trace quotient there remain $|A^P|$ copies of the image of $W$. Apply \eqref{crit} and Krull--Schmidt. Each proper-vertex summand has dimension zero in $k$ since taking the ordinary linear trace in Higman's criterion multiplies by a proper index.
\end{proof}

In particular the answer is positive for $m=1$. If $m<p$, closure is equivalent to triviality of the action on $W$. For a modified lift $[X,U]$ with invertible source and unchanged invertibles, the two channels in \eqref{ng} give exactly
\begin{equation}
 U^2\simeq\one,\qquad \beta_P(W)\simeq U^{\oplus s}.
\end{equation}
The second condition uses cancellation of $|A^P|$ identical direct summands by Krull--Schmidt, not division of multiplicities in $k$. This separates tensor closure from numerical associativity, which holds formally for every near-group coefficient.

\section{The pivotal constraint and the case \texorpdfstring{$m=3$}{m=3}}
Assume (ii), $p$ odd, and let $j:\id\to(**)$ be pivotal. A monoidal automorphism of the identity is scalar on $X$, and the $X$-channel of $X^2$ forces that scalar to be one. The $aX$ channels force every other scalar to be one. The pivot is therefore unique and is preserved by $P$. Every invertible has dimension one by $aX=X$ and nonvanishing of the simple pivotal dimension (the maps to and from the unique unit summand are nonzero). Self-duality of $X$ gives equality of the two dimensions on $X$, so the pivot is spherical.

\begin{lemma}[Pairing]\label{form}
Let $u:X\to X^*$ be an isomorphism and write $u^*j_X=\nu u$. Then $\nu=\pm1$ and $W$ has a perfect $P$-invariant bilinear form of symmetry $\nu$.
\end{lemma}
\begin{proof}
Pivotal transposition squares to the identity by $j_{X^*}=(j_X^*)^{-1}$. The line of $u$ is fixed pointwise by $P$. With reversed tensor order in the dual, put
\begin{equation}
 B(f,h)\id_X=u^{-1}f^*(u\otimes u)h.
\end{equation}
This is the perfect composition pairing on the $X$-isotypic part followed by an isomorphism on the first variable. Transposition contributes $\nu^2$ at the two outputs and $\nu^{-1}$ at the input, giving $B(h,f)=\nu B(f,h)$. Equivariance follows from the duality constraints and invariance of $u$. Under this pairing $L_a$ has adjoint $R_{a^{-1}}^{-1}$. Indeed dualizing the operation on the first factor gives the right operation on the last factor by $a^*$, with isomorphism $u^{-1}(l_a^*)^{-1}(u\otimes1)$ on $Xa^*$, a scalar multiple of $r_{a^{-1}}$. The inverse scalar appears at the source. Equivalently $B(L_a f,R_{a^{-1}}h)=B(f,h)$.
Let $E_L,E_R$ denote the two averaging projections. They are adjoints. As $R_b$ moves the trivial left weight off itself for $b\ne1$, $E_LE_RE_L=E_L/n$. For $w\in W$ orthogonal to $W$, $E_Rw=0$, so $w=0$.
\end{proof}

Put $d=\dim_j X\in k$. From $d^2=n+mnd$ one gets
\begin{equation}\label{disc}
 (\dim\C)^2=(n+d^2)^2=nd^2(m^2n+4).
\end{equation}
Here the dimension on the left is global dimension, and $d$ is unrelated to the positive number in the proof of Theorem~\ref{dicho}.

\begin{proposition}[Unramified lift]\label{lift}
If $m^2 n+4\ne0$ in $k$, $W$ is the reduction of a free lattice over the Witt ring $\OO_0=W(k)$ carrying an honest $P$-action.
\end{proposition}
\begin{proof}
By \eqref{disc} and \cite[Thm.~9.3]{ENO}, lift the category and its tensor functors to $\OO_0$. Use the uniqueness for tensor functors on these fixed lifts to compare each composite with the lifted product functor. Comparisons reduce to the prescribed ones since a tensor automorphism of an equivalence is trivial by the argument for the identity. The same argument applies over the Witt ring, using free rank-one endomorphism modules of lifted simples and a split $X$-summand. Hence the comparisons are unique and satisfy the action coherence, and the lifted functors are equivalences by comparison with their inverses.

Choose a lift of $u$ and lift each equivariance map on $X$. Require the latter to carry the transported self-duality isomorphism to the chosen one. The discrepancy is a unit reducing to $1$, and rescaling changes it by a square. Since $2$ is a unit, Hensel's lemma gives a unique correcting scalar reducing to $1$. The product of two corrected maps also preserves the form and has the prescribed reduction, which proves the equivariance equations by uniqueness. The lifted multiplicity space is now a lattice with genuine action. The maps $l_a$ lift, and their scalar ambiguities cancel as before. Averaging $L_a$ is an integral idempotent commuting with $P$. Its image is free and reduces to $W$.
\end{proof}

\subsection{Cyclic restriction}
For $C=\langle z\rangle$ of order $p$ let $J_i=k[t]/(t^i)$ with $z=1+t$. These are all indecomposables, by Jordan form. The norm is $t^{p-1}$, so the ordinary Brauer quotient has dimension one for $i<p$ and zero for $i=p$. In the additive trace quotient the $J_i$ for $i<p$ remain distinct.

\begin{lemma}\label{lattice}
On restriction to $C\le P$, under the hypotheses of Proposition~\ref{lift},
\begin{equation}\label{abc}
 W|_C=aJ_1\oplus bJ_{p-1}\oplus cJ_p,\qquad
 m=a+(p-1)b+pc .
\end{equation}
For a symmetric form $b$ is even. For an alternating form $a,c$ are even.
\end{lemma}
\begin{proof}
Write $R=\OO_0$, let $L$ be the lattice, and let $T=L^C$. The quotient $L/T$ is torsion free over $R$ and annihilated by $1+\cdots+z^{p-1}$. Thus it is free over $S=R[\zeta_p]$, a discrete valuation ring by the Eisenstein polynomial $\Phi_p(1+t)$. If $T=R^e$ and $L/T=S^f$, the extension is classified by an $e$ by $f$ matrix over $k$. Indeed the sequence $0\to R\to RC\to S\to0$, with $1$ sent to the norm, computes $\Ext^1_{RC}(S,R)=R/pR$, since augmentation of the norm is $p$. Row and column operations lift over $R,S$ respectively. Each pivot contributes one $RC$ and the remaining summands split. Reduction gives \eqref{abc}.

Let $N=z-z^{-1}$. It is skew adjoint and has the same Jordan sizes as $z-1$. The pairing $B(x,N^{i-1}y)$ on $\ker N^i$ has radical $\ker N^{i-1}+N\ker N^{i+1}$. Indeed $N^{i-1}x$ must belong to $(\ker N^i)^\perp=\im N^i$, and writing it as $N^i w$ forces $N^{i+1}w=0$. The quotient has dimension the number of blocks of size $i$, and symmetry $\nu(-1)^{i-1}$. An alternating perfect form has even dimension.
\end{proof}

Tensor the augmentation sequence with $J_{p-1}$. The middle term is free of rank $p-1$ and the projective cover of $J_{p-1}$ has kernel $J_1$. Splitting off the redundant projectives gives
\begin{equation}\label{aug}
 J_{p-1}\otimes J_{p-1}\simeq J_1\oplus(p-2)J_p .
\end{equation}
Recall that an endo-permutation module is a module whose endomorphism space is permutation under conjugation, cf.\ \cite[Properties~5.3 and Prop.-Def.~5.4]{Lass}. For \eqref{abc} this is equivalent to $ab=0$. Indeed the mixed tensor products contribute $2ab$ summands $J_{p-1}$ to the endomorphism module, and the other terms are permutation by \eqref{aug}. For $P=C$ the same condition is equivalent to existence of the modified source above. Sufficiency follows by taking $J_1$ or $J_{p-1}$, and necessity follows since an invertible source is indecomposable in the quotient. The canonical choice works exactly for $b=0$.

\begin{theorem}[Small orthogonal multiplicities]\label{small}
Assume the regular case, $p$ odd, a pivotal structure, $p\nmid m^2n+4$, and $\nu=1$. If $m<2(p-1)$, the action on $W$ is trivial or factors through a cyclic quotient of order $p$ acting by a permutation basis. For a nontrivial action the coefficient in \eqref{localng} is $(m-p)|A^P|$. In particular for $m=p$ the conclusion holds for every pivotal example without any additional dimension or sign assumption.
\end{theorem}
\begin{proof}
Take the image of $P$ on the unramified lattice. On its fraction field an element of order $p^2$ would require a primitive $p^2$-root, of degree $p(p-1)$ by Eisenstein. A noncyclic image of exponent $p$ contains $C_p\times C_p$ by adjoining an element outside a central subgroup of order $p$. A faithful representation on this subgroup contains characters in at least two independent directions, each accompanied by its full orbit of $p-1$ Galois conjugates. Thus only a cyclic image of order $p$ or a trivial image is possible. Apply Lemma~\ref{lattice} to this image, with the form on the reduction. The bound and parity force $b=0$, $c\le1$. An inflated regular summand is induced from the kernel, so contributes nothing. Finally for $m=p$, \eqref{disc} has nonzero right side, the odd dimension forces symmetry and $p<2(p-1)$.
\end{proof}

\begin{corollary}[Multiplicity three]
In characteristic three the pivotal regular case with $\kappa=3n$ has $W=3k$ or $W=k[P/K]$ for a normal subgroup $K$ of index three. The localized coefficient is respectively $3|A^P|$ or zero. If $A^P=1$ only the latter occurs.
\end{corollary}
\begin{proof}
In the first case with $A^P=1$ the localized category would have rank two with $Y^2=1+3Y$. It inherits pivotal duality since the tensor ideal is dual-stable and the pivot is equivariant. Alternatively, the pivotal maps on the full subcategory descend directly. Its dimension is nonzero by \eqref{disc} with $n=1$. Lifting by \cite[Thm.~9.3]{ENO} contradicts \cite[Main Theorem]{O} (one may descend the finitely many characteristic-zero structure constants to a finitely generated field and embed it into $\CC$).
\end{proof}
For $p\ge5$ and $m=3$ under the dimension hypothesis the action is trivial. Characteristic two requires a separate argument. The square-root normalization in the lift and the parity test in Lemma~\ref{lattice} both used odd characteristic.

\begin{example}[The rules $C_7+42$]\label{case42}
Suppose such a pivotal category in characteristic three carries a $C_3$-action nontrivial on $C_7$. Then $m=6$, $A^P=1$ and $m^2 n+4=256$. In the symmetric case the possible triples $(a,b,c)$ in \eqref{abc} are
\begin{equation}
 (6,0,0),\quad (3,0,1),\quad(0,0,2),\quad (2,2,0).
\end{equation}
In the alternating case they are $(6,0,0),(4,1,0),(2,2,0),(0,3,0),(0,0,2)$. In the pure cases $ab=0$ a modified source gives a rank-two category of coefficient $a+b$. The source category inherits the usual pivotal structure of representations and the modified subcategory is closed under it. A positive coefficient here is $3$ or $6$, excluded by the preceding lifting argument. Thus among the endo-permutation possibilities only $2J_3$ remains. The other possibilities are genuine obstructions at the level of modules. This computation does not assert realization of an action or a reduction of any complex category.
\end{example}

\begin{problem}
Must $W$ be endo-permutation for every pivotal action in the regular case? The smallest mixed dimensions allowed by the cyclic parity test are $2p-1$ in the symmetric case and $p+1$ in the alternating case. For noncyclic groups even an endo-permutation cap must satisfy the square condition in the relative trace quotient. Determine when closure at a normal subgroup and on the subsequent quotient implies closure for the original action, in view of Proposition~\ref{transitive}.
\end{problem}

\clearpage
\part{Crossed braidings and ordinary labels}
\section{Coherence conventions for the marking}

\begin{definition}[$G$-crossed braided fusion category]\label{crossed}
We spell out the non-strict version of \cite[Defs.~2.6, 2.10, equations (10)--(12)]{GNN}. In this definition juxtaposition means tensor product and a subscript on an identity specifies its object. Write $a_{X,Y,Z}:(XY)Z\to X(YZ)$, $\ell_X:\one X\to X$, $r_X:X\one\to X$ for the natural associator and unit isomorphisms of a finite split semisimple linear category with bilinear tensor product and simple unit. They obey
\begin{equation}
\begin{aligned}
 a_{W,X,YZ}a_{WX,Y,Z}
 &=(1_W\otimes a_{X,Y,Z})a_{W,XY,Z}(a_{W,X,Y}\otimes1_Z),\\
 (1_X\otimes\ell_Y)a_{X,\one,Y}&=r_X\otimes1_Y,\qquad \ell_\one=r_\one .
\end{aligned}
\end{equation}
Each object has a left dual $D$ with $e:DX\to\one$, $i:\one\to XD$ and a right dual $D'$ with $e':XD'\to\one$, $i':\one\to D'X$. For each of the pairs $(X,D,e,i)$ and $(D',X,e',i')$, denoted generically by $(U,V,E,I)$, the identities are
\begin{equation}
\begin{aligned}
 r_U(1_U\otimes E)a_{U,V,U}(I\otimes1_U)\ell_U^{-1}&=1_U,\\
 \ell_V(E\otimes1_V)a^{-1}_{V,U,V}(1_V\otimes I)r_V^{-1}&=1_V.
\end{aligned}
\end{equation}
This specifies the fusion category $\F$. We require the following additional data and identities.

\smallskip\noindent\textit{Grading.}
There is a direct sum of full abelian subcategories $\F=\bigoplus_{g\in G}\F_g$ with zero morphisms between distinct components, $\one\in\F_1$, $\F_g\F_h\subseteq\F_{gh}$ and both duals of $\F_g$ in $\F_{g^{-1}}$. Faithfulness means every component is nonzero and is imposed for the modular markings below.

\smallskip\noindent\textit{Tensor action.}
Use Definition~\ref{act} with \eqref{actioncoh} and require $T_x(\F_g)=\F_{xgx^{-1}}$ up to isomorphism. The natural tensorators $J^x_{U,V}:T_xU\,T_xV\to T_x(UV)$ and unit maps $j^x:\one\to T_x\one$ are isomorphisms. For $T=T_x$, $J=J^x$, $j=j^x$,
\begin{equation}
\begin{aligned}
 T(a_{U,V,W})J_{UV,W}(J_{U,V}\otimes1)
 &=J_{U,VW}(1\otimes J_{V,W})a_{TU,TV,TW},\\
 T(\ell_U)J_{\one,U}(j\otimes1)&=\ell_{TU},&
 T(r_U)J_{U,\one}(1\otimes j)&=r_{TU}.
\end{aligned}
\end{equation}
The comparison maps and the action unit obey
\begin{equation}
\begin{aligned}
 \gamma_{x,y,UV}T_x(J^y_{U,V})J^x_{T_yU,T_yV}
 &=J^{xy}_{U,V}(\gamma_{x,y,U}\otimes\gamma_{x,y,V}),\\
 \gamma_{x,y,\one}T_x(j^y)j^x&=j^{xy},\\
 J^1_{U,V}(\iota_U\otimes\iota_V)&=\iota_{UV},&\iota_\one&=j^1 .
\end{aligned}
\end{equation}
Here and below $1$ in a tensor of maps denotes the identity on the indicated unchanged factor.

\smallskip\noindent\textit{Crossed braiding.}
For $X\in\F_g$ and any $Y$ take isomorphisms $c_{X,Y}:XY\to T_gY\,X$, additive in the homogeneous decomposition of the first variable. For $f:X\to X'$ in $\F_g$ and $h:Y\to Y'$ require $(T_gh\otimes f)c_{X,Y}=c_{X',Y'}(f\otimes h)$. Put $d=xgx^{-1}$ and $q_{x,g,Y}=\gamma_{d,x,Y}^{-1}\gamma_{x,g,Y}$. Equivariance is
\begin{equation}
 c_{T_xX,T_xY}=(q_{x,g,Y}\otimes1)
 (J^x_{T_gY,X})^{-1}T_x(c_{X,Y})J^x_{X,Y}.
\end{equation}
The first hexagon starts at $X(YZ)$ and ends at $T_g(YZ)X$:
\begin{equation}\label{crosshex1}
\begin{aligned}
 c_{X,YZ}={}&(J^g_{Y,Z}\otimes1_X)a^{-1}_{T_gY,T_gZ,X}
 (1_{T_gY}\otimes c_{X,Z})\\
 &{}\circ a_{T_gY,X,Z}(c_{X,Y}\otimes1_Z)a^{-1}_{X,Y,Z}.
\end{aligned}
\end{equation}
For $Y\in\F_h$ the other starts at $(XY)Z$ and ends at $T_{gh}Z\,(XY)$:
\begin{equation}\label{crosshex2}
\begin{aligned}
 c_{XY,Z}={}&(\gamma_{g,h,Z}\otimes1_{XY})a_{T_gT_h Z,X,Y}
 (c_{X,T_h Z}\otimes1_Y)\\
 &{}\circ a^{-1}_{X,T_h Z,Y}(1_X\otimes c_{Y,Z})a_{X,Y,Z}.
\end{aligned}
\end{equation}
We record the unit compatibilities explicitly, including the action unit:
\begin{equation}
 c_{X,\one}=(j^g\otimes1_X)\ell_X^{-1}r_X,\qquad
 c_{\one,Y}=(\iota_Y\otimes1_\one)r_Y^{-1}\ell_Y .
\end{equation}
These equations specify the crossed braiding. A pivotal structure or ribbon twist is additional data.
\end{definition}

\begin{proposition}[Descent of the braiding]
On equivariant objects $(X,\mu),(Y,\eta)$ the braiding restricts on the homogeneous summand $X_gY$ to
\begin{equation}
 X_gY\xrightarrow{c_{X_g,Y}}T_gY\,X_g
 \xrightarrow{\eta_g\otimes1}YX_g .
\end{equation}
\end{proposition}
\begin{proof}
The equivariance equation for $c$ inserts $q_{x,g,Y}$ when applying $T_x$. Composing with $\eta_dT_d(\eta_x)$ cancels its first comparison and gives $\eta_xT_x(\eta_g)$ by \eqref{eqobj}. Naturality with respect to $\mu_x$ finishes the equivariance square. In \eqref{crosshex1} the product structure on $YZ$ is $(\eta_g\otimes\zeta_g)(J^g_{Y,Z})^{-1}$, cancelling $J^g$. In \eqref{crosshex2} use $\zeta_{gh}\gamma_{g,h,Z}=\zeta_gT_g(\zeta_h)$. These are the two ordinary hexagons. The unit equalities reduce in the same way.
\end{proof}
For the marked ribbon structure the crossed twist on a homogeneous object has target $T_g X$. Its composite with $\mu_g$ is the equivariant twist. For a simple $Y$ this explains the scalar in \cite[Thm.~9.2]{LIB}. It also explains why the degree element belongs to its own inertia group.

\section{Chains and inertia blocks}\label{dade:sec:inertia}

Fix a prime $p$ and a sufficiently large splitting $p$-modular system
$(K,\OO,k)$ with $\OO$ complete, $\operatorname{char}K=0$ and
$\operatorname{char}k=p$. We fix a place above $p$, with $v(p)=1$.
We take $k$ finite and sufficiently large to split the cyclic trace algebras, their degree-one parts, all their Brauer quotients and the invariant algebras used below. Only finitely many such algebras occur in each argument. All categories before
reduction are over $\CC$. All cocycles used for multiplicity spaces have
root-of-unity values. We identify a block with its central idempotent
and use the unique integral lift to select ordinary representations.

Write $\mm$ for the maximal ideal of $\OO$ and put a bar over
coefficients to denote reduction modulo $\mm$. We choose the splitting
system for the finite collection of groups and categories in
each argument. We use $v_p$ on rational numbers and its fixed extension
$v$ on algebraic numbers. For a group $S$, write $O_p(S)$ for its
largest normal $p$-subgroup.

\begin{definition}[Normal chains]\label{dade:def:chain}
For a finite group $L$ and a central $p$-subgroup $A$, let $\N(L,A)$
consist of the chains
\begin{equation}\label{dade:eq:chain}
 \sigma=(A=Q_0<Q_1<\cdots<Q_r=Q),\qquad
 Q_i\trianglelefteq Q,\qquad L_\sigma=\bigcap_{i=0}^r N_L(Q_i),
\end{equation}
where the $Q_i$ are $p$-subgroups. The length $\ell(\sigma)$ is $r$, including zero.
Write $\N(L)=\N(L,1)$. In a sum modulo a group we take one representative
per conjugacy orbit. We also write $N_L(\sigma)=L_\sigma$.
In particular $C_L(Q)\le L_\sigma\le N_L(Q)$
and $Q\trianglelefteq L_\sigma$.
\end{definition}

\subsection{The multiplicity space}
Let a finite group $G$ act on a complex fusion category $\C$ by tensor
autoequivalences $T_g$. For a simple $Y$, let $I=G_Y$ be the stabilizer
of its isomorphism class. Choosing isomorphisms $T_iY\to Y$ for $i\in I$
gives a multiplier $\alpha_Y$ on the multiplicity space, with convention
$u_i u_j=\alpha_Y(i,j)u_{ij}$. A simple equivariant object has a single
orbit of constituents, since the sums over separate orbits are equivariant
subobjects. Its multiplicity space at $Y$ is an irreducible
$K_{\alpha_Y}I$-module $\pi$. Conversely, the intertwining maps on
$Y\otimes\pi$ satisfy the equivariance equations because the two
multipliers are inverse. Transporting over $G/I$ gives the simple
$S_{Y,\pi}$, since any subobject is determined by its multiplicity
subspace at $Y$.

\begin{definition}[Inertia block and inertia defect]\label{dade:def:inertia}
For the action of a finite group $G$ on a complex fusion category $\C$,
a prime $p$, a simple orbit representative $Y$ and a primitive central
idempotent $b$ of $k_{\bar\alpha_Y}I$, where $I=G_Y$, put
\begin{equation}\label{dade:eq:inertia}
 \mathfrak B(Y,b)=\{S_{Y,\pi}\mid\pi\in\Irr(K_{\alpha_Y}I,b)\},
 \qquad \din(Y,\pi)=v_p(|I|/\dim\pi).
\end{equation}
For $Q\le I$ a $p$-subgroup, $\br_Q^\alpha$ on the reduced twisted
algebra deletes the basis coordinates outside $C_I(Q)$ on invariants
under conjugation by the $u_q$. A defect group of $b$ is a maximal
$Q$ with $\br_Q^\alpha(b)\ne0$. For $\sigma\in\N(I)$ with last group
$Q$ define
\begin{equation}\label{dade:eq:localweight}
 k_d(b,\sigma)=
 \#\{\rho\in\Irr(K_{\alpha_Y}I_\sigma,\br_Q^\alpha(b))
       \mid v_p(|I_\sigma|/\dim\rho)=d\}.
\end{equation}
Here and below the cocycle on a subgroup is the restriction.
The idempotent in \eqref{dade:eq:localweight} is central in the local
twisted algebra and can select several blocks.
\end{definition}

\begin{remark}[Independence of choices]\label{mrt:rem:choices}
Changing intertwiners replaces the factor set by a coboundary and
rescales each twisted basis vector by a unit. Indeed the ratio of
two root-of-unity factor sets has finite order, so a cochain inducing
this coboundary has a power which is a character of a finite group.
It is therefore unit-valued after extending the splitting system.
The isomorphism of twisted orders thus obtained commutes with deletion
of coordinates. Conjugation transports the construction to another
representative in the orbit, and an element of $G_Y$ acts by an inner
automorphism of its twisted algebra. In particular the inertia
partition and \eqref{dade:eq:inertia} are independent of these choices.
\end{remark}

\section{Integral orders, decomposition numbers and the three main theorems}
A modular system for the multiplicity algebra suffices for the next assertions. No reduction of the associator of the complex fusion category is required. Set $R=\OO_{\alpha_Y}I$, $R_K=K\otimes R$ and $\bar R=k\otimes R$. We use finite left modules. If a compatible integral form of the whole category has been chosen with split simple reduction and matching intertwiners, the construction is its ordinary decomposition map on this orbit, by evaluation. Without those extra data it is a map between the two multiplicity theories.

\begin{definition}
For a simple $R_K$-module $\pi$ choose an $R$-stable full lattice $L_\pi$. Such a lattice is obtained by adding the translates of an arbitrary lattice under the finitely many $u_i$, since all structure constants are units. For $S$ simple over $\bar R$ define
\begin{equation}\label{decomp}
 d_{\pi S}=[L_\pi/\mm L_\pi:S],\qquad C_{ST}=[P_T:S],
\end{equation}
where $P_T$ is a projective cover of $T$, and brackets denote composition multiplicity. We write $D_Y=(d_{\pi S})$ and $C_Y=(C_{ST})$.
\end{definition}

\begin{theorem}[Brauer reciprocity]\label{recip}
The numbers \eqref{decomp} are independent of the lattices. If $\widehat P_S$ lifts $P_S$ projectively to $R$, then
\begin{equation}
 [K\otimes \widehat P_S:\pi]=d_{\pi S},\qquad C_Y=D_Y^{\,t}D_Y.
\end{equation}
The matrices split into inertia blocks. The corresponding statements for group rings are \cite[Thm.~9.5.4 and Cor.~9.5.6]{Webb}.
\end{theorem}
\begin{proof}
Choose a primitive idempotent $\bar e$ with $\bar R\bar e=P_S$ as in \cite[Thms.~7.3.8--7.3.10]{Webb}. Lift through successive powers of $\mm$ using \cite[Thm.~7.3.5]{Webb} and completeness. Then $Re$ is a projective lift. On a simple module $T$, $\dim\bar e T$ equals $\delta_{ST}$ because $\Hom(P_S,T)$ factors through the simple head. The functor $\bar e(-)$ is exact. Consequently
\begin{equation}
 d_{\pi S}=\dim_k\bar e(L_\pi/\mm L_\pi)
 =\operatorname{rank}_{\OO}e L_\pi
 =\dim_K e\pi
 =\dim_K\Hom_{R_K}(R_K e,\pi).
\end{equation}
The generic algebra is split semisimple, proving reciprocity and independence. For idempotents $e_S,e_T$ lifting the two projectives, compute the rank of the direct summand $e_S R e_T$ first on the special fibre and then on the generic fibre. The results are $C_{ST}$ and $\sum_\pi d_{\pi S}d_{\pi T}$. A central block idempotent can be lifted by lifting it first as an idempotent. Both off-diagonal corners vanish by Nakayama's lemma since they vanish modulo $\mm$ and are direct summands as lattices. The resulting central lift is unique, as two central lifts have orthogonal differences reducing to zero. This also proves the block assertion.
\end{proof}
One must use the whole row set of the twisted order in this proof. Extracting a single scalar slice of the decomposition matrix of a covering group with central $p$-kernel and retaining the Cartan matrix of the covering group generally gives the wrong answer. For example $C_p$ in characteristic $p$ has Cartan entry $p$ while its trivial quotient has entry $1$.

\begin{example}
For the inversion example of Example~\ref{pg} choose the trivial multipliers. Ordering by the fixed orbit and the free orbit gives
\begin{equation}
 D=\begin{pmatrix}1&0\\1&0\\0&1\end{pmatrix},\qquad
 C=\begin{pmatrix}2&0\\0&1\end{pmatrix}.
\end{equation}
For Example~\ref{s3}, at the identity orbit the three ordinary rows are $(1,0),(0,1),(1,1)$, by the augmentation plane in characteristic three. The second orbit has three copies of $(1)$. Thus the Cartan blocks are $\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$ and $(3)$. Compare the ordinary calculations \cite[Ex.~9.5.7]{Webb}.
\end{example}

\subsection{Subsections}
In the prime-to-$p$ cover setting, let $L$ be the scalar cover, $\hat b$ the ordinary covering block, $x\in I$ a $p$-element, $\hat x$ its unique $p$-lift. Put $C=C_L(\hat x)$ and write $C_{p'}$ for its $p$-regular elements. Let $\hat c$ range over all blocks of $C$ over the prescribed central $p'$-character. By Lemma~\ref{cover} each corresponds to a twisted block $c$ of $C_I(x)$. The pair $(x,c)$ is a subsection of $b$ precisely when $c\Br_{\langle x\rangle}(b)=c$.
\begin{proposition}[Second main theorem on a multiplicity space]
For $\chi\in\Irr(\hat b)$ and $\psi\in\Irr(\hat c)$ the implication
\begin{equation}
 \sum_{y\in C_L(\hat x)_{p'}}\chi(\hat x y)\overline{\psi(y)}\ne0
 \quad\Longrightarrow\quad c\Br_{\langle x\rangle}(b)=c
\end{equation}
holds with ordinary complex conjugation on character values. In particular if $x$ belongs to no conjugate of the defect group, the function $y\mapsto\chi(\hat x y)$ vanishes on the $p$-regular elements of the centralizer.
\end{proposition}
\begin{proof}
For $y\in C_{p'}$ write $\chi(\hat x y)=\sum_{\phi\in\operatorname{IBr}(C)}d^{\hat x}_{\chi\phi}\phi(y)$ in irreducible Brauer characters. By \cite[Thm.~2, p.~77]{Nagao}, only blocks under $\Br_{\langle\hat x\rangle}(\hat b)$ contribute. Different blocks are orthogonal for the Hermitian product on $C_{p'}$. Indeed, the projective indecomposable characters vanish on $p$-singular elements and span the Brauer character space of their block over $\CC$ by nonsingularity of the Cartan matrix. Ordinary orthogonality across blocks now applies. Thus a nonzero sum forces $\hat c\Br_{\langle\hat x\rangle}(\hat b)=\hat c$, which descends by Lemma~\ref{cover}. If $x$ lies in no conjugate of a defect group, the Brauer image is zero, so every coefficient vanishes.
\end{proof}
Here the hypothesis on the scalar kernel avoids replacing the actual $p$-element by several lifts. The first main theorem for the orbit is Theorem~\ref{pairs}. The third main theorem applies at the unit orbit, with the trivial factor set: a centralizer block belongs to the principal block precisely when it is principal, by \cite[Thm.~3.4]{KM}. A nontrivial scalar summand has no preferred trivial module.

\section{Marked modular categories and geometric blocks}\label{mrt:sec:markings}
We recall the definitions of geometric blocks and numerical defect from \cite[Defs.~2.1 and 3.1]{LIB}. Relative defect groups depend on a marking \cite[Def.~12.1]{LIB}.

A marking of a complex modular category $\M$ is a full Tannakian
subcategory $\Rep(G)$ with trivial twist. By \cite[Thm.~2.12]{GNN} it determines a crossed braided category. Its de-equivariantization
$\F$ is the category of modules over $\Fun(G)$ in $\M$. Write
\begin{equation}\label{dade:eq:mark}
 \F=\bigoplus_{g\in G}\F_g,\qquad
 \D=\F_1,\qquad \M_U=\Big(\bigoplus_{g\in U}\F_g\Big)^U
 \quad (U\leq G),\qquad \M_G\simeq \M .
\end{equation}
We use the descended spherical structure. For a label $X=(Y,\rho)$
of $\M_U$ with $Y\in\F_g$, put $J=U_Y$. Its sector in the original
marking is $g^G$, and its twist is denoted by $\theta_X$. Write
$d_Y$ for the spherical dimension and $\mathcal D_{\D}$ for a square
root of the global dimension of $\D$. The numerical defect
$\delta_X=-v(S_{0X}^{\M_U})$ for the normalized modular matrix satisfies
\begin{equation}\label{dade:eq:delta}
 \delta_X=\Delta_Y+\din(X),\qquad
 \Delta_Y=v(\mathcal D_{\D}/d_Y),\qquad
 \din(X)=v_p(|J|/\dim\rho).
\end{equation}
This follows from \cite[Def.~3.1 and (9.1)]{LIB}. The quantity
$\Delta_Y$ is unchanged when passing to a subgroup containing $g$.
The crossed twist gives $g\in Z(G_Y)$, and
$\theta_X=\omega_Y\rho(u_g)$, with the last factor read as a scalar
and $\omega_Y$ independent of $U,\rho$ for compatible choices
\cite[Thm.~9.2 and \S20.1]{LIB}. In particular $u_g$ is central in
the twisted algebra of $G_Y$.

More explicitly, for a simple label $X$ of $\M_U$ with normalized
modular matrix $S^{\M_U}$ we have
\begin{equation}\label{mrt:eq:codeg}
 f_X=\frac1{(S^{\M_U}_{0X})^2}
 =\left(\frac{|U_Y|\,\mathcal D_{\D}}{\dim\rho\,d_Y}\right)^2,\qquad
 \delta_X=\tfrac12 v(f_X).
\end{equation}
Here $f_X$ is the formal codegree of the character indexed by $X$.
Squaring makes the formula independent of the choice of square root.
We use compatible spherical structures for all the subgroups
as in \cite[(9.1) and Def.~3.1]{LIB}.

\subsection{Cyclic traces and the relative defect group}

The geometric $p$-blocks are the fibres of reduction of the ring
characters $\lambda_X$ indexed by the modular columns, where
$\lambda_X(W)=S_{W^*,X}/S_{0,X}$ in the convention of
\cite[Def.~2.1 and (2.1)]{LIB}. Fix a $p'$-element $s\in G$ and
$H=C_G(s)$. The cyclic trace algebra is
\begin{equation}\label{dade:eq:cyclic}
 \bar A_s=k\otimes_{\OO}\left(
 K_0(\F^{\langle s\rangle})
 \otimes_{K_0(\Rep\langle s\rangle),\,\mathrm{ev}_s}\OO\right),
 \qquad \mathrm{ev}_s([V])=\operatorname{tr}(s\mid V).
\end{equation}
It has one basis line per $s$-stable simple, with a choice of cyclic
structure. The algebra is $H$-graded. For homogeneous $x$ of degree
$t$ one has $xy={}^{t}y\,x$, where $\,{}^{t}y$ denotes transport by
$t\in H$ on the cyclic trace algebra. In particular the degree-one algebra
is central. Write $\bar A_s[U]$ for the subalgebra in degrees in $U$
when $s\in U$. For $Q\leq H$ a $p$-subgroup, $\br_Q$ denotes the
Brauer quotient on $Q$-invariants, modulo the sum of transfers from
proper subgroups of $Q$. We write $\bar A_s(Q)$ for this quotient.
The map deletes the basis coordinates moved by $Q$.
These are \cite[(11.1)--(11.3)]{LIB}.

By \cite[Thm.~11.4 and Def.~12.1]{LIB}, a geometric block over $s^G$
is given by a primitive idempotent $b\in\bar A_s^H$. We write $B=(s,b)$.
A relative defect group $P$ is a maximal $p$-subgroup of $H$ such that
$\br_P(b)\ne0$. All label degrees in $B$ can be written, after
conjugation, as $g=su$ with $u$ a $p$-element in $H$.

For a geometric block $B$ put
\begin{equation}\label{mrt:eq:height}
 d_B=\max_{X\in B}\delta_X,\qquad h_B(X)=d_B-\delta_X,\qquad
 B^0=\{X\in B\mid h_B(X)=0\}.
\end{equation}
Thus $d_B$ denotes numerical block defect and $P$ denotes a
relative defect group. For chosen $P$, its relative normalizer
correspondent is written $B^\sharp$ in $\M_{N_G(P)}$. It has the same
numerical defect. In parameters $(s,b)$ and $(s,b^\sharp)$ the
matching rule reads $\br_P(b)=\br_P(b^\sharp)$
\cite[Lem.~12.2 and Thm.~12.3]{LIB}.

\section{Geometric blocks and inertia blocks of equivariantizations}
\label{mrt:sec:refinement}

To compare the geometric blocks of \cite[Def.~2.1]{LIB} with inertia blocks, fix a marking as in \eqref{dade:eq:mark}. The two partitions have the
same underlying set. We first compare the integral orders that define
them. Put $R_{\OO}(\M)=\OO\otimes_{\mathbb Z} K_0(\M)$. An integral
block idempotent $e_B$ in this ring has column value $1$ on $B$ and
$0$ on its complement, by \cite[Def.~2.1 and the paragraph following it]{LIB}.

\begin{theorem}[Refinement of geometric blocks]\label{mrt:thm:refinement}
Let $\M$ be a complex modular category with a full Tannakian
subcategory $\Rep(G)$ of trivial twist. At a prime $p$ fix a splitting
system and a place as above. The inertia blocks of the equivariantization
$\F^G\simeq\M$ refine the geometric $p$-blocks. More precisely, there
is a canonical surjection
\begin{equation}\label{mrt:eq:theta}
 \Theta:\Bl_p^{\mathrm{in}}(\F^G)\longrightarrow
              \Bl_p^{\mathrm{geo}}(\M),\qquad
 \mathfrak B(Y,c)\longmapsto B
 \quad\text{if }\mathfrak B(Y,c)\subseteq B .
\end{equation}
This holds also for the marked modular categories $\M_U$ of
\eqref{dade:eq:mark} for every $U\le G$.
\end{theorem}
\begin{proof}
For $Y\in\Irr(\F_g)$ set $I=G_Y$. Take the cyclic trace $\Phi_g$,
which evaluates $g$ on the multiplicity spaces for $g$-stable simples
with chosen cyclic structures, using their free $\OO$-span $A_g$
as in \cite[Lem.~13.2]{LIB}. Compose it with the double-braiding
partial trace on $Y$ from \cite[Lem.~13.3, (13.4)]{LIB}. This gives
\begin{equation}\label{mrt:eq:Omega}
 \Omega_Y=\Psi_Y\Phi_g:R_{\OO}(\M)\longrightarrow
 Z(\OO_{\alpha_Y}I),\qquad
 \lambda_{S_{Y,\pi}}=\omega_\pi\circ\Omega_Y .
\end{equation}
Here $\omega_\pi$ denotes the ordinary central character of the
multiplicity representation $\pi$. The image is central because it
acts by a scalar in each irreducible representation after extension
to $K$, and the twisted order embeds in that algebra.
Consequently
\begin{equation}\label{mrt:eq:projector}
 E_{B,Y}=\Omega_Y(e_B)\in Z(\OO_{\alpha_Y}I)
\end{equation}
is an integral idempotent. Indeed, multiplicativity follows already
from the scalar identities in~\eqref{mrt:eq:Omega}, since the ordinary
irreducible representations separate the elements of the split
semisimple algebra. A primitive twisted block idempotent can
meet only one of these pairwise orthogonal idempotents, which sum to
the identity. By \eqref{mrt:eq:Omega} its ordinary labels then all lie
in that geometric block. Every geometric block has a label, proving
surjectivity. Transport of the traces and a change of intertwiners
give the same partition by Remark~\ref{mrt:rem:choices}. The argument
applies verbatim with $U$ acting on the components in $U$.
\end{proof}

\subsection{The map of orders in coordinates}
Here are further details of the construction of \cite[Lem.~13.3]{LIB}, in the conventions of Definition~\ref{crossed}. Choose for each $g$-fixed simple $Z$ an isomorphism $\phi_Z:T_g Z\to Z$ satisfying the cyclic equivariance condition. Such a choice exists since its cyclic product is initially a nonzero scalar which can be corrected by taking a root. For $V=(FV,\mu)$ the coordinate of $\Phi_g[V]$ at $(Z,\phi_Z)$ is the trace on $\Hom(Z,FV)$ of
\begin{equation}
 f\longmapsto \mu_g T_g(f)\phi_Z^{-1}.
\end{equation}
Changing $\phi_Z$ by a cyclic character multiplies the basis element and this coefficient by inverse factors. Components moved by $g$ have no diagonal contribution. A fixed $Z$ has degree $t\in C_G(g)$. For $t\in I$ let $c_t^Y:T_tY\to Y$ be the chosen inertia intertwiner. Write $c_{Y,Z}$ for the crossed braiding. Our $S$-matrix dualizes its first entry, so $S_{W^*,X}/S_{0,X}$ uses the positive double braiding of $W$ and $X$ as in \cite[Def.~2.1, (2.1)]{LIB}. Define
\begin{equation}\label{explicitpartial}
 a_Z\,1_Y=\operatorname{ptr}^{\,r}_Z
 \left((c_t^Y\otimes1_Z)c_{Z,Y}
       (\phi_Z\otimes1_Y)c_{Y,Z}\right).
\end{equation}
The right partial trace closes the $Z$ strand by coevaluation $\one\to ZZ^*$ and right evaluation $ZZ^*\to\one$ using the pivot, with $Y$ unchanged. With no normalization by $d_Z$ one gets
\begin{equation}
 \Psi_Y[Z,\phi_Z]=
 \begin{cases}
 a_Zu_t&t\in I,\\
 0&t\notin I.
 \end{cases}
\end{equation}
For $t\notin I$ the partial trace before the last identification would be a map $Y\to T_tY$ and is zero. For $t\in I$ the last identification on an equivariant object contributes the additional matrix $\pi(u_t)$. This proves the scalar description. The two hexagons expand the trace for $ZZ'$ into nested traces, first over $Z'$ and then over $Z$. On the whole degree-$g$ summand naturality moves the inner endomorphism past the outer crossing and yields the ordered product. This calculation on all multiplicity modules proves multiplicativity by faithfulness of their direct sum. Integrality follows by applying the monic polynomial of regular multiplication by $[Z,\phi_Z]$ to the trace operator. Its eigenvalues on the $Y$-component are $a_Z$ times roots of unity. Thus $a_Z$ is integral at the chosen place. In particular \eqref{explicitpartial} does not require dividing by $d_Y$ in the residue field.

\begin{corollary}[Comparison of orders]\label{ordercompare}
The product over orbit representatives is an inclusion of full $\OO$-orders
\begin{equation}
 \Omega:R_{\OO}(\M)\hookrightarrow
 \prod_{Y\in G\backslash\Irr(\F)} Z(\OO_{\alpha_Y}G_Y)
\end{equation}
with finite length cokernel. A union of inertia blocks is a union of geometric blocks if and only if its sum of projectors belongs to the image. In particular equality of the partitions is equivalent to membership of every primitive central projector in this image.
\end{corollary}
\begin{proof}
After extending to $K$, the left side splits by the distinct modular columns and the right side by the ordinary irreducibles of all the twisted algebras. The coordinates agree by \eqref{mrt:eq:Omega} and the indexing is bijective. Centres commute with this scalar extension since they are kernels of the commutator maps. The source and target are free lattices of the same rank, so the kernel is zero and the cokernel has finite length. An element in the source mapping to an idempotent is itself idempotent by injectivity. The primitive idempotents of the source correspond to geometric blocks, proving the test.
\end{proof}
This is also an effective comparison. In integral bases, use elementary row and column operations over the discrete valuation ring to diagonalize the inclusion. A given sum of projectors lies in the image precisely when each transformed coordinate is divisible by the corresponding diagonal entry. Equality of block partitions tests only these special vectors and does not imply equality of the two orders.

\subsection{A formula for the fibres}
Choose $B=B_G(s,b)$ as in Section~\ref{mrt:sec:markings}, and take
$Y\in\Irr(\F_{su})$, with $u$ a $p$-element in $H=C_G(s)$.
Then $I=G_Y\le C_H(u)$ and $s,u\in Z(I)$. We use the map
\begin{equation}\label{dade:eq:psi}
 \psi_Y:(\bar A_s)^{\langle u\rangle}
 \xrightarrow{\ \br_{\langle u\rangle}\ }\bar A_s(\langle u\rangle)
 \xrightarrow{\ \bar\Psi_Y\ } k_{\bar\alpha_Y}I,\qquad
 z_Y=\psi_Y(b).
\end{equation}
By \cite[Lemmas~13.2--13.3 and (13.4)--(13.5)]{LIB}, this is a
unital $I$-equivariant algebra map. It sends a term of degree $t$
to a multiple of $u_t$ when $t\in I$, and to zero otherwise.
The central idempotent $z_Y$ selects precisely the inertia blocks over
$Y$ belonging to $B$. For $su\in U$, its local construction is the
restriction to the subalgebra in degrees in $U$, with target the
twisted algebra of $I\cap U$. Indeed the partial traces in
\cite[Lem.~13.3]{LIB} use the identical intertwiners and crossed
braidings on these degrees.

In particular, for the integral projector~\eqref{mrt:eq:projector},
$\overline{E_{B,Y}}=z_Y$. The fibre of the refinement
map~\eqref{mrt:eq:theta} at this orbit is described by
\begin{equation}\label{mrt:eq:fibre}
 \Theta(\mathfrak B(Y,c))=B
 \quad\Longleftrightarrow\quad c z_Y=c .
\end{equation}
The formula also records when the orbit is absent, namely when $z_Y=0$.

\begin{proposition}[Defect and height in a fibre]\label{mrt:prop:height}
Let $\M$ be a complex modular category marked by $\Rep(G)$ of trivial
twist, let $p$ be a prime and let $B=B_G(s,b)$ have relative defect
group $P\le H=C_G(s)$. Suppose $\Theta(\mathfrak B(Y,c))=B$ with
$Y$ of degree $su$ as above. For any inertia defect group $R$ of $c$,
$\langle u,R\rangle$ is contained in an $H$-conjugate of $P$.
For $X=(Y,\pi)\in\mathfrak B(Y,c)$ one has
\begin{equation}\label{mrt:eq:heightcriterion}
 X\in B^0\ \Longleftrightarrow\
 \din(X)=\log_p|P|\ \text{ and }\ \Delta_Y=d_B-\log_p|P|.
\end{equation}
\end{proposition}
\begin{proof}
The fibre formula~\eqref{mrt:eq:fibre} implies
$\br_R^\alpha(z_Y)\ne0$. By $R$-equivariance in \eqref{dade:eq:psi}, proper transfers map to proper transfers. Hence the image of $b$ after deletion at $\langle u\rangle$ and then at $R$ is nonzero. Since $R$ centralizes $u$, exactly the $\langle u,R\rangle$-fixed lines survive. Thus $\langle u,R\rangle$ lies in an $H$-conjugate of $P$ by maximality and conjugacy of defect groups. The forward implication
in \eqref{mrt:eq:heightcriterion} is \cite[Thm.~13.1, (13.1)--(13.2)]{LIB}.
The converse follows by adding the two terms in \eqref{dade:eq:delta}.
\end{proof}

\begin{example}[Strict refinement]\label{mrt:ex:S3}
In the canonically marked $\Z(\Vec_{S_3})$ at $p=2$, the principal
geometric block contains two inertia blocks. At flux $1$ the ordinary
principal block contains the trivial and sign characters, which agree
on reduction. The degree-two character has defect zero, as one also
sees from Lemma~\ref{dade:lem:zero}. At transposition flux, the
centralizer is $C_2$ and both its characters occur by
\cite[Cor.~14.1]{LIB}. Indeed the principal idempotent has augmentation
one, retained by Brauer deletion. No other flux is a $2$-element up
to conjugacy. Thus the four labels split into two pairs under
\eqref{mrt:eq:theta}.

At $p=3$ we obtain a stronger distinction. Put $u=(123)$ and $P=\langle u\rangle$. The group algebra of $S_3$ in characteristic three has a single block by the augmentation-plane argument of Example~\ref{s3}. Its idempotent is $1$, whose Brauer image at $P$ is again $1$. Since $C_{S_3}(u)=P$ has only one block, \cite[Cor.~14.1, (14.3)]{LIB} gives exactly two inertia blocks in the principal geometric block. The ordinary degrees at flux $1$ are $1,1,2$ and those at $u$ are $1,1,1$. There is only one nonidentity $3$-element class. The neutral component is $\Vec$, so \eqref{dade:eq:delta} gives numerical defect one for all six labels. Both inertia blocks have defect $P$. By \eqref{infs} their automorphism groups on $P$ are respectively $N_{S_3}(P)/C_{S_3}(P)\simeq C_2$ and $N_P(P)/C_P(P)=1$. The Cartan matrices are respectively $\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$ and $(3)$ by the calculation following Theorem~\ref{recip}.
\end{example}

\section{Brauer pairs of a geometric block}\label{geofus}
The cyclic trace algebra gives a third useful description, in addition to the arithmetic of the columns and the multiplicity-space description. For $B=(s,b)$ put $A=\bar A_s$, $H=C_G(s)$. Use the pairs of Definition~\ref{pairsdef} for $(A,b,H)$, with $f$ a primitive central idempotent in $A(Q)$ and $f\br_Q(b)=f$. Take their order by successive normal inclusions. Choose a maximal pair $(P,e)$ and denote the associated transporter fusion system by $\F_B$.

\begin{theorem}[Geometric saturation]\label{geosat}
The system $\F_B$ is saturated. Every inertia block over $B$ has defect group conjugate into $P$. The second assertion concerns groups and by itself gives no functor on the two systems.
\end{theorem}
\begin{proof}
Extend $k$ to $\bar k$. Fixed spaces, centres and Brauer quotients commute with scalar extension by exactness. By Section~\ref{dade:sec:inertia}, the relevant block centres have residue field $k$ and remain local. Thus primitive central idempotents, the order on pairs and all transporter maps are unchanged.

On a $p$-subgroup the monomial basis in \eqref{dade:eq:cyclic} can be rescaled to a permutation basis, because all line stabilizers act trivially. The algebra of invariants $A^H$ is central by crossed commutation. In the quotient $A(Q)$ all surviving degrees are in $C_H(Q)$ and the same commutation relation holds: lift a surviving homogeneous vector to its fixed basis lines and multiply before deleting. If $f$ is a block of this quotient and $y\in f A(Q)^{C_H(Q,f)} f$, consider a homogeneous $x$ of degree $t$. If $t$ stabilizes $f$, then $xy=yx$. Otherwise $xf={}^{t}f x$ and $f$ is central, so $xf=fx=0$ by orthogonality. Both products with $y$ vanish. Thus the fixed corner lies in the centre of the block algebra, which has no nontrivial idempotent. This is precisely primitivity as required in \cite[Thm.~1.6]{KKM}. The containment is Proposition~\ref{mrt:prop:height}.
\end{proof}

\subsection{The principal block}
For the block $B_0$ containing $\one$, the column is the dimension character and the $p'$-part of the degree is $1$. Thus $A=k\otimes K_0(\F)$. For every $Q\le G$ of $p$-power order the dimension map $\epsilon$ descends on $A^Q$ to an algebra map $\epsilon_Q:A(Q)\to k$. In fact it is invariant and $\epsilon(\Tr_R^Q x)=[Q:R]\epsilon(x)$, which vanishes when $R<Q$. Let $f_Q$ be the unique central block sent to $1$.
\begin{proposition}\label{principal}
For $P\in\Syl_p(G)$ the principal geometric system is $\F_P(G)$. It is realized by one inertia block in the fibre, namely the principal block on the orbit of $\one$. Every other inertia system in this fibre embeds by conjugating its defect group into $P$.
\end{proposition}
\begin{proof}
The idempotent for $B_0$ is selected by $\epsilon$ on $A^G$ (the trace at degree $1$ forgets equivariance). Hence $f_Q\br_Q(b)=f_Q$ for every $Q$. For $Q\trianglelefteq R$, $f_Q$ is $R$-stable and the two dimension maps agree after deletion on $R/Q$-invariants. It follows that $\br_{R/Q}(f_Q) f_R=f_R$ under the iterated quotient identification. This gives compatible subpairs by \cite[Thms.~2.1--2.2]{KKM}. All conjugations preserve the dimension maps. Hence every conjugation between subgroups of $P$ is a morphism. The unit inertia block belongs to this fibre by Theorem~\ref{mrt:thm:refinement}, and realizes the group system by \eqref{infs} and the ordinary principal block property \cite[Thm.~3.4]{KM}. The remaining assertion follows because inertia morphisms are induced by elements of $G$.
\end{proof}

\subsection{The twisted double}
Let $\omega$ be a normalized three-cocycle on $G$ with values in roots of unity. We use the canonical marking of $\Z(\Vec_G^{\omega^{-1}})$, with associator $\omega^{-1}$ on graded lines, as in Corollary~\ref{dade:cor:double}. At degree $s$ the inertia group is $H=C_G(s)$, and for $h,l\in H$ the transgressed multiplier in the convention of \cite[(15.1)--(15.3)]{LIB} is
\begin{equation}
 \alpha_s(h,l)=\omega(s,h,l)\omega(h,l,s)/\omega(h,s,l).
\end{equation}
Write $\delta_h$ for the graded line at $h$. Each cyclic lift gives a homogeneous unit in $A$, one line per degree in $H$. For $Y=\delta_{su}$ the quotient $A(\langle u\rangle)$ retains exactly one invertible line in each degree of $C_H(u)$, since a $p$-group acts trivially on every stabilized line over $k$. The second arrow of \eqref{dade:eq:psi} is graded and unital, hence takes each of these units to a unit. The target has one line in each of the same degrees, so this is a $C_H(u)$-equivariant isomorphism. For $u=1$ it identifies $A$ with the reduced twisted inertia algebra at $s$ as an $H$-algebra. For arbitrary $u$, \eqref{mrt:eq:fibre} identifies the constituents with the blocks under $\br_{\langle u\rangle}(b)$. Realize the reduced cocycle by a cyclic central $p'$-extension $\widehat H$ of $H$ and take the corresponding kernel-character summand. Lemma~\ref{cover} identifies the local algebras as well, since $p$-subgroups lift uniquely and their centralizers lift surjectively.

\begin{theorem}[Generation in a twisted double]\label{doublefusion}
For the canonical marking the geometric system is the inertia system at $s$. For each other constituent inertia block there is a choice of conjugation of its defect group into $P$ which embeds its fusion system into $\F_B$. In particular these systems, including the one at $s$, generate $\F_B$.
\end{theorem}
\begin{proof}
The case $u=1$ follows from the preceding isomorphism and Theorem~\ref{sat}. For general $u$ the same argument identifies the reduced inertia algebra with the kernel-character summand of $kC_{\widehat H}(\hat u)$, where $\hat u$ is the unique $p$-lift. By \eqref{mrt:eq:fibre} the constituent therefore corresponds to a block $c$ with $(\langle\hat u\rangle,c)$ a subsection of the covering block $\hat b$, in agreement with \cite[Lem.~15.3, Thm.~15.7 and (15.13)]{LIB}.

Put $Z=\langle\hat u\rangle$ and $L=C_{\widehat H}(Z)$. A defect group $R$ of $c$ contains $Z$, since adjoining $Z$ does not change Brauer deletion in $L$. For $Z\le V\le R$ the equality $C_L(V)=C_{\widehat H}(V)$ identifies subpairs with the interval above $(Z,c)$ in the ambient poset. Indeed each normal step tests the same deletion in that centralizer and at $Z$ the test is precisely the subsection condition. Extend the pair at $R$ to a maximal ambient pair and conjugate it into the chosen one. If $l\in L$ transports a subpair at $V\le R$ to one at $V'\le R$, it also transports the subpair at $ZV$ to the corresponding one at $ZV'$ for an isomorphism: the centralizers in $L$ are identical and adjoining $Z$ leaves the idempotent unchanged. Restrict this ambient morphism back to $V$ and then allow inclusions. Projection through the $p'$-kernel preserves these conjugation maps. This proves the claimed embedding.
\end{proof}

\begin{problem}[General marking]
Can one choose embeddings for all constituents so that the generated system is the geometric one? A sufficient test is to lift every inertia transporter to a geometric transporter on compatible subpairs and to realize the automorphisms of a generating collection of geometric subpairs this way. The maps of centres in Theorem~\ref{mrt:thm:refinement} alone do not provide these local choices.
\end{problem}

\clearpage
\part{Counting height-zero labels}
\section{Central characters and signed degrees}\label{signed}
Recall \cite[Conj.~2.5]{KM} and \cite[Conj.~B]{IN}. For a block $b$ of $L$, defect group $D$ and Brauer correspondent $b^\sharp$ in $N=N_L(D)$, write $\Irr_0(b)$ for the ordinary characters of height zero. The height is $h(\chi)=v_p(\chi(1))-v_p([L:D])$. Let $M_r(b)$ count these characters with $\chi(1)_{p'}\equiv\pm r\bmod p$. Alperin--McKay predicts equality of the two totals. The degree refinement predicts
\begin{equation}\label{ordinaryIN}
 M_{cr}(b)=M_r(b^\sharp),\qquad c=[L:N]_{p'} .
\end{equation}
Equivalently one compares the classes of $\chi(1)/[L:D]$ and $\chi^\sharp(1)/[N:D]$ in $\mathbb F_p^\times/\{\pm1\}$. In fact removing the common $p$-power in numerator and denominator leaves the prime-to-$p$ quotient. This normalization works for nonmaximal defect too.

\begin{lemma}[Uniformity with a degree constraint]\label{uniform}
Let $A\le Z(L)$ be a $p$-group and set
\begin{equation}
 \Lambda_D(A)=\{\eta\in\Irr(A):\eta|_{A\cap[D,D]}=1\}.
\end{equation}
The height-zero central characters on $A$ belong to this set. For each exact degree, their multiplicities are constant on the set. Within one block one can additionally fix a row of decomposition numbers. The same assertions hold with $b^\sharp$ and the identical set $\Lambda_D(A)$.
\end{lemma}
\begin{proof}
A central $p$-subgroup is contained in $D$. A character of $A$ extends linearly to $D$ precisely when it kills $A\cap[D,D]$, by extension of linear characters of a subgroup of a finite abelian group. Necessity for a height-zero constituent is \cite[Lem.~3]{KL}. For sufficiency in the counting assertion use \cite[Lems.~2 and 4]{KL}. Explicitly the focal subgroup is generated by $x^{-1}\phi(x)$ for morphisms in the block fusion system defined on $\langle x\rangle$. Since $A$ is central in the system, the ratio of two allowable characters extends to a linear character $\eta'$ of $D$ killing the focal subgroup. The Brou\'e--Puig star operation by $\eta'$ multiplies the central character on $A$ by this ratio. Its inverse is the star operation by $(\eta')^{-1}$. By \cite[Thm.~1.1(i)]{Star}, enlarging the splitting system to contain all required roots, this operation is induced by an order automorphism trivial modulo $\mm$. It preserves the vector-space dimension and the reduction of a stable lattice, hence its decomposition row. The trivial defect case has $A=1$. The argument in $N$ uses the same $D$.
\end{proof}
For a central $p'$-group $A'$ the character is constant on a block because its primitive character idempotents are integral. The same character occurs on the correspondent since these idempotents are unchanged by Brauer deletion. Consequently \eqref{ordinaryIN} for a single pair implies the same equality for each specified character on any central subgroup, by dividing each signed count by $|\Lambda_D(A)|$ as an integer. There is no matching of decomposition rows across different groups asserted here.

\subsection{Inertia blocks and their normalizers}
Fix $(Y,b)$, $I=G_Y$, defect group $D\le I$ and $U=N_G(D)$. The local inertia group is $I'=N_I(D)$. The local block of $\C^U$ is the orbit of $(Y,b^\sharp)$ under $U$, where the twisted Brauer correspondent is taken in $I'$. Write
\begin{equation}\label{eqheight}
 h_{\rm in}(Y,\pi)=\log_p|D|-\din(Y,\pi),\qquad
 t_G(Y,\pi)=\frac{[G:I]\dim\pi}{[G:D]}=\frac{\dim\pi}{[I:D]} .
\end{equation}
This degree removes the underlying simple's dimension. In particular it uses no integrality hypothesis on $\FPdim Y$. An ordinary height-zero label is one with $h_{\rm in}=0$. A fixed characteristic-zero multiplier may impose an empty height-zero slice.

\begin{conjecture}[Inertia Alperin--McKay and its refinement]\label{IAM}
The two inertia blocks have equally many height-zero labels. More precisely their multisets of $[t_G]$ and $[t_U]$ coincide, with an optional prescribed character on the common central subgroup of the cover described below. For crossed ribbon labels one may simultaneously prescribe the ambient conjugacy class of the degree and the twist.
\end{conjecture}

\begin{theorem}\label{INtransfer}
At each prime the universal counting assertion of Conjecture~\ref{IAM} is equivalent to ordinary Alperin--McKay. Its signed version, including central characters and twists, is equivalent to \eqref{ordinaryIN} for all ordinary blocks.
\end{theorem}
\begin{proof}
Use a cyclic extension $\tau:\wt I\to I$ with kernel $Z$ of scalar values and multiplication $(z,i)(w,j)=(zw\alpha_Y(i,j),ij)$. Write $\nu$ for the scalar character. Over $K$, representations are precisely those over $\nu$. Over $k$, the $Z_{p'}$ character specifies a summand and the augmentation ideal of $kZ_p$ generates a nilpotent ideal. Central idempotents correspond here because this ideal is generated by central nilpotents: after lifting an idempotent $e$, the off-diagonal corners $eR(1-e)$ and $(1-e)Re$ are equal to their products by the central ideal and vanish by iteration. This proves uniqueness of the block above the reduced twisted block in the indicated summand. By \cite[Lem.~20.2]{LIB}, a defect group $\wt D$ is the unique Sylow $p$-subgroup of $\tau^{-1}(D)$ and $N_{\wt I}(\wt D)=\tau^{-1}(I')$. Indeed the extension of $D$ by $Z_p$ splits off the central $p'$-factor, and the quotient maps commute with the Brauer maps on invariant elements. Apply \cite[Thm.~3.2]{KM} upstairs. For the corresponding ordinary character,
\begin{equation}\label{scale}
 |\wt D|=|Z_p||D|,\quad
 h(\chi)=h_{\rm in}(Y,\pi),\quad
 \frac{\chi(1)}{[\wt I:\wt D]}=\frac{t_G(Y,\pi)}{|Z_{p'}|}.
\end{equation}
The same scalar relates the local expressions. Apply Lemma~\ref{uniform} to cut down to $\nu$ and to any further central character. If $\nu|_{Z_p}$ fails the extension criterion both slices are empty.

For a crossed label with $Y$ of degree $g$, $u_g$ is central in the twisted algebra. In the chosen scalar cover the commutator of $\tilde g=(1,g)$ with a lift has scalar value one, and $\nu$ is faithful on $Z$. Thus $\tilde g$ is central. Use the single subgroup $\langle Z,\tilde g\rangle$, whose character determines the twist $\omega_Y\chi(\tilde g)/\chi(1)$. Local choices are restrictions, so this preserves the twist and the sector. Conversely take $\C=\Vec$ with trivial action to recover the ordinary assertions.
\end{proof}

\begin{corollary}[Twist distribution at fixed degree]\label{twistdistribution}
Let $A=\langle Z,\tilde g\rangle_p$. If a height-zero label of a given degree occurs in the prescribed scalar slice then the set of allowable characters is a coset of
\begin{equation}
 L_0=\{\eta\in\Lambda_{\wt D}(A):\eta|_{Z_p}=1\}.
\end{equation}
The twists form a translate of the group of values $\eta(\tilde g_p)$ for $\eta\in L_0$, each equally often. For $Z$ of order prime to $p$, its size is the order $e$ of $g_p$ in $D/[D,D]$. In this case every sum of $j$-th powers of twists, weighted by any function of the exact degree, vanishes on height-zero labels if $e\nmid j$.
\end{corollary}
\begin{proof}
Intersect the restrictions of the linear characters of $\wt D$ with the prescribed restriction to $Z_p$. The assertion follows by taking the evaluation homomorphism, using Lemma~\ref{uniform} and summing a finite geometric progression. When $Z_p=1$ the projection identifies $\wt D$ with $D$ and characters of its abelianization separate cyclic subgroups.
\end{proof}
This result applies inside a single block without a counting conjecture. The rotation of squared degrees of Corollary~\ref{mrt:cor:rotation} below concerns all heights and uses a different argument.

\section{The geometric degree refinement from ordinary Isaacs--Navarro}\label{globalIN}
We give the reduction separately from the chain conjecture. In particular it is unnecessary to deduce a two-term equality by discarding longer chains.

For an ordinary irreducible character $\chi$ of a finite group $V$ put
$a=v_p(|V|/\chi(1))$. Its signed residue is the image of
$p^{-a}|V|/\chi(1)$ in $\mathbb F_p^\times/\{\pm1\}$.
For $X=(Y,\rho)$ in $\M_U$ the corresponding invariant of its
multiplicity representation is
\begin{equation}\label{dade:eq:residue}
 r(Y,\rho)=
 \left[p^{-\din(Y,\rho)}\,\frac{|U_Y|}{\dim\rho}\right]
     \in\mathbb F_p^\times/\{\pm1\}.
\end{equation}

To express this invariant in the modular data, fix a numerical
defect $\delta$ and take a common $\varpi_\delta$ of valuation
$\delta$ for all categories under consideration. We enlarge our
splitting system if necessary. For $X$ of numerical defect $\delta$
define
\begin{equation}\label{mrt:eq:residue}
 \res_\delta(X)=\overline{\varpi_\delta^2/f_X}\in k^\times .
\end{equation}
Replacing $\varpi_\delta$ by another choice scales the residues in
this stratum by a common nonzero square. At fixed inertia defect $d$,
the formal codegree formula~\eqref{mrt:eq:codeg} gives
\begin{equation}\label{mrt:eq:residueconversion}
 \boxed{\displaystyle
 \res_\delta(X)=
 \overline{\left(\frac{\varpi_\delta\,d_Y}
                         {p^d\mathcal D_{\D}}\right)}^{\,2}
 \,r(Y,\rho)^{-2}.}
\end{equation}
The expression inside the bar has valuation $\delta-d-\Delta_Y=0$
by \eqref{dade:eq:delta}. Its square depends only on the ambient
orbit and the two prescribed defects. The inverse square is well defined
and injective on signed classes, including when $p=2$.

\subsection{The height-zero comparison}
For a pair $B,B^\sharp$ as in Section~\ref{mrt:sec:markings}, use a
common $\varpi_{d_B}$ and read all sectors in $G$. For either block
$C$ in this pair let
\begin{equation}\label{mrt:eq:multiset}
 \RR_C(\Gamma,\xi)=
 \{\!\{\,\res_{d_B}(X)\mid X\in C^0,\
                       g_X^G=\Gamma,\ \theta_X=\xi\,\}\!\}
\end{equation}
be a multiset, with repetitions counted as ordinary integers.

\begin{conjecture}[Geometric Isaacs--Navarro comparison]\label{mrt:conj:IN}
For a complex modular category marked by $\Rep(G)$ with trivial twist,
a prime $p$ and a geometric block $B$ of relative defect group $P$,
let $B^\sharp$ be its correspondent in $\M_{N_G(P)}$.
For every $G$-class $\Gamma$ and root of unity $\xi$ one has
\begin{equation}\label{mrt:eq:IN}
          \RR_B(\Gamma,\xi)=\RR_{B^\sharp}(\Gamma,\xi).
\end{equation}
\end{conjecture}
Taking cardinalities gives \cite[Conj.~13.7]{LIB}. For the canonical
marking of an untwisted double, the identity sector gives signed
residues of ordinary codegrees. If $L$ is the group and $P$ a defect
group, this agrees with the signed degree formulation comparing
$\chi(1)_{p'}$ with $[L:N_L(P)]_{p'}\chi^\sharp(1)_{p'}$ modulo $p$,
by dividing both sides by the same prime-to-$p$ group order.

\begin{theorem}\label{globalred}
At a fixed prime the multiset assertion \eqref{mrt:eq:IN} for all markings is equivalent to ordinary blockwise \eqref{ordinaryIN}. In the forward construction from ordinary blocks one may also fix the underlying ambient orbit and the compatible central character on each chosen cover. The resulting labels can be paired so that
\begin{equation}\label{ratio}
 \frac{S^G_{0X}}{S^U_{0X^\sharp}}\in\{\pm1\}(1+p\mathbb Z_{(p)}),
 \qquad U=N_G(P).
\end{equation}
Here the square roots of global dimensions are chosen compatibly.
\end{theorem}
\begin{proof}
We explain how the matching in \cite[Thm.~20.1, proof in \S20.2]{LIB} interacts with degrees. Write $H=C_G(s)$. For an orbit representative $Y$ of degree $su$ let $I=G_Y$. For each primitive constituent $c$ of the reduced projector at $Y$ choose an inertia defect group $R$. By \eqref{eqheight} and \eqref{dade:eq:delta},
\begin{equation}
 h_B(Y,\pi)=h_{\rm in}(Y,\pi)+d_B-\Delta_Y-\log_p|R|.
\end{equation}
Proposition~\ref{mrt:prop:height} shows that only $|R|=|P|$ with $\Delta_Y=d_B-\log_p|P|$ can contribute at height zero. After conjugation take $R=P$, so $u\in P$, $g\in C_G(P)$ and $I'=I\cap U=N_I(P)$. On these orbits the contributing labels are precisely the inertia height-zero labels of the selected full-defect blocks.

To check the block matching, apply deletion at $P$ to \eqref{mrt:eq:fibre} on both sides. The partial-trace map is $P$-equivariant and takes proper transfers to proper transfers. Since $u\in P$, deleting first at $\langle u\rangle$ and then at $P$ retains exactly the $P$-fixed input lines. Their degrees centralize $P$ and their coefficients agree by \cite[Thm.~12.3]{LIB}. The crossings and intertwiners are the same in the smaller category. Thus the images of the two projectors agree. Pass to the covers as in \eqref{scale}. The surviving ordinary idempotents match by \cite[Thm.~3.2]{KM}. We count $H$-orbits of pairs $(Y,c)$, choosing representatives for which $P$ is a defect group of $c$. If $h\in H$ carries $(Y,c)$ to $(Y',c')$, then $hPh^{-1}$ and $P$ are defect groups of $c'$. An element of $G_{Y'}$ conjugates the first to the second and preserves $c'$ by inner action. The corrected transporter belongs to $N_H(P)$. This proves that the matching counts each constituent once on both sides.

Now apply Theorem~\ref{INtransfer} separately to the matched pairs. For $X=(Y,\pi)$ and $X^\sharp=(Y,\pi')$,
\begin{equation}\label{cancels}
 S^G_{0X}=\frac{d_Y}{|P|\mathcal D_{\D}}t_G(Y,\pi),
 \qquad
 S^U_{0X^\sharp}=\frac{d_Y}{|P|\mathcal D_{\D}}t_U(Y,\pi').
\end{equation}
The common factor cancels before reduction. Equality of signed residues is exactly \eqref{ratio}. Squaring and using the common normalization gives \eqref{mrt:eq:IN}. Conversely in the identity sector of $\Z(\Vec_L)$ the neutral component is $\Vec$ and the height-zero labels are exactly the height-zero characters of the specified ordinary block by \cite[Cor.~14.1 and Thm.~20.1]{LIB}. Taking $\varpi_{d_B}=|P|$ gives the squares of $\chi(1)/[L:P]$ and its local counterpart. Equality of squares over $\mathbb F_p$ identifies just the two signs, also for $p=2$. This gives \eqref{ordinaryIN}.
\end{proof}
For a prime-to-$p$ multiplier and cyclic inertia defect the covering defect is cyclic, so \cite[Thm.~2.1]{IN} gives the required ordinary assertion. With a central $p$-kernel, cyclicity downstairs alone is not the same hypothesis.

\clearpage\part{Dade's projective conjecture and chains}\label{partdade}\section{Two chain identities and the reduction theorem}
The height-zero conjecture of \cite[Conj.~13.7 and Thm.~20.1]{LIB}
compares a geometric block and its correspondent in the normalizer
of a relative defect group. We use the common normalizer of the vertices
of a chain of $p$-subgroups. Each such chain selects a union of local
geometric blocks. If a local label is represented by $(Y,\rho)$ and
the local marking group is $U$, its \emph{inertia defect} is
$v_p(|U_Y|/\dim\rho)$. Its numerical defect is half the valuation
of the corresponding formal codegree. The difference can depend
on $Y$, even inside a single geometric block.

The geometric identity asks that the even and odd chains give the
same total number of labels in the selected blocks, with one term per
conjugacy class of chains. We fix the positive inertia defect, the
numerical defect, the ambient conjugacy class of the degree, and the
twist simultaneously. Example~\ref{dade:ex:S4} shows why positive
numerical defect alone does not suffice.

\begin{theorem}[Geometric reduction]\label{dade:thm:main}
Fix a prime $p$. The following universal assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Dade's projective identity \eqref{dade:eq:group} for finite groups.
\item The inertia block identity~\eqref{dade:eq:ID} of
Conjecture~\ref{dade:conj:inertia} for all finite group actions on
complex fusion categories.
\item The geometric block identity~\eqref{dade:eq:GD} of
Conjecture~\ref{dade:conj:geom} for all complex modular categories
with a Tannakian marking of trivial twist, counting all local labels
satisfying the four prescribed conditions.
\item The assertion in \textup{(iii)} with the additional condition
$Q\leq G_Y$, where $Q$ is the last subgroup of the chain and $Y$ is the underlying simple object.
\end{enumerate}

In \textup{(iii)} and \textup{(iv)} one may further prescribe a single
ambient $G$-orbit of underlying simple objects. Conversely, in
either assertion it suffices to retain only the block and the positive
inertia defect and to test the categories
$\Z(\Vec_L)$ marked by $\Rep(L/A)$ for finite groups $L$ with
$A=O_p(L)$ cyclic and central, including $A=1$.
\end{theorem}

Both geometric identities hold unconditionally when the degree has
nontrivial $p$-part. They hold in all sectors for $p$-solvable marking groups if
\eqref{dade:eq:group} holds for $p$-solvable groups. For the
canonical markings of twisted group doubles the universal assertion
is equivalent to ordinary Dade (Corollary~\ref{dade:cor:double}).

The main issue in the proof is that the last subgroup of a chain
can move the simple object being counted. In Proposition~\ref{dade:prop:test}
we determine the local blocks over that object using a central
character. The argument uses a nilpotence property of the Brauer
quotient (Lemma~\ref{dade:lem:nil}). Counting fixed chains by the
table of marks (Lemma~\ref{dade:lem:marks}) then gives the full
identity, including the moving objects.
Sections~\ref{dade:sec:marks} and~\ref{dade:sec:reverse} prove the
two implications of Theorem~\ref{dade:thm:main}.

Finally the reduction is compatible with signed residues of character
codegrees (Theorem~\ref{mrt:thm:residue}). We use the same normalized
formal codegrees to formulate a height-zero comparison and to prove
its first-moment congruence in Theorem~\ref{mrt:thm:moment}.
This last result uses neither Dade's conjecture nor the proposed
residue refinement.

\section{Projective Dade and the inertia formula}\label{mrt:sec:group}
We give the group-theoretic input to Theorem~\ref{dade:thm:main}.
The normal-chain convention is that of Definition~\ref{dade:def:chain}.

\paragraph{The group conjecture.}
Let $A=O_p(L)$ be central, where $O_p(L)$ is the largest normal
$p$-subgroup of $L$. Let $f$ be a $p$-block with defect group strictly
larger than $A$. For $\lambda\in\Irr(A)$ and $a\geq0$, Dade's projective
conjecture in \cite[Conj.~1.1, Def.~6.1 and Prop.~6.2]{Spaeth17} reads
\begin{equation}\label{dade:eq:group}
 \sum_{\sigma\in\N(L,A)/L}(-1)^{\ell(\sigma)}
 \sum_{c^{\,L}=f}
 \#\{\chi\in\Irr(L_\sigma,c)\mid
 \chi|_A=\chi(1)\lambda,\ v_p(|L_\sigma|/\chi(1))=a\}=0 .
\end{equation}
Here a defect group of $f$ is a maximal $p$-subgroup with nonzero Brauer image of $f$, and $c$ runs over blocks of $L_\sigma$ inducing to $f$. Equivalently
$c\Br_Q(f)=c$, where $\Br_Q$ deletes coefficients outside $C_L(Q)$
on $Q$-invariants \cite[Lem.~2.3]{Mason23}. For chains based at $A$
one can prepend $1$ in this criterion. For clarity, the following observation also reconciles the conventions
for chains. Throughout, the stabilizer of a chain fixes each vertex.

\begin{lemma}[Chain cancellation]\label{dade:lem:toggle}
For a finite group $L$, a prime $p$ and a central $p$-subgroup $A$,
the alternating sum over all strict $p$-chains starting at $A$ agrees
with the sum over normal chains for any conjugation-invariant weight
depending only on the chain stabilizer. This holds both for orbit sums and for sums over individual chains. For individual chains it remains true upon restricting to chains fixed
by any specified group of automorphisms preserving $A$. If $A=1$ and
$O_p(L)\ne1$, the unrestricted alternating orbit sum is zero.
\end{lemma}
\begin{proof}
For a chain failing normality, choose the first $Q_i$ not normal in
the last group, then the first subsequent $Q_j$ not normalizing $Q_i$.
Insert or delete $N_{Q_j}(Q_i)$ just before $Q_j$. It contains
$Q_{j-1}$, strictly contains $Q_i$ by the normalizer condition for
$p$-groups, and is proper in $Q_j$. The two chosen vertices are
unchanged. This is an equivariant involution preserving the stabilizer
and reversing parity. For the last assertion work with all chains.
At the last $Q_i$ not containing $O_p(L)$, insert or delete
$Q_iO_p(L)$ immediately after $Q_i$. The same conclusions hold,
as in \cite[Lem.~2.4]{Mason23}.
\end{proof}

\begin{conjecture}[Inertia blocks]\label{dade:conj:inertia}
For every finite group acting on a complex fusion category, every prime
$p$, every inertia block $\mathfrak B(Y,b)$ with nontrivial defect group
and each integer $d\geq0$, one has
\begin{equation}\label{dade:eq:ID}
 \boxed{\displaystyle
 \sum_{\sigma\in\N(G_Y)/G_Y}(-1)^{\ell(\sigma)}k_d(b,\sigma)=0.}
\end{equation}
\end{conjecture}

\begin{proposition}[Passage to a central extension]\label{dade:prop:cover}
For a fixed prime $p$, projective Dade \eqref{dade:eq:group} for finite
groups implies the inertia identity \eqref{dade:eq:ID} for every complex
fusion category with a finite group action. The same assertion holds
for any twisted group algebra with a finite multiplier. One may prescribe
the scalar of any central group basis unit $u_g$ with $g\in Z(I)$.
If $O_p(I)\ne1$, these cancellations are unconditional.
\end{proposition}
\begin{proof}
Use a finite central extension $\tau:\wt I\to I$ with kernel $Z$ a
cyclic group of roots of unity and tautological character $\nu$, so
the representations over $\nu$ are the given projective representations.
For $Q\le I$ a $p$-subgroup, $\tau^{-1}(Q)$ is the direct product
of $Z_{p'}$ and its unique Sylow $p$-subgroup $\wt Q$. Indeed the
central $p'$-part and any Sylow $p$-subgroup have product of full
order. Lifting vertices gives chains starting at $Z_p$, preserves
normality and conjugacy, and gives
\begin{equation}\label{dade:eq:shift}
 \wt I_{\wt\sigma}=\tau^{-1}(I_\sigma),\qquad
 v_p(|\wt I_{\wt\sigma}|/\dim\rho)=v_p(|Z|)+v_p(|I_\sigma|/\dim\rho).
\end{equation}
A subgroup containing $Z_p$ in such a chain is the full Sylow lift of
its image by order. The block correspondence and compatibility with
Brauer deletion are those of \cite[Lem.~20.2]{LIB}. Explicitly, cut
by the central character of $Z_{p'}$, then impose $z=1$ for $z\in Z_p$
over $k$ and $z=\nu(z)$ over $\OO$. In the reduced quotient, a nonfixed
orbit of lifts of a fixed coordinate contributes zero. The kernel is
generated by central nilpotents, so central idempotents correspond.
This works for all the local subgroups as well. Thus the blocks counted
upstairs are exactly the inducing blocks by \cite[Lem.~2.3]{Mason23}.

If $O_p(I)=1$, then $O_p(\wt I)=Z_p$. A positive inertia block defect
gives a noncentral defect group upstairs. Apply \eqref{dade:eq:group}
at the shifted defect in \eqref{dade:eq:shift} and central character
$\nu|_{Z_p}$. If $O_p(I)\ne1$, apply the chain cancellation of
Lemma~\ref{dade:lem:toggle} in $I$. Indeed the set of inducing blocks
upstairs depends only on the preimage of the stabilizer.

A central $u_g$ lifts to a central $\wt g$ for this faithful scalar
extension, by the commutator formula for the cocycle. Every chain
stabilizer contains $g$. If $O_p(I)=1$, then $g$ has order prime to $p$.
The $p$-part of $\wt g$ belongs to $Z_p$ and its $p'$-part acts by the
same scalar throughout the block and the inducing blocks. The latter
assertion follows by applying Brauer deletion to the associated central
$p'$-character idempotent. In the cancellation case the stabilizer
is unchanged, so the scalar is unchanged as well.
\end{proof}

\begin{lemma}[The zero term]\label{dade:lem:zero}
Let $I$ be a finite group, $p$ a prime, and $\alpha$ a finite multiplier
over a splitting $p$-modular system. For every irreducible
$K_\alpha I$-module $\pi$, $v_p(|I|/\dim\pi)\geq0$. Equality holds
exactly when its reduced twisted block has trivial defect group. In
particular, the restriction $d>0$ permits the use of
\eqref{dade:eq:ID} for \emph{all} blocks, and no nontrivial normal
chain contributes to \eqref{dade:eq:localweight} at $d=0$.
\end{lemma}
\begin{proof}
Choose an invariant lattice using the finite extension. By averaging
matrix coefficients, for $n=\dim\pi$ the element
\begin{equation}\label{dade:eq:matrix}
 X(M)=\frac{n}{|I|}\sum_{t\in I}\operatorname{tr}
       (M\pi(u_t^{-1}))u_t
\end{equation}
acts by $M$ on $\pi$ and by zero on every other irreducible. Indeed
the average of $F\mapsto\rho(u_t)F\pi(u_t)^{-1}$ projects onto
intertwiners, and for $\rho=\pi$ this projection is
$F\mapsto\operatorname{tr}(F)\id/n$. Hence the integral sum before
multiplication by $n/|I|$ in \eqref{dade:eq:matrix} for $M=\id$
has eigenvalue $|I|/n$, proving nonnegativity. At equality the matrix
units \eqref{dade:eq:matrix} are integral and split off a full matrix
algebra. Its identity equals $(n/|I|)\sum_t u_tX(E_{11})u_t^{-1}$.
This transfer from $1$ has zero image at every nontrivial $Q$.

Conversely, if a block has trivial defect, every nonzero coordinate
of its reduction has $p'$-stabilizer under conjugation on the indices.
Each invariant orbit sum is then a transfer from $1$ by dividing by
the stabilizer order. Lifting a preimage of this transfer and multiplying
by the integral block idempotent gives a transfer congruent to the
identity of the block. It is invertible there, so the identity itself
is a transfer. Taking the trace on $\pi$ gives $n\in |I|\OO$.
Together with nonnegativity this proves equality.
Finally every local block for a nontrivial normal chain has positive
defect. Upstairs the last lifted subgroup is normal in the chain
stabilizer. Deletion at a normal $p$-subgroup fixes every block
idempotent, since it is central after deletion and has unchanged image
modulo the nilpotent ideal generated by the augmentation ideal of that
subgroup. Descend by \cite[Lem.~20.2]{LIB}.
\end{proof}

\section{A geometric sum over normalizers}\label{dade:sec:geom}

Fix $B=B_G(s,b)$, $H=C_G(s)$ and a relative defect group $P\le H$
as in Section~\ref{mrt:sec:markings}. The parameter $b$ belongs to the
invariants of the cyclic trace algebra~\eqref{dade:eq:cyclic}.
The following rule extends the relative normalizer correspondence
to each chain of Definition~\ref{dade:def:chain}.

\begin{definition}[Local geometric blocks]\label{dade:def:match}
Let $\M$ be a complex modular category marked by $\Rep(G)$ with
trivial twist, let $p$ be a prime and $B=(s,b)$ a geometric block.
For $\sigma\in\N(H)$ ending at $Q$, let $U=N_G(\sigma)$ and
$D=N_H(\sigma)=C_U(s)$. In $\M_U$ take all the geometric blocks
$(s,c)$ with $c$ primitive in $\bar A_s[U]^D$ satisfying
\begin{equation}\label{dade:eq:match}
 0\ne\br_Q(c)=\br_Q(b)\br_Q(c).
\end{equation}
Their union of labels is denoted by $B_\sigma$. The class of $s$ here
is its $U$-class. In particular $B_{(1)}=B$.
\end{definition}

Every $Q$-fixed basis coordinate has degree in $C_H(Q)\subseteq D$.
Hence the quotient at $Q$ is the same in both algebras. The map
\begin{equation}\label{dade:eq:onto}
 \bar A_s[U]^D\longrightarrow\bar A_s(Q)^D,\qquad x\longmapsto\br_Q(x)
\end{equation}
is onto. Indeed $Q\trianglelefteq D$, so the fixed basis lines form a
$D$-stable subspace giving a linear section. The image of each primitive
idempotent is therefore zero or primitive, since the source is
commutative and finite dimensional. If $b_\sigma$ denotes the sum of
the selected $c$, it follows that
\begin{equation}\label{dade:eq:sumimage}
 \br_Q(b_\sigma)=\br_Q(b).
\end{equation}
At $Q=P\ne1$ and $\sigma=(1<P)$ the usual correspondent of
\cite[Thm.~12.3]{LIB} already accounts for this whole image.

\begin{conjecture}[Geometric blocks]\label{dade:conj:geom}
Let $\M$ be a complex modular category with a marking $\Rep(G)$ of
trivial twist. Let $p$ be a prime and $B=(s,b)$ any geometric $p$-block.
For an integer $d>0$, a rational number $\delta$, a conjugacy class
$\Gamma$ in $G$ and a root of unity $\xi$, write $g_X$ for the
degree of a representative underlying $X$ and put
\begin{equation}\label{dade:eq:geomk}
 \gd_\sigma(d,\delta,\Gamma,\xi)=
 \#\{X\in B_\sigma\mid \din(X)=d,\ \delta_X=\delta,\
                    g_X^G=\Gamma,\ \theta_X=\xi\}.
\end{equation}
Then
\begin{equation}\label{dade:eq:GD}
 \boxed{\displaystyle
 \sum_{\sigma\in\N(C_G(s))/C_G(s)}
 (-1)^{\ell(\sigma)}\gd_\sigma(d,\delta,\Gamma,\xi)=0.}
\end{equation}
\end{conjecture}

The count \eqref{dade:eq:geomk} uses all matching labels, even if $Q$
moves $Y$. There is also a version $\gd^{\rm fix}_\sigma$ in which we
require $Q\leq G_Y$. This property is independent of the local
representative since $Q\trianglelefteq U$.

We may also impose that the underlying simple object belongs to a
specified $G$-orbit $\orb$ in $\Irr(\F)$. We denote the resulting
count by $\gd_{\sigma,\orb}(d,\delta,\Gamma,\xi)$. A local $U$-orbit
lies in a unique $G$-orbit, so this is well defined. The group in the
denominator in \eqref{dade:eq:GD} is $H$ because we have already fixed
the representative $s$ of the prime-to-$p$ part of the sector.

\section{Local comparison on the stabilizer}
\label{dade:sec:compare}

We give the local comparison for Conjecture~\ref{dade:conj:geom}.
Fix $Y\in\Irr(\F_{su})$, where $u$ is a $p$-element in $H$. Then
$I=G_Y\le C_H(u)$ and $s,u\in Z(I)$. We use the map~\eqref{dade:eq:psi} and the fibre formula~\eqref{mrt:eq:fibre}.

For $J\leq I$ let $\pr_J$ be linear projection in the twisted group
basis onto $J$. It sends central elements to central elements.
For a block $a$ of a split finite dimensional algebra over $k$, write
$\omega_a$ for the scalar action of its center on a simple in $a$.
It is independent of the simple since the block center is local.
If $a$ is a block of $k_{\bar\alpha_Y}J$, membership in the local
union can be tested using $\omega_a(\pr_J z_Y)$. This requires
some care since $\pr_J$ need not be multiplicative.

\subsection{Chains that fix the underlying simple object}
For $\sigma\in\N(I)$ ending at $Q$, let $U=N_G(\sigma)$, so
$J=I_\sigma$ and $su\in U$. We claim that
\begin{equation}\label{dade:eq:fixed}
 \psi_Y(b_\sigma)=\br_Q^\alpha(z_Y)\quad
 \text{in } k_{\bar\alpha_Y}J .
\end{equation}
Indeed, $\psi_Y$ is $Q$-equivariant on its domain. In the quotient
by $\langle u\rangle$ the further deletion at $Q$ retains exactly
the coordinates fixed by $\langle Q,u\rangle$. Here $u$ centralizes
$Q$. The images of $b_\sigma$ and $b$ after these two deletions agree
by \eqref{dade:eq:sumimage}. Equivariance of the partial trace sends
proper transfers to proper transfers. The output on the local side
is unchanged by deletion at $Q$, by normality of $Q$ in $J$ and the
last argument of Lemma~\ref{dade:lem:zero}. This proves the fixed
comparison \eqref{dade:eq:fixed}.

Fixing the $p'$-part $s$ reduces conjugation to $H$. For fixed $\sigma$
local labels with that representative are parametrized by $D$-orbits
of $Y$ and irreducibles of $J=I\cap U$, where $D=N_H(\sigma)$.
The stabilizer acts by inner conjugation on the twisted algebra,
so there is no further division of multiplicities. Equivalently one
takes $H$-orbits of pairs $(\sigma,Y)$ and then the characters at a
representative. Fixing $Y$ first gives $I$-orbits of chains. When
$Q\le I$ these are exactly $\N(I)/I$. Thus \eqref{dade:eq:fixed}
expresses the fixed version of \eqref{dade:eq:GD} as a sum of
\eqref{dade:eq:ID} over the primitive summands of $z_Y$. Defect-zero
summands give no terms by Lemma~\ref{dade:lem:zero}. The scalar
refinement in Proposition~\ref{dade:prop:cover} retains the twist,
and \eqref{dade:eq:delta} retains $\delta$.

\subsection{A nilpotence lemma}
The following argument permits all underlying simples in the local count.

\begin{lemma}[Deletion on a neutral summand]\label{dade:lem:nil}
Let $k$ be a perfect splitting field of characteristic $p$, $D$ a finite group
and $Q\trianglelefteq D$ a $p$-subgroup. Let $A$ be a finite dimensional
$D$-graded $k$-algebra with central degree-one part $A_1$.
Suppose $Q$ acts by algebra automorphisms taking $A_t$ to
$A_{qtq^{-1}}$ for $q\in Q$. Let $e$ be a $Q$-fixed primitive
idempotent of $A_1$ with $eA_1/\rad(eA_1)=k$.
The kernel of the Brauer quotient on $(eA)^Q$ is nilpotent.
\end{lemma}
\begin{proof}
In $eA$, the homogeneous nonunits span a graded ideal. Indeed,
a product which is a unit in a finite dimensional algebra has unit
factors. In a component containing a unit, multiplication by its inverse
identifies the component with $eA_1$, and its nonunits with the
radical there. The inverse of a homogeneous unit is homogeneous, by
looking at degrees. Hence the nonunits in each component form a subspace.

If $\rad(eA_1)^m=0$, a product of $m|D|$ homogeneous nonunits vanishes.
In each successive segment of $|D|$ factors, two partial degrees
(including the empty prefix) coincide. The intervening product is a
degree-one nonunit. These $m$ central radical factors can be collected,
proving nilpotence. The quotient is a twisted group algebra $k_\beta T$
with one line for each degree $t$ admitting a homogeneous unit.
These degrees form a $Q$-stable subgroup $T\le D$.

Put $R=T\cap Q\trianglelefteq T$. The homogeneous unit extension of
$R$ by $k^\times$ splits uniquely. Indeed raising to $|R|$ is then bijective on $k^\times$,
and multiplying the cocycle identity over the last variable shows
that $\beta^{|R|}$ is a coboundary on $R$. Uniqueness follows from
$\Hom(R,k^\times)=1$. Thus the lift of $R$ is preserved by $Q$ and
by conjugation by homogeneous units. The ideal generated by the
augmentation ideal of the lift is nilpotent, since it is normalized
by those units and the augmentation ideal of a finite $p$-group is
nilpotent. The latter follows by induction after factoring out a
central subgroup of order $p$.

The resulting algebra has one line per coset in $T/R$, as seen by
choosing coset representatives in the homogeneous basis.
Since $[Q,T]\le R$, the group $Q$ fixes each line and acts trivially
on it in characteristic $p$. The composite quotient has nilpotent
kernel and annihilates all transfers from proper subgroups of $Q$.
This proves the assertion.
\end{proof}

\subsection{All underlying simples}
The restriction of $\psi_Y$ to the $\langle u\rangle$-invariants of
$(\bar A_s)_1$ takes scalar values. Among the primitive idempotents of
$(\bar A_s)_1$ there is exactly one $u$-fixed idempotent $e_Y$ with
$\psi_Y(e_Y)=1$. Indeed the fixed idempotents and the nontrivial orbit sums together add to $1$. Each nontrivial orbit sum is a proper transfer and maps to zero. The remaining images are orthogonal scalar idempotents. By equivariance, $I$ fixes
$e_Y$. Define $L_Y=\Stab_H(e_Y)$.

\begin{proposition}[The local test]\label{dade:prop:test}
Let $\M$ be a complex modular category with trivial-twist marking
$\Rep(G)$, $p$ a prime, $B=(s,b)$ a geometric block, and
$Y\in\Irr(\F_{su})$ with $u$ a $p$-element of $H=C_G(s)$.
Take a chain $\sigma\in\N(H)$ ending at $Q$ and set $U=N_G(\sigma)$,
$D=N_H(\sigma)$, $I=G_Y$ and $J=I\cap U$.
If $su\notin U$ or $Q\not\le L_Y$, there is no contribution over this
representative $Y$. Otherwise the local label $(Y,\rho)$, with $\rho$
belonging to a block $a$ of $k_{\bar\alpha_Y}J$, belongs to $B_\sigma$
exactly when
\begin{equation}\label{dade:eq:projection}
                 \omega_a(\pr_J z_Y)=1 .
\end{equation}
\end{proposition}
\begin{proof}
Support requires $su\in U$, equivalently $u\in D$. In the local algebra
$A=\bar A_s[U]$ the sum of the idempotents in the $D$-orbit of $e_Y$
is a central invariant idempotent. If $Q$ moves $e_Y$, it fixes none
of this orbit since $Q\trianglelefteq D$. The orbit sum has zero
Brauer image and is orthogonal to $b_\sigma$ by the selection rule
\eqref{dade:eq:match}. Its image under $\psi_Y$ is $1$, so no label
over $Y$ is selected.

Suppose $Q$ fixes $e_Y$. Project $b$ onto the degrees in $D$, obtaining
$x\in A^D$. We have $\br_Q(x)=\br_Q(b)$ because $C_H(Q)\le D$.
By \eqref{dade:eq:sumimage}, $e_Y(x-b_\sigma)$ belongs to the kernel
of the Brauer quotient on $(e_Y A)^Q$. Here one can multiply any
expression as a sum of proper transfers by $e_Y$ inside the transfers.
It is nilpotent by Lemma~\ref{dade:lem:nil}.
This element is $u$-invariant, and its image under $\psi_Y$ is
central in the twisted algebra of $J$ by $J$-invariance. Projection
to $D$ commutes with deletion at $\langle u\rangle$ on the retained
degrees. The degree property of \eqref{dade:eq:psi} therefore gives
\begin{equation}\label{dade:eq:nilprojection}
 \psi_Y(e_Y(x-b_\sigma))=\pr_J z_Y-\psi_Y(b_\sigma).
\end{equation}
Every central character kills the left hand side. The rightmost
idempotent detects exactly the selected local labels by
\cite[Lem.~13.3 and (13.5)]{LIB} in $\M_U$. This proves the test
\eqref{dade:eq:projection}.
\end{proof}

\section{Cancellation on a larger group of chains}\label{dade:sec:marks}

We prove the forward implication for all labels in
Conjecture~\ref{dade:conj:geom}. The issue is that the local test in
Proposition~\ref{dade:prop:test} leaves chains in $L_Y$, which can be
larger than $I$.

\begin{lemma}[Counting fixed chains]\label{dade:lem:marks}
Let $I\le L$ be finite groups, $p$ a prime, and $f$ a rational-valued
function on the subgroups of $I$, constant on $I$-conjugacy classes.
For $u\in Z(I)$ a nonidentity $p$-element, one always has
\begin{equation}\label{dade:eq:sing}
 \sum_{\sigma\in\N(L)^{\langle u\rangle}/I}
       (-1)^{\ell(\sigma)} f(I\cap L_\sigma)=0 .
\end{equation}
For $u=1$, the same conclusion holds if, for every $S\le I$ with
$O_p(S)=1$, one has
\begin{equation}\label{dade:eq:recursive}
 \sum_{\tau\in\N(S)/S}(-1)^{\ell(\tau)} f(S_\tau)=0 .
\end{equation}
\end{lemma}
\begin{proof}
For $R\le I$ define $m_R(S)=|(I/S)^R|$. With representatives up to
$I$-conjugacy, the matrix $(m_R(S))$ is triangular in subgroup order
with diagonal $[N_I(R):R]$. The functions $m_R$ form a rational basis.
On each $I$-orbit of chains the weight $m_R$ counts exactly the chains
fixed by $R$.

If a subgroup $W\le L$ has nontrivial $O_p(W)$, the signed number of
$W$-fixed normal chains in $L$ is zero. Indeed use
Lemma~\ref{dade:lem:toggle} to allow all chains. Every vertex of a
$W$-fixed chain is normalized by $O_p(W)$. Insert or delete
$Q_iO_p(W)$ at the last vertex $Q_i$ missing $O_p(W)$.
The inserted vertex is $W$-stable. Taking $W=R\langle u\rangle$
when $u\ne1$ proves \eqref{dade:eq:sing} on every basis function.

For $u=1$, interpolate $f$ on the subgroups $S$ with $O_p(S)\ne1$
by a linear combination of $m_R$ with $O_p(R)\ne1$, using the
corresponding triangular submatrix. Each such $m_R$ satisfies
\eqref{dade:eq:recursive} for every $S$. Indeed the sum for $m_R$
counts with signs the $R$-fixed elements of the induced $I$-set
$I\times_S\N(S)$. Over an $R$-fixed coset $aS$ the count is that of
$a^{-1}Ra$-fixed chains in $S$, which vanishes. For $O_p(S)=1$,
every nonempty chain (positive length) has a stabilizer with nontrivial
$p$-core. Thus \eqref{dade:eq:recursive} determines $f(S)$ from values
where interpolation already holds. The combination agrees with $f$
everywhere. Applying the same fixed-chain cancellation inside $L$
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dade:thm:main}, forward direction]
Proposition~\ref{dade:prop:cover} proves \textup{(i)}$\Rightarrow$
\textup{(ii)} and the fixed comparison \eqref{dade:eq:fixed} proves
\textup{(i)}$\Rightarrow$\textup{(iv)}. For \textup{(iii)} fix
a representative $Y$ as in Proposition~\ref{dade:prop:test}.
An orbit contributes zero unless it has a representative of degree
$su$ with $(su)^G=\Gamma$ and $\Delta_Y=\delta-d$. In what follows
take such a representative. By the orbit argument following
\eqref{dade:eq:fixed} and the local test \eqref{dade:eq:projection},
its chains are exactly $\N(L_Y)^{\langle u\rangle}/I$, with stabilizer
$J=I\cap (L_Y)_\sigma$ in $I$. Indeed $Q\le L_Y$ puts the chain in
$L_Y$ and $su\in U$ says that $u$ normalizes all its vertices.

For $S\le I$ containing $su$ let $f_Y(S)$ count the irreducible
multiplicity spaces $\rho$ of $S$ with
\begin{equation}\label{dade:eq:f}
 v_p(|S|/\dim\rho)=d,\qquad
 \omega_{a_\rho}(\pr_S z_Y)=1,\qquad
 \omega_Y\rho(u_{su})=\xi ,
\end{equation}
where $a_\rho$ is the reduced block of $\rho$. For $su\notin S$ set
$f_Y(S)=0$. This function is invariant under $I$-conjugacy by
inner transport in the twisted algebra.

Within a single
ambient $G$-orbit $\orb=GY$ the underlying simples whose degrees have
$p'$-part equal to $s$ form just one $H$-orbit. Indeed an element
carrying one such representative to a second one must centralize the
$p'$-part. The sum for this orbit is therefore
\begin{equation}\label{mrt:eq:orbit}
 \sum_{\sigma\in\N(H)/H}(-1)^{\ell(\sigma)}
       \gd_{\sigma,\orb}(d,\delta,\Gamma,\xi)
 =
 \sum_{\sigma\in\N(L_Y)^{\langle u\rangle}/I}
       (-1)^{\ell(\sigma)} f_Y(I\cap (L_Y)_\sigma).
\end{equation}
Both sides count the same signed $H$-orbits of pairs $(\sigma,Y')$
with a multiplicity representation, first fixing the chain and then
fixing the object. If a pair cannot meet the selection rule
\eqref{dade:eq:projection}, its weight is zero. This argument includes
the orbits for which the terminal subgroup moves $Y'$.
By Lemma~\ref{dade:lem:marks} the right hand side of
\eqref{mrt:eq:orbit} vanishes unconditionally for $u\ne1$.

Now suppose $u=1$. Fix $S\le I$ with $O_p(S)=1$. If $s\notin S$,
all weights in \eqref{dade:eq:recursive} vanish. Otherwise $s$ is in
every chain stabilizer in $S$. For $\tau\in\N(S)$ with terminal
subgroup $R$ and $V=S_\tau$, a local block $c$ of $V$ lies under a
unique block $a$ of $S$ in the sense $c\br_R^\alpha(a)=c$.
For any $w$ in the center of $k_{\bar\alpha_Y}S$,
\begin{equation}\label{dade:eq:omega}
       \omega_c(\pr_V w)=\omega_c(\br_R^\alpha(w))=\omega_a(w).
\end{equation}
For the first equality, $C_S(R)\le V$ gives
$\br_R^\alpha(\pr_V w)=\br_R^\alpha(w)$. On the local algebra,
deletion has nilpotent kernel on invariants by
Lemma~\ref{dade:lem:nil} with degree-one part $k$ and $R\trianglelefteq V$.
Both terms are central in $k_{\bar\alpha_Y}V$, since $V$ normalizes $R$ and contains $C_S(R)$. Their difference is therefore a central nilpotent. For the second equality, compose the unital Brauer map on
the center with $\omega_c$. The resulting homomorphism sends $a$
to $1$, so it is $\omega_a$.

Apply \eqref{dade:eq:omega} to $w=\pr_S z_Y$ and use
$\pr_V\pr_S=\pr_V$. The blocks in the weight $f_Y(V)$ are exactly the
local summands of the blocks selected for $f_Y(S)$. Projective Dade
on the covers of $S$, through Proposition~\ref{dade:prop:cover},
gives \eqref{dade:eq:recursive} on every such block of positive
defect, retaining the scalar of $u_s$. For trivial defect the assertion
follows from $d>0$ and Lemma~\ref{dade:lem:zero}. Now apply
Lemma~\ref{dade:lem:marks} to the right hand side of
\eqref{mrt:eq:orbit}. This gives cancellation on every $\orb$ and
proves \textup{(iii)} on summing over the orbits. For \textup{(iv)}
the argument following \eqref{dade:eq:fixed} already applies on each
orbit. If $u\ne1$, then $1\ne\langle u\rangle\le O_p(I)$, giving
the unconditional fixed-object case by Proposition~\ref{dade:prop:cover}.
When $G$ is $p$-solvable, all the subgroups and central extensions
used here are $p$-solvable. It therefore suffices in this case to assume
\eqref{dade:eq:group} for $p$-solvable groups.
\end{proof}

\section{Recovering projective Dade}\label{dade:sec:reverse}

\begin{proof}[Proof of Theorem~\ref{dade:thm:main}, converse]
Take a finite group $L$ with $A=O_p(L)\le Z(L)$, a block $f$ of $L$
with defect group strictly larger than $A$, and $\lambda\in\Irr(A)$.
Write $\tau:L\to I=L/A$ for the quotient.

\paragraph{The inertia assertion.}
Let $I$ act on $\Rep(A)$ by identity functors with tensor coherence
given on an $A$-module by the action of
$r(i)r(j)r(ij)^{-1}\in A$ for a section $r:I\to L$ with $r(1)=1$.
Centrality gives the cocycle identity, and group elements act as
tensor natural automorphisms. With the convention
$u_i T_i(u_j)=u_{ij}\circ T_2^{i,j}$, the equivariant structure of
an $L$-representation is $u_i=\rho(r(i))$. Conversely these equations
give the $L$-action. The same holds for any subgroup and its preimage.
On $Y=\lambda$ one obtains precisely the characters over $\lambda$.
The reduced algebra is $kI$ since all $p$-power roots reduce to one.
The central quotient sends $f$ to a primitive block with nontrivial
defect. This is the central quotient argument of
\cite[Lem.~15.6]{LIB}, including its compatibility with Brauer maps.
Lifting chains adds $v_p(|A|)$ to the inertia defect, hence
\eqref{dade:eq:ID} gives \eqref{dade:eq:group}. Defects below that
shift contribute nothing by Lemma~\ref{dade:lem:zero}.

\paragraph{Reduction to a faithful central character.}
For the geometric converse we first explain why only cyclic central
$p$-kernels are needed. Factor out $K_0=\ker\lambda$. In $L/K_0$
the $p$-core is $A/K_0$, the character induced by $\lambda$ is faithful,
and the acting group is still $I$. Chains in $L$ based at $A$
correspond to chains in the quotient based at $A/K_0$. Their
stabilizers correspond by taking full preimages. The block $f$ and
all of its inducing local blocks descend by \cite[Lem.~15.6]{LIB}.
Indeed the quotient commutes with the Brauer maps by grouping the
lifts of a coordinate into orbits under the lifted vertex. Nontrivial
orbits contribute zero in characteristic $p$. The defect groups still
strictly contain the respective $p$-cores. Characters over $\lambda$
factor through the quotient, and their ordinary defects drop by
$v_p(|K_0|)$ on every chain. Thus we may assume that $A$ is cyclic
and $\lambda$ is faithful.

\paragraph{The geometric assertions.}
Use the double of the category of $L$-graded vector spaces with trivial
associator, with the quotient marking
\begin{equation}\label{dade:eq:quotmark}
 \M=\Z(\Vec_L),\qquad \Rep(I)\subseteq\Rep(L)\subseteq\M .
\end{equation}
A bundle is an $L$-graded space with a compatible conjugation action.
An equivariant $\Fun(I)$-module splits over the cosets. Its fibre at
the identity coset is an $A$-equivariant $L$-graded space, and the
other fibres are obtained by transport. Tensor product over $\Fun(I)$
is convolution on that fibre. Thus $\F$ has simples $(x,\eta)$ in
$L\times\widehat A$ with degree $\tau(x)$, and $I$ acts by conjugating
$x$ and fixing $\eta$. For $U\le I$ the same description gives
$\M_U\simeq\Z(\Vec_{\tau^{-1}(U)})$.
See also \cite[Thm.~3.5 and Cor.~3.7]{GNN} and \cite[\S14.7]{LIB}.

At $s=1$ the invariant algebra and its projection are
\begin{equation}\label{dade:eq:fiber}
 \bar A_1^I=Z(kL)\otimes k\widehat A,\qquad
 \br_Q(f\otimes1)=\Br_{\tau^{-1}(Q)}(f)\otimes1 .
\end{equation}
Indeed a coordinate is fixed precisely when its first entry commutes
in $L$ with every lift of $Q$. The second factor is local, so the
primitive idempotents are $f\otimes1$. The same formulas hold locally.
The matching condition \eqref{dade:eq:match} is exactly ordinary
block induction on the preimages, by \cite[Lem.~2.3]{Mason23}.

In the identity sector of this marking we have, for every chain,
\begin{equation}\label{dade:eq:identity}
 x\in A,\quad \chi\in\Irr(\tau^{-1}(I_\sigma),c),\quad c^L=f,\quad
 \theta=\frac{\chi(x)}{\chi(1)},\qquad
 \din=v_p(|I_\sigma|/\chi(1)).
\end{equation}
Here the flux $x$ is central. To see the parameter $f\otimes1$
directly, the image of the geometric idempotent under the trace at
$1$ forgets equivariance down to $A$. Evaluating at the flux $x$
weights each $\eta$-coordinate by $\eta(x)$ and then applies the
central character of $\chi$ to the first coordinate, as in
\cite[(14.1)--(14.3) and Cor.~14.1]{LIB}. Since $\eta(x)$ reduces to
$1$, the parameter has exactly the stated action. Every such $Y$ is
fixed by all of $I$. In particular both versions count these same
labels.

Even if only $d>0$ is retained, every sector other than the identity
contributes zero. Its degree has nontrivial $p$-part, since this
block lies over $s=1$. The cancellation just proved for such sectors
uses no group conjecture. Thus either geometric identity, divided by
$|A|$, gives the group sum \eqref{dade:eq:group} at
$a=d+v_p(|A|)$ with the central character unrestricted.
At $d\le0$ every such term vanishes by Lemma~\ref{dade:lem:zero}
applied to the corresponding inertia blocks over each $\eta$.

\paragraph{Separating central characters.}
If $A=1$ the proof is complete. Otherwise let $A_1$ be the unique
subgroup of $A$ of order $p$. Apply the same geometric assertion
to $L/A_1$ with its own central $p$-core $A/A_1$ and the image of
$f$. The inertia defect $d$ is unchanged. The resulting group sum
counts just the characters trivial on $A_1$, precisely those with
nonfaithful central character on $A$. Divide the geometric sum for $L$ by $|A|$ and subtract the sum for
$L/A_1$ divided by $|A/A_1|$. These divisions are made on
integer counts before reduction. The remaining sum is zero for the
union of the faithful characters.
All faithful characters of the cyclic group $A$ are conjugate under
automorphisms of a cyclotomic splitting field fixing the $p'$-roots.
These automorphisms preserve every block. Indeed, in a cyclotomic
splitting field at $p$ the $p'$-roots generate the unramified part,
while the $p$-power cyclotomic extension is totally ramified. These
automorphisms act trivially on the residue field and preserve the
reductions of the integral block idempotents, which have unique central
lifts. They preserve degrees and commute with restriction to $A$.
Consequently the faithful characters have equal sums. Dividing by
their number gives \eqref{dade:eq:group} for $\lambda$. This proves
both geometric converses in Theorem~\ref{dade:thm:main}.
\end{proof}

\begin{remark}[A shorter converse with twists]\label{dade:rem:primitive}
After factoring out $\ker\lambda$, the central $p$-group $A$ is cyclic
and $\lambda$ faithful. A primitive $|A|$-th root as prescribed twist
in \eqref{dade:eq:identity} selects exactly one $x$ for every faithful
central character and none for any other. The same Galois argument
then gives the fixed-$\lambda$ assertion directly.
\end{remark}

\section{Consequences and a counterexample}\label{dade:sec:examples}

\begin{corollary}[Canonical markings of twisted doubles]\label{dade:cor:double}
At a fixed prime $p$, the geometric identity \eqref{dade:eq:GD}
for all $\Z(\Vec_G^{\omega^{-1}})$ over $\CC$, with $G$ finite,
$\omega$ a normalized $3$-cocycle and marking the canonical $\Rep(G)$,
is equivalent to ordinary Dade at $p$ for all finite groups.
Here ordinary Dade means \eqref{dade:eq:group} with $O_p(L)=1$.
One can replace $\din$ by $\delta_X$ in this family.
\end{corollary}
\begin{proof}
We may use a root-of-unity cocycle representative. Indeed, for
$n=|G|$, multiplying the cocycle identity over the last variable
writes $\omega^n$ as a coboundary. Dividing $\omega$ by the coboundary
of a pointwise $n$-th root of the corresponding normalized cochain
gives the desired representative. The induced equivalence is the
identity on graded objects with a change of tensor constraint and
preserves the canonical marking.
The neutral component is $\Vec$ and every homogeneous simple has
dimension one, so $\Delta_Y=0$ by \eqref{dade:eq:delta}.
The sectors with nontrivial $p$-part cancel unconditionally by
Theorem~\ref{dade:thm:main}. At a $p'$-element $s$ the multiplicity
cocycle has cohomologically trivial $p$-part by
\cite[Lem.~15.3, (15.9) and (15.11)]{LIB}. The change of basis is
compatible with restriction. On every subgroup occurring in the proof
one can therefore use a central $p'$-extension. When the subgroup has
trivial $p$-core, the extension also has trivial $p$-core. The scalar
condition on the kernel is automatic on a block. Thus ordinary Dade
suffices. Conversely in the untwisted double at $s=1$, the identity
sector in \cite[Cor.~14.1]{LIB} gives precisely the ordinary characters
of a specified block of $G$. On the chain normalizers the matching
rule \eqref{dade:eq:match} is ordinary block induction. This recovers
every ordinary sum of positive character defect. For a positive-defect
block the zero term vanishes by Lemma~\ref{dade:lem:zero}.
\end{proof}

\paragraph{The term at zero inertia defect.}
In the version requiring $Q\le G_Y$, one may remove the condition
$d>0$ if one keeps the following right hand side. For a complex marked
modular category and a fixed triple $(\delta,\Gamma,\xi)$, let
$\gd_\sigma^{\rm fix}(*,\delta,\Gamma,\xi)$ denote the sum over all
$d\ge0$. Assuming projective Dade, one obtains
\begin{equation}\label{dade:eq:correction}
 \sum_{\sigma\in\N(H)/H}(-1)^{\ell(\sigma)}
 \gd_\sigma^{\rm fix}(*,\delta,\Gamma,\xi)
 =\gd_{(1)}(0,\delta,\Gamma,\xi).
\end{equation}
Indeed $Q$ is normal in $I_\sigma$ in the fixed comparison
\eqref{dade:eq:fixed}. Lemma~\ref{dade:lem:zero} applies to every
positive-length chain. For the unrestricted local count, zero inertia
defect can occur on both sides of the comparison.

\begin{example}[A quotient marking at $2$]\label{dade:ex:S4}
Take $L=S_4$ and let $V$ be the normal Klein four group of double
transpositions together with the identity. Give $\Z(\Vec_L)$ the
marking by $\Rep(G)$ for $G=L/V\simeq S_3$. Use the principal
geometric $2$-block $B$, the identity $G$-sector, numerical defect
$\delta=2$ and twist $-1$. There are two chains up to conjugacy,
$(1)$ and $(1<P)$ with $P$ of order two. The inverse image of
$N_G(P)=P$ is a dihedral group of order eight, written $D_8$.
The corresponding category is $\Z(\Vec_{D_8})$ by the coset-fibre
description of \eqref{dade:eq:quotmark}, retaining $V$-equivariance
on the fibre. This double has a single geometric block by
\cite[Cor.~14.1]{LIB}. The principal parameter survives deletion at
$P$. For instance, a transposition has $2$-group centralizer in
$S_4$, and its flux occurs in $B$ by \cite[Cor.~14.1]{LIB}, so the
support formula \cite[Thm.~13.1, (13.3)]{LIB} gives relative defect
group $P$. To see the asserted occurrence, the principal ordinary
idempotent has augmentation one. Brauer deletion preserves this
augmentation by orbit counting, and a $2$-group algebra has just
one block. The same argument applies to double transpositions.

In the identity quotient sector the flux belongs to $V$.
The identity flux has twist $1$. Globally all three other elements
are conjugate, with centralizer $D_8$. Its four linear characters
are trivial on the central involution, and its unique irreducible
of degree two acts there by $-1$. Thus there is one global label.
Locally the central involution gives one such label. The remaining
two elements make one class with centralizer $V$, of whose four
linear characters exactly two take value $-1$ on a representative.
By \cite[(14.1)]{LIB} the respective numerical defects are
$v_2(8/2)=v_2(4/1)=2$. Thus the proposed replacement of $d>0$ by
$\delta>0$ alone would give
\begin{equation}\label{dade:eq:failure}
 \begin{array}{c|rr|r}
    & (1)&(1<P)&\text{alternating sum}\\ \hline
 \text{all labels at }(\delta,\Gamma,\xi)=(2,\{1\},-1)&1&3&-2\\
 Q\text{ fixes }Y\text{ at the same triple}&1&0&1\\
 \din>0\text{ at the same triple}&0&0&0 .
 \end{array}
\end{equation}
Indeed in $\Z(\Vec_V)$ the six pairs $(x,\eta)$ with $\eta(x)=-1$
are a free $G$-orbit. A nonzero $x$ and the distinct nonzero element
of $\ker\eta$ determine an ordered pair of distinct nonzero elements
of $V$. Hence the inertia is trivial both globally and locally.
All six pairs have $\Delta_Y=v_2(|V|)=2$.
\end{example}

\begin{example}[Moving simples at positive inertia defect]\label{dade:ex:moving}
Use $D_8$ and $V$ from Example~\ref{dade:ex:S4}. Mark the double
of $D_8\times C_2$ by the quotient
$G=(D_8\times C_2)/(V\times1)\simeq C_2^2$ at $p=2$.
There is just one geometric block by \cite[Cor.~14.1]{LIB}.
Every normalizer is $G$, so all chains select that same block.
The six pairs in Example~\ref{dade:ex:S4} form three orbits of size
two, each with stabilizer the last factor $C_2$. Each orbit gives
two labels of twist $-1$ since the stabilizer is cyclic and its
multiplier splits. Thus $\din=1$ and $\delta=3$.
For this triple all six labels enter every term of the unrestricted
sum. Its value is $6(1-4+3)=0$, since the nontrivial subgroups are
the three lines and $G$ itself. With the fixed condition only the
trivial chain and the chain ending at the last factor of order two
contribute, giving $6(1-1)=0$.
\end{example}

\section{Signed residues in the chain conjecture}
\label{mrt:sec:residues}

In the \emph{signed-residue version of projective Dade} we impose
in every summand of \eqref{dade:eq:group}, for $V=L_\sigma$ and
$a=v_p(|V|/\chi(1))$, the same prescribed class
$[p^{-a}|V|/\chi(1)]\in\mathbb F_p^\times/\{\pm1\}$.
We impose no Galois stabilizer condition. For related refinements
in the $p$-solvable case see \cite[Abstract]{Turull17}.
We state the application below in terms of the precise group identity used.

\begin{theorem}[Geometric reduction with formal codegrees]\label{mrt:thm:residue}
Fix a prime $p$. The signed-residue version of projective Dade for
all finite groups is equivalent to the following assertion for all
complex modular categories with a Tannakian marking of trivial twist.
In the geometric identity~\eqref{dade:eq:GD}, at every positive
inertia defect $d$ and numerical defect $\delta$, one may also prescribe
$\res_\delta(X)$ along with the ambient sector and the twist.
The equivalence persists for the fixed-object count or after further
specifying one ambient orbit. The refined identities hold unconditionally
in sectors with nontrivial $p$-part. For $p$-solvable marking groups
it suffices to assume the signed-residue group identity for $p$-solvable groups.
\end{theorem}
\begin{proof}
Fix one orbit in the orbit formula~\eqref{mrt:eq:orbit}. By
\eqref{mrt:eq:residueconversion} a given geometric residue either
specifies one signed residue of the multiplicity space or is impossible
on the entire orbit. In the first case impose it in the subgroup
function~\eqref{dade:eq:f}, and in the second use the zero function.
In the passage to the central extension~\eqref{dade:eq:shift} the
signed residue is multiplied by $[|Z|_{p'}]$, independently of the
chain. The comparison of block characters~\eqref{dade:eq:omega}
is unaffected. Thus the proof of Theorem~\ref{dade:thm:main} applies
with these weights. The cancellation in \eqref{dade:eq:sing} for
$u\ne1$ is unconditional. For $p$-solvable $G$ the covers are
$p$-solvable, so the restricted hypothesis suffices.

Conversely, in the quotient marking~\eqref{dade:eq:quotmark} we have
$\mathcal D_{\D}=|A|$ and $d_Y=1$. At inertia defect $d$, choose
$\varpi_\delta=p^\delta$ with $\delta=d+v_p(|A|)$. Then
\eqref{mrt:eq:residueconversion} is simply the inverse square of
the ordinary signed residue upstairs, since $|A|$ is a $p$-power.
Quotienting by $\ker\lambda$ preserves signed residues. Now apply the
primitive-twist argument of Remark~\ref{dade:rem:primitive} separately
for each signed residue. The Galois automorphisms used there preserve
degrees, hence the prescribed class. The case $A=1$ uses the identity
flux and twist $1$.
\end{proof}

\paragraph{Relation with height zero.}
For a block $B$ of numerical defect $d_B=\max_{X\in B}\delta_X$ and
relative defect group $P\ne1$, the labels of height zero satisfy
$\delta_X=d_B$ and $\din(X)=\log_p|P|$ by
\cite[Thm.~13.1, (13.1)--(13.2)]{LIB}. If $|P|=p$, the only possible
positive-length chain contributing to \eqref{dade:eq:GD} is $(1<P)$
up to conjugacy, by \cite[Lem.~12.2]{LIB}. Its matching block is the
correspondent of the same numerical defect by \cite[Thm.~12.3]{LIB}.
At these two defect values the formula therefore gives exactly the
sector and twist equality of \cite[Conj.~13.7]{LIB}. Higher relative
defect allows intermediate normalizers. The full alternating identity
then requires the chain argument, whereas \cite[Thm.~20.1]{LIB}
treats the two height-zero counts.

With the extra residue variable the identical two-chain argument
gives \eqref{mrt:eq:IN} when $|P|=p$ under the hypothesis of
Theorem~\ref{mrt:thm:residue}. We make no general two-term deduction
by dropping intermediate chain normalizers.

\clearpage\part{Unconditional moments}
\section{First moments in corresponding geometric blocks}\label{mrt:sec:moment}

For $C=B$ or $B^\sharp$ and fixed sector and twist define the
normalized mass
\begin{equation}\label{mrt:eq:mass}
 \mass_C(\Gamma,\xi)=
 \varpi_{d_B}^2\!
 \sum_{\substack{X\in C\\ g_X^G=\Gamma,\ \theta_X=\xi}}
          \frac1{f_X}\ \in\OO .
\end{equation}
Each term has valuation $2(d_B-\delta_X)$. Its reduction is therefore
zero off height zero. On reduction, \eqref{mrt:eq:mass} is the sum
of the elements of the multiset~\eqref{mrt:eq:multiset} in $k$.

\begin{theorem}[First moment and maximal sectors]\label{mrt:thm:moment}
Let $\M$ be a complex modular category marked by $\Rep(G)$ of trivial
twist, $p$ a prime, $B=B_G(s,b)$ a geometric block with relative
defect group $P\le C_G(s)$, and $B^\sharp$ its correspondent in
$\M_{N_G(P)}$. With a common normalization as in \eqref{mrt:eq:mass},
for every conjugacy class $\Gamma=g^G$ and root of unity $\xi$,
\begin{equation}\label{mrt:eq:firstmoment}
 \boxed{\displaystyle
 \mass_B(\Gamma,\xi)\equiv\mass_{B^\sharp}(\Gamma,\xi)\pmod{\mm}.}
\end{equation}
If the $p$-part $g_p$ of $g$ has order less than $|P|$, both reductions
vanish. If $|g_p|=|P|$, the labels in the sector correspond exactly
with identical formal codegrees and twists, hence \eqref{mrt:eq:IN}
holds there and the masses are equal before reduction. If $|g_p|>|P|$,
neither block meets the sector.
\end{theorem}
\begin{proof}
We first treat either block separately, writing the argument in the
ambient notation. Choose $Y$ with degree $g=su$, $u=g_p$, and
put $I=G_Y$. On this orbit let $E_{B,Y}$ be the integral projector
of \eqref{mrt:eq:projector}. We may suppose the orbit contributes.
The integral transfer formula in \cite[Thm.~13.1, proof of (13.6)]{LIB}
gives
\begin{equation}\label{mrt:eq:transfer}
 E_{B,Y}=\sum_t\Tr_{Q_t}^{I}(a_t),\qquad
 a_t\in(\OO_{\alpha_Y}I)^{Q_t},\qquad
 \langle u,Q_t\rangle\le x_t P x_t^{-1}
 \quad (x_t\in C_G(s)).
\end{equation}
The trace here sums the conjugates over the left cosets of $Q_t$.
For the local block use its own marking group and the same $P$.
In particular $|u|\le|P|$. We need the formula over $\OO$,
since the estimate below concerns valuations before reduction.

If $\xi$ occurs on this orbit, the central element
$W=(\omega_Y/\xi)u_g$ satisfies $W^{|g|}=1$. Indeed $u_g$ is a unit of the twisted order and its scalar on
any irreducible is a root of unity, so $\omega_Y/\xi$ is a unit.
The indicated power
is a scalar and acts by one on a representation of twist $\xi$.
The average of its powers projects onto that twist. Write $[a]_1$
for the coefficient of the identity in the twisted group basis.
The trace of left multiplication by $a$ on the regular module is
$|I|[a]_1$. Decomposing that module over $K$ gives
\begin{equation}\label{mrt:eq:twisttrace}
 \sum_{\substack{\rho:\,(Y,\rho)\in B\\\theta_{Y,\rho}=\xi}}
       (\dim\rho)^2=
 \frac{|I|}{|g|}\sum_{j=0}^{|g|-1}[E_{B,Y}W^j]_1 .
\end{equation}
Since $W$ is central and integral, the coefficient of the identity in
$\Tr_{Q_t}^I(a_t)W^j$ is $[I:Q_t][a_tW^j]_1$.
Thus every coefficient on the right of \eqref{mrt:eq:twisttrace}
has valuation at least $v_p(|I|)-\log_p|P|$. The valuation of the
dimension-square sum is at least
$2v_p(|I|)-\log_p|P|-v_p(|g|)$.

If the orbit contains a height-zero label, apply
\eqref{mrt:eq:heightcriterion} and the formal codegree
formula~\eqref{mrt:eq:codeg}. The contribution of this orbit to
\eqref{mrt:eq:mass} has valuation at least
\begin{equation}\label{mrt:eq:massbound}
 2(d_B-\Delta_Y)-\log_p|P|-v_p(|g|)
     =\log_p(|P|/|u|).
\end{equation}
If the orbit has no height-zero label, its terms already have
strictly positive valuation. This proves the claimed vanishing for
$|u|<|P|$, in each block. The argument includes $p=2$.

Suppose $|u|=|P|$. The case $P=1$ is immediate. Otherwise
\eqref{mrt:eq:transfer} allows us to choose a representative with
$\langle u\rangle=P$ by $C_G(s)$-conjugation. Locally this equality
is automatic since $P$ is normal in $N_{C_G(s)}(P)$.
Any transporter between such representatives normalizes $P$.
Furthermore $I\le C_G(u)\le N_G(P)$, so the two multiplicity groups
coincide. Deletion at $P$ on the reduced twisted algebra of $I$
is the identity because $u\in Z(I)$. The fixed comparison
\eqref{dade:eq:fixed} for $(1<P)$ gives the same selected blocks
and hence the same representations on both sides. The intertwiners
give identical twists and \eqref{mrt:eq:codeg} gives identical formal
codegrees. This proves exact matching and completes the proof.
\end{proof}

\begin{corollary}[Rotation on one orbit]\label{mrt:cor:rotation}
For any complex modular category marked by $\Rep(G)$ of trivial twist,
any prime $p$, geometric block $B$ and underlying orbit represented by
$Y\in\F_g$, the sum of $(\dim\rho)^2$ over $(Y,\rho)\in B$ at a fixed
twist $\xi$ is unchanged upon replacing $\xi$ by $\xi\zeta$ for
$\zeta^{|g_p|}=1$. The same holds for the sum of $1/f_{Y,\rho}$.
\end{corollary}
\begin{proof}
By \cite[Thm.~13.1, proof following (13.5)]{LIB}, the integral projector
$E_{B,Y}$ has support in $p'$-degrees. In \eqref{mrt:eq:twisttrace}
only $j$ with $|g_p|\mid j$ can consequently occur. Starting from an
occupied twist, replace $W$ by $\zeta^{-1}W$ in the regular trace.
Its $|g|$-th power is still one. The new average selects the twist
$\xi\zeta$ and every contributing coefficient is unchanged. This
also precludes an empty twist fibre in a coset containing an occupied
one. Apply \eqref{mrt:eq:codeg} for the second assertion.
\end{proof}

For a noncyclic $P$ every occurring sector satisfies $|g_p|<|P|$.
Theorem~\ref{mrt:thm:moment} then gives separate vanishing of the first
moments. This is a statement in the residue field. It does not by
itself recover the multiplicities in \eqref{mrt:eq:IN}.

\subsection{Consequences of the first moment}
Fix an orbit meeting height zero and put $a=\log_p(|P|/|u|)$. The proof actually gives the rational congruence
\begin{equation}
 \sum_{\substack{\pi:\,(Y,\pi)\in B\\\theta_{Y,\pi}=\xi}}
 \left(\frac{\dim\pi}{[I:P]}\right)^2
 \in p^a\mathbb Z_{(p)}
\end{equation}
after $P$ has been placed in $I$. Indeed the valuation estimate in \eqref{mrt:eq:twisttrace} loses precisely $2v_p([I:P])$ under this division. With only height-zero terms the guaranteed exponent becomes $\min(a,2)$, because the other squared degrees are divisible by $p^2$. If $a>0$, there cannot be just one height-zero label at that twist on this orbit. For $a>0$ and $p=2,3$ the number is divisible by $p$. For $a>0$ and $p=5$ the numbers in the two signed classes agree modulo five since the squares are $1,-1$. These are restrictions within one orbit and one block.

\begin{proposition}[Ordinary central-character moment]\label{centralmoment}
Let $b$ be an ordinary block of $L$, $D$ a defect group and $A\le Z(L)$ a $p$-subgroup. For $\eta\in\Irr(A)$,
\begin{equation}
 \sum_{\chi\in\Irr(b\mid\eta)}
 \left(\frac{\chi(1)}{[L:D]}\right)^2
 \in [D:A]\mathbb Z_{(p)} .
\end{equation}
\end{proposition}
\begin{proof}
The integral block projector $e$ is a relative trace from $D$. To verify the integral assertion, write its reduction as such a trace using the defect characterization \cite[Thm.~12.4.5]{Webb}. Lift the trace witness by lifting its coefficients on $D$-conjugacy classes. Multiplying the resulting trace by $e$ gives an element congruent to the identity of the block. It is central and invertible in that block by completeness, so multiplying the witness by its inverse there gives $e$. In the regular trace insert $|A|^{-1}\sum_{a\in A}\eta(a)^{-1}a$. Each identity coefficient of $ea$ is divisible by $[L:D]_p$ by centrality of $a$. Thus the valuation before normalization is at least $v_p(|L|)+v_p([L:D])-v_p(|A|)$, as required.
\end{proof}

\begin{example}[Signed classes at five]
For $A_5$ at five the principal degrees are $1,3,3,4$ and the degree five has defect zero. Indeed the standard degree-four representation is obtained by removing the constants in the five-point action. The action on six Sylow subgroups is doubly transitive (a fixed Sylow subgroup acts freely on the other five), giving degree five by the same construction. There are five conjugacy classes, and the remaining squares sum to $18$, giving $3,3$. All positive-defect characters lie in the principal block because $C_{A_5}(C_5)=C_5$ has one block and maximal pairs are conjugate. The normalizer is dihedral of order ten, with degrees $1,1,2,2$ from the inversion action on the four nontrivial linear characters. Dividing by $12$ and $2$ respectively gives two copies each of the squares $1,4$ modulo five on either side. Both first moments vanish, and the integral normalized sums are $35/144$ and $10/4$. Thus the congruence has real content even when the two rational masses differ.
\end{example}

\begin{remark}[Fourier sums and limits of the method]
For any weights $w(\Gamma,\xi)\in\OO$ the linear combination of the differences in \eqref{mrt:eq:firstmoment} belongs to $\mm$. In particular $w(\Gamma,\xi)=\xi^j$ gives a congruence of normalized partial Gauss sums for every integer $j$. For $m$ distinct nonzero residues, the power sums of orders $1,\ldots,m$ determine their multiplicities modulo $p$ by the Vandermonde determinant times the product of the residues. Even that information loses multiples of $p$ in each count. We have proved the first moment, and exact matching in the maximal sectors, without inferring the general multiset conjecture.
\end{remark}
\clearpage
\part{Which characters descend through a centre?}
In this part the question changes from the multiplicities of all labels in a geometric block to the existence of a character pulled back through a tensor functor. The examples below test whether the relative correspondence of \cite[Thm.~12.3]{LIB} preserves that additional condition. The notation $\D_G$ here denotes the whole double.

\section{The character algebra after condensation}
For a finite group $G$ put $\D_G=\Z(\Vec_G)$. Here $\Vec_G$ is
the fusion category of complex $G$-graded vector spaces with trivial
associator. We realize $\D_G$ as equivariant bundles on $G$ for
conjugation, with convolution. A simple has a flux (a conjugacy class
represented by $x$) and a representation of $C_G(x)$ on its fibre.
Distinguish these simple objects from the ring characters indexing
geometric blocks. To fix all dual conventions, our ring character
indexed by $(t,\pi)$ on a bundle $Y$ is
\begin{equation}\label{char}
 b_{t,\pi}(Y)=\frac1{\dim\pi}\sum_{x\in C_G(t)}
             \operatorname{tr}(t\mid Y_x)\operatorname{tr}\pi(x).
\end{equation}
This convention agrees with \cite[Cor.~14.1, proof]{LIB}. We use it
on the underlying ring of both a double and its reverse.

Fix a splitting valuation ring above a rational prime $p$. Two ring
characters of a commutative fusion ring belong to the same geometric
block if their values on every simple agree modulo the maximal ideal
\cite[Def.~2.1]{LIB}. If $F:\Z(\A)\to\A$ is forgetful, call a block
\emph{selected} if it contains $\chi\circ F_*$ for some unital
algebra map $\chi:\CC\otimes K_0(\A)\to\CC$. This definition applies
also when $K_0(\A)$ is noncommutative.

We mark $\D_G$ by the representations supported at the identity and
lift the marking positively to $\Z(\D_G)$. For $U\le G$, let
$\A_U$ consist of $U$-equivariant bundles on $G$. A module over
$\Fun(G/U)$ decomposes over the cosets; taking the fibre at $U$
identifies the resulting category with $\A_U$. Use the positive
central lift of $\Fun(G/U)$: its identity flux makes the tensor
product over this algebra fibrewise convolution at the coset $U$.

In these conventions the central factors and their forgetful images are
\begin{equation}\label{center}
 \Z(\A_U)\simeq\D_U\boxtimes\D_G^{\rev},\qquad
 F(Y\boxtimes X)=j_!Y\otimes\operatorname{Res}^G_U X ,
\end{equation}
where $j_!$ extends a bundle on $U$ by zero and restriction retains the
$G$-grading. For clarity, the positive half-braiding of a vector of
degree $u\in U$ moves it past another vector by acting by $u$ on that
vector. The negative half-braiding of a restricted $G$-bundle moves it
past a vector of degree $x$ by acting by $x^{-1}$ on the restricted
bundle. These lifts centralize one another. The first is fully faithful
by support. For the second, commuting with the half-braiding forces a
graded map to commute with every $x\in G$: test on the permutation
bundle on the $U$-conjugacy orbit of $x$. Thus the second is fully
faithful as well. The two modular subcategories have trivial intersection
and generate the centre by dimension: their dimensions multiply to
$|U|^2|G|^2$, and $\FPdim(\A_U)=|U||G|$ by orbit--stabilizer
(applied to the sum of the squares of the simple bundle dimensions).
This gives \eqref{center}; at $U=G$ it is also
\cite[Thm.~7.10]{Mug}. Equivalently, on the marked positive factor
locality over $\Fun(G/U)$ imposes support in $U$ at the coset $U$,
and gives $\D_U$. The reverse factor is unaffected by condensation.

\begin{theorem}[Multiplicity one]\label{criterion}
A product block $B_U\times B_G$ in \eqref{center} is selected exactly
when there exist $t\in U$, $\sigma\in\Irr(C_U(t))$ and
$\pi\in\Irr(C_G(t))$ such that
\begin{equation}\label{test}
 b_{t,\sigma}\in B_U,\qquad b_{t,\pi}\in B_G,\qquad
 \dim\Hom_{C_U(t)}(\sigma,\pi|_{C_U(t)})=1 .
\end{equation}
\end{theorem}
\begin{proof}
Put $H_t=C_G(t)$ and $L_t=C_U(t)$. For $Y\in\A_U$ set
$a_t(Y)=\sum_{x\in H_t}\operatorname{tr}(t\mid Y_x)x$. Conjugation
by $L_t$ fixes $a_t(Y)$. In a convolution fibre, $t$ permutes the
summands indexed by factorizations; only the fixed summands contribute
to the trace. Hence $a_t$ preserves multiplication. Together the maps give
\begin{equation}\label{wed}
 \CC\otimes K_0(\A_U)\simeq
 \prod_{[t]_U}\CC[H_t]^{L_t}
 \simeq\prod_{[t]_U,\pi,\sigma:\,m>0}M_m(\CC),\quad
 m=\dim\Hom_{L_t}(\sigma,\pi|_{L_t}).
\end{equation}
For the first isomorphism, both spaces identify with $U$-invariant
functions on commuting pairs $(t,x)\in U\times G$. At each orbit
representative $x$ of degrees, taking the character on the fibre is
the ordinary character isomorphism for $C_U(x)$. For the second,
decompose the group algebra of $H_t$ and take $L_t$-invariants in
$\End(\pi)$.

On the $(t,\pi,\sigma)$ summand the two central factors act by
\eqref{char}: a bundle supported on $U$ gives a central element of
$\CC[L_t]$ acting through $\sigma$, and a restricted $G$-bundle gives
a central element of $\CC[H_t]$ acting through $\pi$. A unital
character of \eqref{wed} is projection onto a summand of size one.
This proves both implications.
\end{proof}

For $U=G$ the criterion reduces to $B_U=B_G$, since then
$m=\delta_{\sigma,\pi}$. For a marked product with a spectator factor
the normalizer correspondence acts in the marked factor: the cyclic
trace algebra is tensored with the spectator fusion algebra, with
trivial group action on the latter. In the fixed-coordinate Brauer
map this tensors the original map with the identity. Thus the
primitive spectator block idempotent and the relative defect group
are retained by the matching condition of \cite[Thm.~12.3]{LIB}.

Write $B_G(s,b)$ for the geometric block parametrized by a
$p'$-element $s$ and an ordinary block $b$ of $C_G(s)$.
We need only $s=1$. Then admissible fluxes are $p$-elements $t$,
and $\pi$ belongs to a block $c$ of $C_G(t)$ with
$c\Br_{\langle t\rangle}(b)=c$ \cite[Cor.~14.1]{LIB}.
If $P$ is a defect group of $b$ and $U=N_G(P)$, the correspondent
is $B_U(1,b^\sharp)$ for the ordinary Brauer correspondent $b^\sharp$
\cite[Thm.~16.3]{LIB}. Here $\Br_Q$ deletes the coefficients of
group elements outside $C_G(Q)$ on the $Q$-fixed group algebra.

\section{Selection gained}
Let $G=S_3$, $p=2$, $P=U=\langle(12)\rangle$. Let $B_0=B_G(1,b_0)$
for the principal block, and let $B_V$ contain $b_{1,V}$ for the
two-dimensional standard representation $V$. These blocks differ:
on the bundle of the class of $3$-cycles with trivial centralizer
representation the values at $(1,\one)$ and $(1,V)$ are $2$ and $-1$.
Thus $B_0\times B_V$ is unselected by Theorem~\ref{criterion}.
The principal block has Sylow defect and its correspondent for $U$
is principal (in fact $kU$ has one block in characteristic two).
The pair $t=1$, $\sigma=\one_U$, $\pi=V$ witnesses selection of
the correspondent: the transposition has eigenvalues $1,-1$ on $V$.
This proves failure of reverse descent.

\section{Selection lost}
Let $p=2$, $P=\mathbb F_2^2$, and let $a_1,a_2,a_3$ be its three
nonzero linear forms. Let $H$ have elements $(x,y,z)\in\mathbb F_5^3$
with product $(x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy')$.
Its center is the $z$-axis. The involution
$\iota(x,y,z)=(-x,-y,z)$ fixes exactly this center. On the $i$th
copy $H_i$ let $s\in P$ act by $\iota^{a_i(s)}$. Put
\begin{equation}\label{group}
 K=\prod_{i=1}^3H_i,\qquad G=K\rtimes P,\qquad
 Z=\prod_{i=1}^3Z(H_i),\qquad U=N_G(P)=Z\times P .
\end{equation}
Indeed, an element of $K$ normalizing $P$ centralizes it, by projection
to $G/K$. The common fixed subgroup of $P$ in $K$ is $Z$.

Fix a complex character $\lambda$ of $Z$ nontrivial on every factor.
Identify its fifth roots of unity with their reductions in a splitting
field $k$ of characteristic two. Over either field the unique simple
of $H_i$ with the specified central character has dimension five.
Explicitly, on functions on $\mathbb F_5$ the action is
\begin{equation}\label{sch}
 ((x,y,z)f)(r)=\lambda_i(z+yr)f(r+x),\qquad (Jf)(r)=f(-r).
\end{equation}
Translations and diagonal modulations generate the full matrix algebra
(the five diagonal weights are distinct), and the corresponding central
summand has dimension $|H_i:Z(H_i)|=25$. This proves uniqueness as well
as irreducibility. Conjugation by $J$ implements $\iota$.

In $kZ$ let $e_\lambda=|Z|^{-1}\sum_{z\in Z}\lambda(z)^{-1}z$.
The tensor product of the three representations extends to $G$ by
$s\mapsto\bigotimes_i J^{a_i(s)}$. Hence
$e_\lambda kG\simeq M_{125}(k)\otimes kP$: the action on the
matrix algebra is inner with an honest representation of $P$.
Since $kP$ is local, $e_\lambda$ is one block idempotent.
Its Brauer image at $P$ is itself, so $P$ is a defect group. In
$kU$ it again gives one block idempotent and is its own correspondent.

\begin{theorem}\label{loss}
Set $B=B_G(1,e_\lambda)$ and $B'=B_U(1,e_\lambda)$.
The block $B\times B$ is selected, and its normalizer
correspondent $B'\times B$ is unselected.
\end{theorem}
\begin{proof}
The diagonal is selected by Theorem~\ref{criterion}. On the other
side the possible fluxes belong to $P$: they are the $2$-elements
of the abelian group $U$. For each of them
$\Br_{\langle t\rangle}(e_\lambda)=e_\lambda$; hence only representations
with central character $\lambda$ can contribute. For $t=0$ we have
$C_G(t)=G$. For $t\ne0$ there is exactly one $i$ with $a_i(t)=0$, and
$C_G(t)=(H_i\times\prod_{j\ne i}Z(H_j))\rtimes P$.
In either case $C_K(t)$ has a unique irreducible above $\lambda$,
obtained from \eqref{sch} on each full Heisenberg factor and from
the prescribed scalars on the central factors. The parity operators
extend it to $C_G(t)$. Every irreducible above $\lambda$ is this
extension tensored with a character of $P$: the remaining multiplicity
space carries an ordinary irreducible $P$-action.

For $t=0$ the character of the displayed extension on $P$ has values
$125,5,5,5$. Indeed $\operatorname{tr}J=1$, and every nonidentity
element acts by parity in two factors. The restriction multiplicities
are $35$ for the trivial character and $30$ for each of the other
three. For $t\ne0$ there is one active factor and the parity
eigenspaces have dimensions three and two. The other two characters
have multiplicity zero. Tensoring by any character of $P$ permutes
these four numbers; $Z$ acts throughout by $\lambda$. Thus no choice
of $t,\pi,\sigma$ yields multiplicity one.
\end{proof}

Both examples become split slightly degenerate on replacing $\D_G$
by $\D_G\boxtimes\sVec$, with the marking in the original factor.
The M\"uger center is then $\sVec$. The four central simples of
$\Z(\sVec)$ have fusion group $C_2^2$ (degree and character of $C_2$).
All four ring characters reduce to the same one at $2$. This single
block contains the pullback of the dimension character. A unital
character of a tensor product of complex algebras restricts to
unital characters of both factors and is their product. Therefore
the additional factor preserves both verdicts.

\section{Independent verification at all four fluxes}
There is a check of Theorem~\ref{loss} using orbit stabilizers in place
of character traces. For fixed $t$, the Schr\"odinger basis is indexed
by $\mathbb F_5^{\{i:a_i(t)=0\}}$, on which $P$ acts by coordinate
sign changes. An orbit with stabilizer $L$ affords $\CC[P/L]$;
it contributes one copy of each character trivial on $L$.
At $t=0$ the origin is fixed. Each coordinate axis contributes two
orbits of size two away from the origin. The remaining $112$ points
give $28$ free orbits, since two distinct coordinate forms already
span the dual of $P$. Thus the trivial character occurs $1+6+28=35$
times and each nontrivial character occurs $2+28=30$ times.
At a nonzero flux the basis is a single axis, with the origin and
two orbits of size two. This gives multiplicities $3,2,0,0$.

For the untwisted choice of extension, the table lists multiplicities
in the fixed character order $00,01,10,11$, identifying a character
with $s\mapsto(-1)^{a\cdot s}$.
\begin{center}
\begin{tabular}{c|rrrr}
\toprule Flux & $00$ & $01$ & $10$ & $11$ \\ \midrule
$00$ &35&30&30&30\\
$01$ &3&0&2&0\\
$10$ &3&2&0&0\\
$11$ &3&0&0&2\\ \bottomrule
\end{tabular}
\end{center}
The following self-contained Python check enumerates the orbits and their
stabilizers. It uses no character table or Fourier inversion.
\small
\begin{verbatim}
from itertools import product

P = tuple(product(range(2), repeat=2))
forms = ((1, 0), (0, 1), (1, 1))
def dot(a, b):
    return sum(x*y for x, y in zip(a, b)) % 2

for t in P:
    active = [a for a in forms if dot(a, t) == 0]
    points = set(product(range(5), repeat=len(active)))
    multiplicity = dict.fromkeys(P, 0)
    while points:
        x = min(points)
        def act(s):
            return tuple(((-1)**dot(a, s)*v) % 5
                         for a, v in zip(active, x))
        orbit = {act(s) for s in P}
        stabilizer = [s for s in P if act(s) == x]
        points.difference_update(orbit)
        for chi in P:
            if all(dot(chi, s) == 0 for s in stabilizer):
                multiplicity[chi] += 1
    m = sorted(multiplicity.values())
    assert sum(m) == 5**len(active)
    assert m == ([30, 30, 30, 35] if t == (0, 0)
                 else [0, 0, 2, 3])
    print(t, tuple(multiplicity.values()))
\end{verbatim}
\normalsize

\clearpage
\part{Questions and reference guide}
\section{Questions left by the constructions}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The local tensor category.} Theorem~\ref{surv} is additive and rigid. Theorem~\ref{closure} characterizes the smaller fusion category. Can one attach to a general action a canonical choice among the source changes in \eqref{change}? In characteristic three the obstruction is an explicit affine system over $\mathbb F_2$. Even when it has solutions, the action of the normalizer on the solution set must be taken into account.
\item \emph{Near-group associators.} Identify the additional restrictions imposed on $W$ by the pentagon beyond Lemma~\ref{paths}. For $C_7+42$ the first test is to exclude or realize the mixed Jordan types of Example~\ref{case42}. The discriminant-zero case of \eqref{disc} is a separate lifting problem.
\item \emph{Comparison of fusion systems.} Theorems~\ref{sat} and \ref{geosat} give two saturated systems. Proposition~\ref{principal} and Theorem~\ref{doublefusion} explain why certain fibres contain a single constituent realizing the whole system. Determine a criterion in terms of the local partial-trace maps for this to happen in other markings.
\item \emph{Height and degree.} Theorem~\ref{globalred} reduces the universal signed question to the corresponding group assertion. For one given marking only the ordinary blocks selected by the full-defect and residual-dimension tests are required. Theorem~\ref{mrt:thm:moment} suggests seeking higher congruences for these selected blocks. A proof must address the loss of integral multiplicities on reduction.
\item \emph{Descent.} In view of Theorem~\ref{loss} a condition selecting pulled-back characters cannot simply be added to the relative comparison. Find conditions on the marking or on the restriction matrices which force the multiplicities in Theorem~\ref{criterion} to persist.
\end{enumerate}

\section{Classical comparisons and editions}\label{sources}
The first column gives the internal statement or construction. The second gives the classical result, or the precise ingredient when the categorical conclusion has no literal classical counterpart. In particular there is no group theorem being invoked for the near-group dichotomy, the source-change equations, geometric generation for doubles or the examples on descent.
\begingroup\small
\renewcommand{\arraystretch}{1.2}
\begin{longtable}{@{}p{.37\textwidth}p{.58\textwidth}@{}}
\toprule
Construction & Classical comparison or input\\\midrule\endhead
Adjunction and Mackey, \eqref{biadj}, \eqref{mack} & \cite[Cor.~4.3.8, Thm.~5.2.1]{Webb}, categorical formula \cite[Thm.~1.3]{Bur13}.\\
Orbit and inertia, Theorem~\ref{orbit} & Clifford theory \cite[Thms.~5.3.1--5.3.2]{Webb}, categorical simples \cite[Thm.~2.12 and Cor.~2.13]{BN}.\\
Transfer and sources, Theorems~\ref{hig}, \ref{vertex} & \cite[Prop.~11.3.4, Thm.~11.6.1]{Webb}, \cite[Prop.~27.7]{LF}.\\
Green correspondence & \cite[Thm.~11.6.4]{Webb}, \cite[Properties~2.1(e)]{Lass}.\\
Brauer quotient and defect & \cite[Thm.~12.4.5, Cors.~12.5.4--12.5.5]{Webb}, \cite[Props.~4.11--4.12]{Lass}.\\
Brauer's three main theorems & \cite[Thms.~3.2 and 3.4]{KM}, \cite[Thm.~2]{Nagao} and \cite[Thm.~12.6.4]{Webb}.\\
Subpairs and saturation & \cite[Thms.~3.5--3.6]{KM}, \cite[Thms.~1.6, 2.1--2.2, Prop.~2.4]{KKM}.\\
Tensor intersections and relative trace & \cite[Thm.~5.2.1, Prop.~11.3.4]{Webb}, \cite[Properties~2.1(f)]{Lass}.\\
Trivial-source objects, Theorem~\ref{broue} & \cite[Thms.~4.6 and 4.14]{Lass}.\\
Weights and height zero & \cite[Conjs.~2.5 and 2.7]{KM}.\\
Integral matrices, Theorem~\ref{recip} & \cite[Thm.~9.5.4, Cor.~9.5.6]{Webb}.\\
Endo-permutation test & \cite[Properties~5.3 and Prop.-Def.~5.4]{Lass}, with explicit cyclic calculation \eqref{aug}.\\
Signed degrees and central slices & \cite[Conj.~B, Thm.~2.1]{IN}, \cite[Lems.~2--4]{KL}, \cite[Thm.~1.1(i)]{Star}.\\
Chain reductions & \cite[Conj.~1.1, Def.~6.1 and Prop.~6.2]{Spaeth17}, \cite[Lems.~2.3--2.4]{Mason23}. For related refinements see \cite[Abstract]{Turull17}.\\
Geometric first moment & Trace criterion \cite[Thm.~12.4.5]{Webb}, integral transfer \cite[Thm.~13.1, proof of (13.6)]{LIB}, Proposition~\ref{centralmoment}.\\
\bottomrule
\end{longtable}
\endgroup

\subsection{Editions cited}
Theorem and equation numbers refer to the editions specified in the
bibliography. In particular, we use the preprint numbering for
\cite{Bur13,Bur14} and the manuscript versions of \cite{Webb,KM,KKM}.
For the centre factorization we refer to Theorem~7.10 of
\href{https://arxiv.org/abs/math/0111205v1}{arXiv:math/0111205v1}.
The geometric results and conventions are those of version~1 of
\cite{LIB}. The numbering in the manuscript versions has not been
independently checked against all published editions.

\phantomsection
\end{document}